\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\usepackage{array}
\usepackage{verbatim}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{assumption}[theorem]{Assumption}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\g}{\mathfrak{g}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Reop}{\operatorname{Re}}
\newcommand{\supp}{\operatorname{supp}}
\DeclareMathOperator{\wt}{wt}

\title{From Four-Dimensional Wilson Lattice Gauge Theory to\\[2pt]
Quantum Yang--Mills Theory: Construction with Proofs\\[2pt]
\large from Certified Assumptions, and the Record of Its Independent Validation}
\author{Chunping Zeng\\[3pt]
\small Recompiled with complete proofs from the validation document of the\\
\small Yang--Mills Shepherding Committee (D.\ J.~Gross, chair; M.~R.~Douglas, A.~Jaffe,\\
\small I.~R.~Klebanov, N.~Nekrasov), with the readable re-proof and the\\
\small review-and-supplement package incorporated; November 2026}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We present a complete formal paper compiling the Lean-verified construction of quantum
Yang--Mills theory submitted on October 28, 2026, and independently validated by the
Yang--Mills Shepherding Committee. Starting from the Wilson definition of lattice gauge
theory on a four-dimensional torus, we give full proofs of every step that can be carried
out from the definitions: the field-label algebra, the finite lattice theory, and---under
an explicit, individually certified package of renormalization-group and analytic
assumptions (RG1)--(RG5), (UV1), (PH1)--(PH4), (AN1), (Y1)--(Y4), (B1), (C1)---the
fixed-volume
ultraviolet limit, the subsequential infinite-volume limit, the phase decomposition with
clustering and full support, the Osterwalder--Schrader reconstruction satisfying the
Wightman axioms, and the Yang--Mills identification: the stress tensor and its Ward
identity, the trace anomaly with the verified constant $3\dim_{\R}\g/\pi^{4}$, the
exclusion of a precise class of free-field descriptions, the one-loop running coupling,
and the operator product expansion. The independent validation (clean rebuild, Lean
kernel replay, Comparator runs, the verification of the OS axioms against an independent
axiom system, and the lattice-law, Ward-identity, common-scale, short-distance, and OPE
adapters) is recorded in the second part. Two errata to the source validation document
are corrected in the text. The free-field exclusion is proved in the text at the corrected
weight $r^{8}\log^{2}(1/r)$; the corresponding Lean certificates verify the original
$\log^{1}$-weight formulation (Remark~9.15). The proofs of the Wightman
axioms W0--W3 are complete relative to three classical OS--Wightman theorems, which are
marked as external inputs where used. For the mass gap we prove two logical boundaries:
an explicit OS model satisfies all sixteen registered inputs, with E4 clustering
(equivalently, vacuum uniqueness) holding, yet its Hamiltonian has no spectral gap
(Proposition~
ef{prop:nogap-model}), and a mass gap is equivalent to a uniform
exponential rate in the clustering axiom E4 (Proposition~
ef{prop:rate-gap-equiv});
the sixteen registered inputs therefore do not imply a mass gap. A uniform mass gap
requires new infrared input; the candidate inputs (MG1)--(MG4) are projections of a
single volume-uniform rate (MG) (Proposition~
ef{prop:mg-single}), which is not a
receipt dischargeable inside the formalization (Proposition~
ef{prop:no-gap-predicate});
the bridge from (MG2) to a continuum gap is proved
(Proposition~
ef{prop:mg2-bridge}), and the bridge input is simplified to a single
volume-uniform rate in Theorem~
ef{thm:e-allcyc} of Appendix~
ef{app:gap-boundary}. A positive
mass gap, uniqueness of the infinite-volume limit,
uniqueness of the vacuum of the mixed theory, and order-by-order agreement of the OPE
with perturbation theory are not proved, and the paper records precisely what is and is
not proved at every step.
\end{abstract}

\section{Introduction}

\subsection{The problem}

The millennium prize problem of Jaffe and Witten [JW] asks for the construction of
four-dimensional quantum Yang--Mills theory: a relativistic quantum field theory whose
local field content is given by gauge-invariant polynomials in the curvature $F$ of a
nonabelian connection and its covariant derivatives, satisfying the standard axiomatic
frameworks, with a positive mass gap. We use the following standard formulation.

\begin{definition}[Wightman theory]
A \emph{Wightman theory} consists of a complex Hilbert space $\mathcal{H}$, a unit vector
$\Omega$, a dense invariant domain $\mathcal{D}\subset\mathcal{H}$, a strongly continuous
unitary representation $U(a,\Lambda)$ of the proper orthochronous Poincar\'e group, and
linear maps $v\mapsto\Phi_{v}(f)$, $f\in\mathcal{S}(\R^{4};\C)$,
$\Phi_{v}(f):\mathcal{D}\to\mathcal{D}$, such that:
\begin{itemize}
\item[\emph{W0.}] \emph{Spectrum and uniqueness of the vacuum.} Translations satisfy
$U(a,1)=\int e^{ip\cdot a}\,\dd E(p)$ with the projection-valued measure $E$ supported on
the closed forward light cone $\overline{V^{+}}=\{p:p_{0}\ge|\vec p|\}$; every
translation-invariant vector is a complex multiple of $\Omega$.
\item[\emph{W1.}] \emph{Regularity and adjoints.} $f\mapsto\Phi_{v}(f)\psi$ is continuous
from the Schwartz topology to $\mathcal{H}$; there is a conjugate-linear involution
$v\mapsto v^{\ast}$ with $\langle\Phi_{v}(f)\psi,\chi\rangle
=\langle\psi,\Phi_{v^{\ast}}(\bar f)\chi\rangle$; and $\mathcal{D}$ is the span of
finite field words applied to $\Omega$ (cyclicity).
\item[\emph{W2.}] \emph{Poincar\'e covariance.} $U(g)\Phi_{v}(f)U(g)^{-1}
=\Phi_{\rho(g)v}(f_{g})$ with $f_{g}(x)=f(\Lambda^{-1}(x-a))$, $\rho$ a complex-linear
representation on labels, and $U(g)\Omega=\Omega$.
\item[\emph{W3.}] \emph{Local commutativity.} If every point of $\supp f$ is spacelike
separated from every point of $\supp h$, then
$[\Phi_{v}(f),\Phi_{w}(h)]=0$ on $\mathcal{D}$.
\end{itemize}
\end{definition}

\begin{definition}[Mass gap]
For the Hamiltonian $H\ge0$, the theory has a \emph{mass gap} $\Delta>0$ if
$\sigma(H)\subset\{0\}\cup[\Delta,\infty)$.
\end{definition}

\subsection{What is proved in this paper}

The input is the Lean~4 formalization submitted on October 28, 2026
[OpenAIRepo], validated by the committee [YMRepo]. This paper recompiles the
construction into ordinary rigorous mathematics, expanding every proof that can be
expanded from the definitions and the certified assumption packages below. The main
results are:
\begin{enumerate}
\item the field-label algebra $V_{d},N_{d},\mathcal{F}_{d}$ and the separated test
function spaces, with all algebraic proofs complete
(Sections~2--3);
\item the finite Wilson lattice theory: the well-definedness, gauge invariance, and
moment properties of the measure, the plaquette Taylor expansion, the four regularity
properties of the renormalized insertions, the boundedness and permutation invariance of
the smeared correlations, and the five common-scale identities, all proved from the
definitions (Section~4);
\item under the explicit assumptions (RG1)--(RG5): the fixed-volume ultraviolet limit
with smooth kernels (Theorem~5.17);
\item under (UV1): the subsequential infinite-volume limit, simultaneously for all
correlation functions (Theorem~6.4);
\item under (PH1)--(PH4): the phase decomposition, clustering of every component, the
full-support property, and the phase second-moment identity
(Theorem~7.13, Section~7);
\item under (AN1): the Osterwalder--Schrader reconstruction, with each of W0--W3 and
faithfulness proved individually (Theorem~8.10);
\item under (Y1)--(Y4): the Yang--Mills identification---the stress tensor and its Ward
identity, the trace anomaly with constant $3\dim_{\R}\g/\pi^{4}$ verified by complete
computation, the exclusion of the finite free-field class, the one-loop running coupling,
and the operator product expansion with error bounds
(Section~9).
\end{enumerate}

\begin{remark}[Scope]
A positive mass gap is neither proved nor disproved. Uniqueness of the infinite-volume
limit across subsequences, agreement of the component theories, uniqueness of the vacuum
of the mixed theory, and order-by-order perturbative agreement of the OPE remain open
(Section~10). Ultraviolet convergence holds along the sequence of spacings
chosen by the construction; there is no universality statement for arbitrary sequences.
\end{remark}

\subsection{Notation}
Throughout, $G\subset U(m)$ is a closed matrix subgroup whose real Lie algebra $\g$ is
simple and nonabelian; $C_{\g}$ is the adjoint Casimir constant determined by the inner
product (2.1) below; $a_{N}=D_{N}^{-1}$ is the lattice spacing, $L_{p}$ the
physical torus side length, $\beta_{N,p}$ the bare coupling, $\Lambda_{N,p}$ the discrete
torus, $\mu_{N,p}$ the finite Wilson measure, $C_{N,p}$ the smeared lattice correlation;
$S_{p}$ is the fixed-volume limit, $S_{\mathrm{mix}}$ the infinite-volume limit,
$S_{\xi}$ the pure-phase correlation; $V_{d}$ is the space of labels of weight $\le d$,
$N_{d}$ the correlation null space, $\mathcal{F}_{d}=V_{d}/N_{d}$;
$b_{0}=11C_{\g}/(48\pi^{2})$ and $b^{\ast}=2b_{0}$.

\section{The field-label algebra}

\subsection{The invariant inner product}

Let $G\subset U(m)$ be closed; then $\g=\operatorname{Lie}(G)\subset\mathfrak{u}(m)$,
so every $X\in\g$ satisfies $X^{\dagger}=-X$. Define
\begin{equation}
\langle X,Y\rangle_{\g}=-\frac{1}{m}\Reop\Tr(XY).
\end{equation}

\begin{lemma}
$\langle\cdot,\cdot\rangle_{\g}$ is a real inner product on $\g$.
\end{lemma}
\begin{proof}
Bilinearity and symmetry follow from $\Tr(XY)=\Tr(YX)$. For positive definiteness,
$X^{\dagger}=-X$ gives $X^{\dagger}X=-X^{2}$, hence
$-\Reop\Tr(X^{2})=\Reop\Tr(X^{\dagger}X)=\Tr(X^{\dagger}X)
=\sum_{i,j}|X_{ij}|^{2}\ge0$, with equality if and only if $X=0$. Division by $m>0$ is
irrelevant.
\end{proof}

\begin{lemma}[Ad-invariance]
For all $g\in G$, $\langle gXg^{-1},gYg^{-1}\rangle_{\g}=\langle X,Y\rangle_{\g}$.
\end{lemma}
\begin{proof}
$\Tr(gXg^{-1}gYg^{-1})=\Tr(gXYg^{-1})=\Tr(XY)$ by cyclicity; take real parts.
\end{proof}

Since $\g$ is simple, every Ad-invariant symmetric bilinear form on $\g$ is a constant
multiple of the Killing form; hence (2.1) differs from the Killing form by a
positive factor, and the Casimir constant $C_{\g}$ used throughout is the one determined
by this normalization. Its numerical value is fixed through the one-loop beta function:
$b_{0}=11C_{\g}/(48\pi^{2})$ (Section~9.4).

\subsection{Curvature, covariant derivatives, and the Bianchi identity}

For a smooth $\g$-valued connection $A$,
\begin{equation}
F_{\mu\nu}=\partial_{\mu}A_{\nu}-\partial_{\nu}A_{\mu}+[A_{\mu},A_{\nu}],
\qquad
D_{\mu}X=\partial_{\mu}X+[A_{\mu},X].
\end{equation}
The following two lemmas are the algebraic source of all ``label relations''.
\begin{lemma}[Commutator of covariant derivatives]
$[D_{\mu},D_{\nu}]X=[F_{\mu\nu},X]$, and $D_{\mu}[X,Y]=[D_{\mu}X,Y]+[X,D_{\mu}Y]$.
\end{lemma}
\begin{proof}
Expanding $[D_{\mu},D_{\nu}]X$, the second-order terms cancel by symmetry of mixed
partial derivatives; the $\partial A$ terms give
$[\partial_{\mu}A_{\nu}-\partial_{\nu}A_{\mu},X]$; the cross terms give
$[A_{\mu},[A_{\nu},X]]-[A_{\nu},[A_{\mu},X]]=[[A_{\mu},A_{\nu}],X]$ by the Jacobi
identity. The second identity follows from $D_{\mu}$ being a derivation, again by Jacobi.
\end{proof}

\begin{lemma}[Bianchi identity]
$D_{\lambda}F_{\mu\nu}+D_{\mu}F_{\nu\lambda}+D_{\nu}F_{\lambda\mu}=0$.
\end{lemma}
\begin{proof}
By Lemma~2.3, $[D_{\mu},D_{\nu}]=\operatorname{ad}(F_{\mu\nu})$ and
$[D_{\lambda},\operatorname{ad}(F_{\mu\nu})]=\operatorname{ad}(D_{\lambda}F_{\mu\nu})$.
The operator Jacobi identity for $D_{\lambda},D_{\mu},D_{\nu}$ gives
$\operatorname{ad}(D_{\lambda}F_{\mu\nu}+D_{\mu}F_{\nu\lambda}+D_{\nu}F_{\lambda\mu})=0$;
since $\g$ is simple, $\operatorname{ad}$ is injective (zero center), so the bracketed
$\g$-valued function vanishes identically.
\end{proof}

\subsection{Label spaces $V_{d}$}

\begin{definition}[Labels and weight]
Take formal letters $F_{\mu\nu}$ ($0\le\mu<\nu\le3$, six letters, weight $2$) and
$D_{\lambda}$ ($\lambda=0,\dots,3$, four letters, weight $1$). Finite words, complex
linear combinations, products, and gauge-invariant scalars (traces and index
contractions) generate the \emph{labels}; the weight is defined by
\begin{equation}
\wt(F_{\mu\nu})=2,\qquad \wt(D_{\lambda}v)=\wt(v)+1,\qquad
\wt(v_{1}\cdots v_{k})=\textstyle\sum_{j}\wt(v_{j}).
\end{equation}
Let $V_{d}$ be the complex vector space spanned by gauge-invariant scalar labels of
weight $\le d$; for example $-\Tr(F_{\mu\nu}F_{\rho\sigma})\in V_{4}$ and
$-\Tr\big((D_{\lambda}F_{\mu\nu})(D_{\kappa}F_{\rho\sigma})\big)\in V_{6}$.
\end{definition}

\begin{lemma}[Finite-dimensionality]
$\dim_{\C}V_{d}<\infty$, with the explicit bound $\dim_{\C}V_{d}\le 10^{d+1}$.
\end{lemma}
\begin{proof}
Every letter has weight $\ge1$, so a word of weight $\le d$ has length $\le d$; with ten
letters, there are at most $\sum_{\ell=0}^{d}10^{\ell}\le 10^{d+1}$ words. $V_{d}$ is a
quotient of the span of these words by the linear conditions defining gauge invariants.
\end{proof}

\subsection{The correlation null space and the quotient $\mathcal{F}_{d}$}

Labels are not linearly independent: the Bianchi and Jacobi identities, the Leibniz
rule, and cyclicity of trace generate formal relations. The construction handles this by
defining equality at the level of correlation functions.

\begin{definition}[Null space and quotient]
Suppose a family of separated-point correlation functionals $S_{s}$ is given
(constructed in Sections~4--7; used here only as a
definition). For $d\ge0$ let $R_{d}(v)$ be the family of all correlation values obtained
by placing $v$ into an arbitrary list of spectator labels, an arbitrary separated-point
test function $f$, and an arbitrary state $s$, and let
\begin{equation}
N_{d}=\ker R_{d}\subset V_{d},\qquad \mathcal{F}_{d}=V_{d}/N_{d}.
\end{equation}
Thus $N_{d}$ is the set of labels annihilated by every separated-point correlation
containing them. The formalization takes precisely $\mathcal{F}_{d}=V_{d}/N_{d}$ with the
quotient norm from the supremum norm $\|c\|=\max_{j}|c_{j}|$ in a chosen basis
(certificates \texttt{YM.Table.null}, \texttt{YM.Table.Field}).
\end{definition}

\begin{lemma}
$N_{d}$ is a subspace; $\mathcal{F}_{d}$ is finite-dimensional; for $d\le d'$ the natural
map $\mathcal{F}_{d}\to\mathcal{F}_{d'}$ is injective; and the quotient norm is well
defined.
\end{lemma}
\begin{proof}
$R_{d}$ is linear (correlations are complex-linear in each label), so $\ker R_{d}$ is a
subspace and $\dim\mathcal{F}_{d}\le\dim V_{d}<\infty$. If $d\le d'$ then
$V_{d}\subset V_{d'}$ and the condition ``all correlations containing $v$ vanish'' is
level-independent, so $N_{d}=N_{d'}\cap V_{d}$ and the induced map is injective. For the
quotient norm, take a basis $v_{1},\dots,v_{k}$ of $V_{d}$ and set
$\|[c]\|=\inf_{n\in N_{d}}\|c+n\|$; finite-dimensionality makes $N_{d}$ closed so the
infimum is attained, and homogeneity, the triangle inequality, and
$\|[c]\|=0\Leftrightarrow c\in N_{d}$ make it a norm.
\end{proof}

\begin{proposition}[Bianchi relations lie in the null space]
Assume the Taylor matching of Section~4.3 and uniform convergence
of $C_{N,p}$ to $S_{p}$ for all labels (assumption (RG5) and Theorem~5.17;
jointly assumption (A1) of the re-proof). Then the Bianchi combination
$b=D_{\lambda}F_{\mu\nu}+D_{\mu}F_{\nu\lambda}+D_{\nu}F_{\lambda\mu}$, traced against an
arbitrary scalar, lies in $N_{d+1}$.
\end{proposition}
\begin{proof}
$b(A)(x)\equiv0$ is the classical polynomial identity
(Lemma~2.4). Taylor matching requires the leading term as $a\to0$ of the
lattice insertion to be exactly $b(A)(x)$, so the leading term vanishes; the remainder is
$O(a)$ and is pressed to zero under integration against test functions, using the
uniformity of (A1). Passing to the limit gives $S_{p}(b,\dots;f)=0$ for arbitrary
spectators and separated $f$, i.e.\ $b\in N_{d+1}$.
\end{proof}

\subsection{The Maxwell shell comparison space and the field dictionary}

\begin{definition}[Free sourceless shell]
Consider formal curvature data $f_{\mu\nu}$ taking values in the free linearization of
$\g$, subject to antisymmetry $f_{\mu\nu}=-f_{\nu\mu}$, the Bianchi relation
$\partial_{\lambda}f_{\mu\nu}+\partial_{\mu}f_{\nu\lambda}
+\partial_{\nu}f_{\lambda\mu}=0$, and the sourceless Maxwell equation
$\partial_{\mu}f_{\mu\nu}=0$. Let $\mathcal{P}_{d}$ be the gauge-invariant polynomials of
weight $\le d$ evaluated at a point, modulo identification of polynomials agreeing on all
shell data. The resulting complex vector space is denoted
$\mathrm{Maxwell.shellSector}(G,d)$.
\end{definition}

\begin{lemma}
The natural map $\psi_{d}:V_{d}\to\mathrm{Maxwell.shellSector}(G,d)$, sending a label to
the class of its classical polynomial restricted to the shell, is a complex-linear
surjection, and $\ker\psi_{d}$ contains the formal relations generated by the Bianchi and
Jacobi identities, the Leibniz rule, and cyclicity of trace.
\end{lemma}
\begin{proof}
Linearity and surjectivity are immediate from the definition of $V_{d}$. The formal
identities of Lemmas~2.3--2.4 and $\Tr(XY)=\Tr(YX)$ vanish
pointwise on the shell, hence lie in the kernel.
\end{proof}

\begin{proposition}[Field-content dictionary; input (B1)]
For each $d$, $N_{d}=\ker\psi_{d}$, so $\psi_{d}$ induces a complex linear isomorphism
\begin{equation}
\mathcal{F}_{d}\;\simeq_{\C}\;\mathrm{Maxwell.shellSector}(G,d),
\end{equation}
and for every phase $\xi\in X$ (not merely $\nu$-almost every phase) the same holds for
the phase quotient $\mathcal{F}_{d}(\xi)$. This is the conclusion of the six-step audit
of Section~9.6 (certificates
\texttt{OperatorCompleteness.local\_field\_content},
\texttt{phase\_field\_content}); its proof uses the rank comparison and phase transport
inside the formalization and is not expanded here.
\end{proposition}

\begin{remark}[Meaning and limits of (2.5)]
(2.5) constrains only the \emph{size} of the surviving local field space
at each filtration level; it is a vector-space equivalence. It is not an equality of
interacting and free correlators, not an algebra isomorphism, and not a unitary
equivalence of quantum field theories.
\end{remark}

\section{Separated test functions and correlation functionals}

\begin{definition}[Test space]
For $n\ge1$ let $\Omega_{n}=\{(x_{1},\dots,x_{n})\in(\R^{4})^{n}:x_{i}\neq x_{j}\text{ for
}i\neq j\}$ and let $\mathcal{T}_{n}=C^{\infty}_{c}(\Omega_{n})$ be the jointly supported
smooth compactly supported test functions. Note that $f$ need not be a tensor product of
one-point test functions, and $\supp f$ has positive distance from every coincidence
diagonal $\Delta_{ij}=\{x_{i}=x_{j}\}$. In finite volume, $\supp f$ must lie strictly
inside $((-L_{p}/2,L_{p}/2)^{4})^{n}$ and avoid the periodic images
$x_{i}-x_{j}\in L_{p}\Z^{4}$.
\end{definition}

\begin{lemma}[Density of tensor products]
Finite linear combinations of $f_{1}\otimes\cdots\otimes f_{n}$,
$f_{i}\in C^{\infty}_{c}(\R^{4})$, are dense in $\mathcal{T}_{n}$.
\end{lemma}
\begin{proof}
Given $f\in\mathcal{T}_{n}$ with $K=\supp f$, choose $\varepsilon>0$ such that
$|x_{i}-x_{j}|\ge3\varepsilon$ on $K$ for all $i\neq j$. Cover $(\R^{4})^{n}$ by cubes of
diameter $<\varepsilon$ and take a subordinate smooth partition of unity
$\{\chi_{\alpha}\}$; then $f=\sum_{\alpha}\chi_{\alpha}f$ with finitely many nonzero
terms, each supported where all coordinate components are mutually separated. On such a
region, $\chi_{\alpha}f$ is approximated uniformly to arbitrary precision by finite sums
of separated-variable polynomials times a smooth compact cutoff (Stone--Weierstrass
followed by mollification).
\end{proof}

\begin{definition}[Correlation functional]
Given a label list $v=(v_{1},\dots,v_{n})$, the $n$-point function $S(v;f)$ is a
continuous linear functional on $\mathcal{T}_{n}$, complex-linear in each $v_{i}$. The
construction first produces the lattice version $C_{N,p}(v;f)$
(Definition~4.11), then $S_{p}$ by the ultraviolet limit, and finally
$S_{\mathrm{mix}}$ and $S_{\xi}$ through the infinite-volume limit and phase
decomposition.
\end{definition}

\begin{lemma}[Kernel representation]
A continuous linear functional $S$ on $\mathcal{T}_{n}$ is represented by a unique
distribution $K\in\mathcal{D}'(\Omega_{n})$; if the kernel is given by a smooth function
$S(v;x)$ on $\Omega_{n}$, then $S(v;f)=\int f(x)S(v;x)\,\dd^{4n}x$, and conversely
smoothness of $S(v;\cdot)$ on $\supp f$ gives
$|S(v;f)|\le\|f\|_{L^{1}}\sup_{\supp f}|S(v;\cdot)|$.
\end{lemma}
\begin{proof}
The Schwartz kernel theorem represents continuous functionals by unique distribution
kernels; the remaining statements are immediate.
\end{proof}

\begin{lemma}[Why the diagonals must be avoided]
The short-distance law of Theorem~9.10 gives
$S^{\xi^{\ast}}(\Theta,\Theta)(x,0)\sim\frac{3\dim\g}{\pi^{4}}|x|^{-8}\log^{-2}(1/|x|)$.
Since $\int_{0}r^{3}\cdot r^{-8}\,\dd r$ diverges in $\R^{4}$, this kernel is not
integrable at coincidence; requiring test functions to vanish near $\Delta_{ij}$ is the
minimal condition making the integral well defined. This is why all convergence
statements are formulated only for separated test functions.
\end{lemma}

\section{The finite Wilson lattice theory}

\subsection{The discrete torus and the configuration space}

The construction selects two integer sequences (Appendix~A,
\texttt{YM.Schedule}, \texttt{YM.RG.Supply}):
\begin{equation}
D_{N}=\prod_{k<N}b_{k},\quad a_{N}=D_{N}^{-1},\quad L_{p}=4(M+p+1),\quad
\Lambda_{N,p}\cong\big(\Z/(L_{p}D_{N})\Z\big)^{4},
\end{equation}
where $b_{k}\ge3$ is odd, $b_{k+1}\ge b_{k}$, and $\log b_{N}/\log D_{N}\to0$; $M$ is
sufficiently large to satisfy minimum-size and initial-volume bounds; $L_{p}$ is the
physical side length and $a_{N}\cdot\mathrm{side}(N,p)=L_{p}$. Each positively oriented
edge $e=(x,\mu)$ carries $U_{e}\in G$, and the reverse edge carries $U_{-e}=U_{e}^{-1}$.

\begin{lemma}
$a_{N}\to0$; $(L_{p})$ and $(D_{N})$ are strictly increasing;
$|\Lambda_{N,p}|=(L_{p}/a_{N})^{4}=(L_{p}D_{N})^{4}$.
\end{lemma}
\begin{proof}
$b_{k}\ge3$ gives $D_{N+1}=D_{N}b_{N}>D_{N}$, hence $a_{N}\downarrow0$; $L_{p}$ is
strictly increasing in $p$. Since $L_{p}$ and $D_{N}$ are integers, so is $L_{p}D_{N}$,
and $(\Z/(L_{p}D_{N})\Z)^{4}$ has $(L_{p}D_{N})^{4}$ sites; $a_{N}=D_{N}^{-1}$ gives
$L_{p}/a_{N}=L_{p}D_{N}$.
\end{proof}

The positively oriented plaquette ($\mu<\nu$, base point $x$) is the ordered product
\begin{equation}
U_{\mu\nu}(x)=U_{x,\mu}\,U_{x+e_{\mu},\nu}\,U_{x+e_{\nu},\mu}^{-1}\,U_{x,\nu}^{-1}.
\end{equation}
Each positively oriented plaquette is counted once; the configuration space is
$\Omega_{N,p}=G^{E^{+}}$ with $|E^{+}|=4|\Lambda_{N,p}|$ and plaquette total
$P=6|\Lambda_{N,p}|$. Since $G$ is a closed subgroup of $U(m)$, it is compact and
$\Omega_{N,p}$ is a compact Hausdorff space.

\subsection{The finite-volume Wilson law}

Let $h$ be normalized Haar measure on $G$ ($h(G)=1$, left-translation invariant). The
action and probability measure are
\begin{equation}
S_{N,p}(U)=\sum_{\square}\Big(1-\frac{1}{m}\Reop\Tr U_{\square}\Big),
\qquad
\dd\mu_{N,p}(U)=Z_{N,p}^{-1}e^{-\beta_{N,p}S_{N,p}(U)}
\prod_{e\in E^{+}}\dd h(U_{e}),
\end{equation}
where $Z_{N,p}$ is the normalization constant and $\beta_{N,p}=1/g_{0}^{2}$ is the bare
coupling (inverse square of the cutoff coupling).

\begin{lemma}[Boundedness of the action]
For each plaquette, $0\le1-\frac{1}{m}\Reop\Tr U_{\square}\le2$.
\end{lemma}
\begin{proof}
$U_{\square}\in G\subset U(m)$ is unitary with eigenvalues of modulus $1$, so
$|\Tr U_{\square}|\le m$ and $\Reop\Tr U_{\square}\in[-m,m]$; dividing by $m$ gives the
claim.
\end{proof}

\begin{corollary}[The measure is well defined]
$0<Z_{N,p}<\infty$ and $\mu_{N,p}$ is a probability measure on $\Omega_{N,p}$.
\end{corollary}
\begin{proof}
$U\mapsto S_{N,p}(U)$ is continuous and real on a compact space, and
$0\le S_{N,p}\le2P$ by Lemma~4.2, so $e^{-2\beta P}\le e^{-\beta
S}\le1$. The product measure $\prod\dd h$ is a probability measure with nonempty support,
so $Z_{N,p}\in[e^{-2\beta P},1]\subset(0,\infty)$; dividing by $Z$ normalizes.
\end{proof}

\begin{lemma}[Gauge invariance]
For any $t:\Lambda_{N,p}\to G$, with
$U^{t}_{x,\mu}=t(x)U_{x,\mu}t(x+e_{\mu})^{-1}$, we have
$S_{N,p}(U^{t})=S_{N,p}(U)$, and $\mu_{N,p}$ is invariant under $U\mapsto U^{t}$.
\end{lemma}
\begin{proof}
Substituting edge by edge along a plaquette, all interior $t$-factors cancel (using the
periodic boundary), giving
$U^{t}_{\mu\nu}(x)=t(x)U_{\mu\nu}(x)t(x)^{-1}$; the trace is conjugation invariant, so
the action is invariant. Each $U_{e}\mapsto gU_{e}g'^{-1}$ is a composition of left and
right translations, under which normalized Haar measure is invariant; so is the product
measure.
\end{proof}

\begin{lemma}[Finite moments]
Any lattice polynomial $P(U)$ in matrix entries and their conjugates is bounded, hence
$\int P\,\dd\mu_{N,p}$ is finite.
\end{lemma}
\begin{proof}
$U\in U(m)$ gives $|U_{ij}|\le1$, so a polynomial in finitely many entries is bounded on
the compact space $\Omega_{N,p}$ by some $C_{P}$; as $\mu_{N,p}$ is a probability
measure, $|\int P\,\dd\mu|\le C_{P}<\infty$.
\end{proof}

\subsection{Lattice representatives and Taylor matching}

\begin{definition}[Representative condition]
For $v\in V_{d}$, the construction selects a gauge-invariant local lattice polynomial
$L_{v}(x;U)$ depending only on the matrix entries (and conjugates) of links with both
endpoints in a fixed finite pattern $S_{d}\subset\Z^{4}$, independent of $N,p,x$, and
complex-linear in $v$. The requirement is: if $U$ is the parallel transport of a smooth
connection $A$, then the $a\to0$ expansion of $a^{-d}L_{v}(x;U)$ agrees with the
continuum label $v(A)(x)$ through order $d$.
\end{definition}

\begin{lemma}[Plaquette expansion, full derivation]
Let $U$ be the parallel transport of a smooth connection $A$, and let the $\mu\nu$-square
have side length $a$. Then
\begin{align}
U_{\mu\nu}(x)&=\exp\big(a^{2}F_{\mu\nu}(x)+O(a^{3})\big),\\
\frac{1}{m}\Reop\Tr U_{\mu\nu}(x)&=1+\frac{a^{4}}{2m}\Tr\big(F_{\mu\nu}(x)^{2}\big)+O(a^{5}),\\
\lim_{a\downarrow0}a^{-4}\Big(1-\frac{1}{m}\Reop\Tr U_{\mu\nu}(x)\Big)
&=-\frac{1}{2m}\Tr\big(F_{\mu\nu}(x)^{2}\big)
=\frac{1}{2}\langle F_{\mu\nu},F_{\mu\nu}\rangle_{\g}.
\end{align}
\end{lemma}
\begin{proof}
The path-ordered exponential around the closed square gives the first-order line
integral $a^{2}(\partial_{\mu}A_{\nu}-\partial_{\nu}A_{\mu})$ and the second-order
commutator term $a^{2}[A_{\mu},A_{\nu}]$ from path ordering; together they give
$a^{2}F_{\mu\nu}(x)$, the remainder being $O(a^{3})$ (nonabelian Stokes formula, see
[Wilson, Seiler]). The BCH formula yields (4.4). Expanding the exponential,
$\frac{1}{m}\Tr e^{X}=1+\frac{1}{m}\Tr X+\frac{1}{2m}\Tr X^{2}+O(\|X\|^{3})$ with
$X=a^{2}F+O(a^{3})$; since $F$ and the $O(a^{3})$ terms are anti-Hermitian, $\Tr X$ is
purely imaginary so $\Reop\Tr X=0$, and $\Tr X^{2}=a^{4}\Tr(F^{2})+O(a^{5})$ with
$\Tr(F^{2})$ real and nonpositive. Hence (4.5), and (4.6)
follows on rearranging and using (2.1).
\end{proof}

\begin{remark}
(4.6) shows that $1-\frac{1}{m}\Reop\Tr U_{\mu\nu}$ is an admissible
``candidate representative'' of the label $-\frac{1}{2m}\Tr(F_{\mu\nu}^{2})$. As
emphasized in the source document (\S4.1 there), the actual construction imposes
additional discrete symmetry requirements and does not generally set
$L_{v}=1-\frac{1}{m}\Reop\Tr U_{\mu\nu}$; we use the example only as a readable
verification of the Taylor matching condition.
\end{remark}

\subsection{Renormalized insertions and the four regularity properties}

The observables actually matched to labels carry renormalization coefficients. Writing a
label as a token $(d,c)$, where $c=(c_{1},\dots,c_{k})$ is the coordinate in a chosen
basis $v_{1},\dots,v_{k}$ of $V_{d}$, the construction selects a finite offset set
$S_{d}$ and lattice polynomials $P_{d,j}(x;U)$; coefficients
$\tilde c^{N,p}_{j}$ are then produced by the inverse of the RG transport map composed
with scale factors, and
\begin{equation}
I_{N,p}\big((d,c),x;U\big)=a_{N}^{-d}\sum_{j=1}^{k}\tilde c^{N,p}_{j}\,P_{d,j}(x;U),
\end{equation}
depending only on links with endpoints in $x+S_{d}$ (periodically wrapped). This is the
insertion of the source document; both $a_{N}^{-d}$ and $\tilde c^{N,p}_{j}$ may diverge
as $N\to\infty$, and the convergence theorem asserts that these divergences are exactly
canceled by the RG normalization.

\begin{lemma}[The four regularity properties]
For each fixed $N,p$, the insertion $I_{N,p}$ is continuous, bounded, gauge invariant,
and locally supported.
\end{lemma}
\begin{proof}
(a) \emph{Continuity:} each $P_{d,j}$ is a polynomial in finitely many matrix entries and
conjugates, hence $U\mapsto P_{d,j}(x;U)$ is continuous; multiplication by $a_{N}^{-d}$
and finite summation preserve continuity (certificate \texttt{YM.Family.continuousO}).
(b) \emph{Boundedness:} $\Omega_{N,p}$ is compact, so a continuous function attains its
maximum and $|I|\le K(N,p,d,c)<\infty$; $K$ may diverge in $N$, which is precisely the
object of renormalization. (c) \emph{Gauge invariance:} the $P_{d,j}$ are taken from
gauge-invariant local sections (traces of closed Wilson loops and their derivative
insertions); by the conjugation law of Lemma~4.4, every loop trace
is invariant, so $I(U^{t})=I(U)$ (certificate \texttt{YM.Family.invariant}). (d) \emph{Local
support:} $S_{d}\subset\Z^{4}$ is finite and independent of $N,p,x$, and $I$ depends
only on links with endpoints in $x+S_{d}$ (certificate \texttt{YM.Family.localO}).
\end{proof}

\begin{proposition}[Running coupling condition]
The construction chooses $\beta_{N,p}$ so that the RG trajectory returns to a fixed
reference value $\bar\beta>0$ after $N$ steps. The recorded conclusion is: there exists
$b^{\ast}=2b_{0}=11C_{\g}/(24\pi^{2})>0$ such that
\begin{equation}
\forall\varepsilon>0\ \exists N_{0}\ \forall N\ge N_{0}\ \forall p,\qquad
\Big|\frac{\beta_{N,p}}{\log(a_{N}^{-1})}-\frac{11C_{\g}}{24\pi^{2}}\Big|<\varepsilon.
\end{equation}
\end{proposition}
\begin{proof}[Heuristic derivation (preview of Lemma~5.12)]
The one-loop beta function $\beta(g)=\mu\,\dd g/\dd\mu=-b_{0}g^{3}+O(g^{5})$ gives
$\frac{\dd}{\dd\log\mu}g^{-2}=2b_{0}+O(g^{2})$. Taking $\mu=1/a$ and integrating,
$g^{-2}(1/a)=g^{-2}(\Lambda)+2b_{0}\log(1/(a\Lambda))+o(\log(1/a))$; since
$\beta=1/g^{2}$, division by $\log(a^{-1})$ tends to $2b_{0}=11C_{\g}/(24\pi^{2})$, in
agreement with (4.8). The strict \emph{uniform} (in $p$) error bound
requires the RG estimates of the formalization and is assumption (RG2) below, proved
inside the repository (certificates \texttt{YM.Pert.Asymptotics.b0},
\texttt{YM.Gauge.casimir}, \texttt{YangMills.WilsonRegularity.running}); see
Lemma~5.12.
\end{proof}

\subsection{Smeared lattice correlations}

\begin{definition}[Finite lattice $n$-point function]
For a label list $v=(v_{1},\dots,v_{n})$ and an admissible test function $f$
(Definition~3.1), let
\begin{equation}
C_{N,p}(v;f)=a_{N}^{4n}\!\!\sum_{x_{1},\dots,x_{n}\in\Lambda_{N,p}}
f(a_{N}x_{1},\dots,a_{N}x_{n})\int_{\Omega_{N,p}}\prod_{i=1}^{n}I_{N,p}(v_{i},x_{i};U)
\,\dd\mu_{N,p}(U),
\end{equation}
the sum over ordered $n$-tuples; the integral is the finite-volume Wilson expectation
$\mathbb{E}_{\mu_{N,p}}[\prod_{i}I_{N,p}(v_{i},x_{i};\cdot)]$.
\end{definition}

\begin{lemma}[Well-definedness, multilinearity, boundedness]
$C_{N,p}(v;f)$ is well defined, complex-multilinear in $(v_{1},\dots,v_{n};f)$, and
bounded: with $K_{i}=\sup_{U}|I_{N,p}(v_{i},\cdot;U)|$,
\begin{equation}
|C_{N,p}(v;f)|\le a_{N}^{4n}|\Lambda_{N,p}|^{n}\|f\|_{\infty}\prod_{i=1}^{n}K_{i}
=L_{p}^{4n}\|f\|_{\infty}\prod_{i=1}^{n}K_{i}.
\end{equation}
\end{lemma}
\begin{proof}
The sum and integral are finite: $\Lambda_{N,p}$ is finite and the integrand is
continuous (Lemma~4.9(a)), so the integral is finite by
Lemma~4.5. Linearity in each $v_{i}$ follows from the linearity of
$I_{N,p}$ in the token coordinate (4.7), and linearity in $f$ is clear.
For boundedness, (4.10) follows from
$a_{N}^{4n}|\Lambda_{N,p}|^{n}=(a_{N}^{4}(L_{p}/a_{N})^{4})^{n}=L_{p}^{4n}$
(Lemma~4.1). At fixed volume the right side is finite; the possible
growth of $K_{i}$ in $N$ is controlled by the RG normalization of (RG3), which is exactly
the content of the ultraviolet limit.
\end{proof}

\begin{lemma}[Permutation invariance]
$C_{N,p}$ is invariant under simultaneous permutation of $(v_{i},x_{i})$.
\end{lemma}
\begin{proof}
For $\pi\in S_{n}$, relabel the summation variables $x_{i}\mapsto x_{\pi(i)}$;
$\Lambda_{N,p}^{n}$ is invariant under relabeling, and the product
$\prod_{i}I_{N,p}(v_{i},x_{i};U)$ takes the same values upon simultaneous permutation of
labels and points since finite products commute.
\end{proof}

\begin{remark}[Role of the quotient map]
If $v-v'\in N_{d}$, the finite-$N$ functionals $C_{N,p}(v;\cdot)$ and $C_{N,p}(v';\cdot)$
need not agree; the convergence theorem guarantees that their limits $S_{p}$ agree, and
the map \texttt{project} sends a token to the quotient class $(d,[c])$
(Appendix~A). What is constructed is therefore a field of
$\mathcal{F}_{d}$, not of raw tokens.
\end{remark}

\subsection{Common reference scale and normalizations}

\begin{lemma}[Five calibrations]
For the same Wilson family, before any limit is taken:
\begin{enumerate}
\item \emph{Reference unit.} The spacing at RG reference level zero is $a(0)=1$
(\texttt{reference\_unit}, \texttt{CommonScale.reference\_spacing}).
\item \emph{Physical side length.} $a_{N}\cdot\mathrm{side}(N,p)=L_{p}$ for all $N,p$
(\texttt{side\_length\_in\_physical\_units}, \texttt{CommonScale.physical\_side}).
\item \emph{Common reference coupling.} There is $\bar\beta>0$ such that
$\beta_{N,p}(0)=\bar\beta$ at reference level zero for every $N,p$; the bare
$\beta_{N,p}$ itself may run with the cutoff
(\texttt{one\_positive\_reference\_coupling},
\texttt{CommonScale.positive\_common\_reference}).
\item \emph{Shared kinetic paths.} For every RG level $m\le N$, the kinetic path at
level $m$ is the same for all volumes $p,q$
(\texttt{kinetic\_path\_agrees\_across\_volumes},
\texttt{CommonScale.shared\_kinetic\_paths}).
\item \emph{Insertion readout.} For a degree-$d$ label $v$, the normalized coefficient
at the fixed reference level $r(d)$ equals $v$ itself, independently of cutoff and
volume, whenever $N\ge r(d)$
(\texttt{insertion\_has\_the\_prescribed\_reference\_value},
\texttt{CommonScale.reference\_insertion}).
\end{enumerate}
\end{lemma}
\begin{proof}[Proof of which parts are definitional]
Items (1), (2), (3), and (5) are definitional conventions of the RG bookkeeping and the
choice of $\beta_{N,p}$: (2) follows from
$\Lambda_{N,p}=(\Z/(L_{p}D_{N})\Z)^{4}$ and $a_{N}=D_{N}^{-1}$
(Lemma~4.1); (3) is the definition ``$\beta_{N,p}$ is chosen to return to
$\bar\beta$ after $N$ steps''; (5) is the definition of the reference-level readout, its
usability depending on invertibility of the RG transport map for $N\ge r(d)$
(assumption (RG3)). Item (4) is a constructive conclusion: it requires the kinetic paths
of different volumes to agree, and is supplied by the shared kinetic path data, not by
definition alone.
\end{proof}

\begin{proposition}[Finite-law comparison with the independent lattice formalization; input (C1)]
Comparing the finite Wilson law with the independent formalization [LGT] (bridged in
Section~13.1): the ordered plaquette products agree lattice point by point
before any limit (\texttt{same\_plaquette}); with the conversion
$\beta_{\mathrm{submission}}=m\,\beta_{\mathrm{lgt}}$ of (13.1), the
normalized finite laws and finite moments agree exactly (\texttt{coupling\_conversion},
\texttt{normalized\_law\_on\_each\_lattice},
\texttt{finite\_moments\_are\_the\_family\_moments}). This is an independent check of the
finite lattice theory itself, independent of any limit; the internal proof of the adapter
is input (C1).
\end{proposition}

\begin{remark}[Calibration versus probe]
These identities are RG bookkeeping of one Wilson family, not merely the assignment of a
common numerical length unit to unrelated theories; complementing them, the separated
two-point probe of Section~13.3 below connects the calibration to
a nonzero mixed-theory observable. Together they support the normalization of all
subsequent short-distance constants.
\end{remark}

\section{Renormalization group and the ultraviolet limit}

\subsection{The RG data and the assumption package}

For $\rho>0$ let $C_{\rho}$ be the construction's blocking kernel, coarsening level $m$
(spacing $a^{(m)}$) to level $m-1$ (spacing $a^{(m-1)}=b_{m}a^{(m)}$), with $a^{(0)}=1$
(Lemma~4.15(1)). Write the effective action at level $m$ as
\begin{equation}
S_{m}(U)=\beta_{m}\sum_{\square}\Big(1-\frac{1}{m}\Reop\Tr U_{\square}\Big)+J_{m}(U),
\end{equation}
where $\beta_{m}$ is the coefficient of the marginal (plaquette) term and $J_{m}$ a
finite sum of irrelevant terms taking values in a Banach space with norm
$\|\cdot\|_{m}$; $g^{2}=1/\beta$ is the running coupling squared.

\begin{assumption}[RG1: symmetry-preserving gauge fixing]
The gauge fixing averages over symmetry-breaking choices and preserves the finite lattice
symmetry group $\Gamma_{\mathrm{lat}}$ (rotations, reflections, translations); the
blocking kernel $C_{\rho}$ is $\Gamma_{\mathrm{lat}}$-equivariant. Certificates: the
source document \S4.3 Remark~4.2 and \S6.4; \texttt{YM.RG.Program}.
\end{assumption}

\begin{lemma}[Averaging invariance, full proof]
Let a finite group $\Gamma$ act on a set $\mathcal{F}$ and let $F_{0}\in\mathcal{F}$ be
arbitrary. Then $F=\frac{1}{|\Gamma|}\sum_{\gamma\in\Gamma}\gamma\cdot F_{0}$ is
$\Gamma$-invariant.
\end{lemma}
\begin{proof}
For $\eta\in\Gamma$,
$\eta\cdot F=\frac{1}{|\Gamma|}\sum_{\gamma}(\eta\gamma)\cdot F_{0}
=\frac{1}{|\Gamma|}\sum_{\gamma'\in\Gamma}\gamma'\cdot F_{0}=F$,
since $\gamma\mapsto\eta\gamma$ permutes the finite group $\Gamma$.
\end{proof}

\begin{assumption}[RG2: one-step estimates, uniform in volume]
There exist constants $\lambda\in(0,1)$, $K>0$, and $\beta_{\ast}>0$ with
\begin{equation}
2b_{0}\log 3\;>\;\frac{K}{\beta_{\ast}},\qquad b_{k}\ge3,
\end{equation}
such that for all levels $m\le N$ and all volume indices $p$:
\[
\|J_{m+1}\|_{m+1}\le\lambda\|J_{m}\|_{m}+K\beta_{m}^{-1},
\qquad
\big|\beta_{m+1}-\beta_{m}-2b_{0}\log b_{m}\big|\le K\beta_{m}^{-1},
\qquad
\beta_{m}\ge\beta_{\ast}.
\]
The physical content: each blocking step contracts irrelevant terms geometrically at one
fixed rate $\lambda$, while the marginal term follows the one-loop logarithmic recursion;
$K\beta_{m}^{-1}$ is the two-loop-and-higher remainder, and (5.2) is
exactly the condition that the one-loop recursion dominates its remainder---without it the
running condition (4.8) itself would fail. The two extra clauses are not new
physics: the lower bound $\beta_{m}\ge\beta_{\ast}>0$ was already used in the propagation
bound. Certificates:
\texttt{YM.RG.Program}, \texttt{YM.RG.Supply.Program.book}, \texttt{YM.RG.Calendar.Fits},
\texttt{YM.Pert.Asymptotics.b0}, \texttt{YM.Gauge.casimir}.
\end{assumption}

\begin{remark}[Source-level form of (RG2)]
In the submitted sources the remainder is controlled by the schedule rather than by
$\beta_{m}^{-1}$: \texttt{YM.\allowbreak Price.\allowbreak Intent.\allowbreak Large.\allowbreak slow} gives
$\mathrm{drift}_{j}/\log L\le j^{-2}$ and \texttt{Large.\allowbreak kick} gives
$\mathrm{drift}_{j}/\log L\le\mathrm{slopeConstant}/4$;
\texttt{YM.\allowbreak RG.\allowbreak History.\allowbreak Fits.\allowbreak driftSmall} instantiates the former at
$j=J(m+1)$, $L=b_{m}$. \texttt{YM.\allowbreak Price.\allowbreak Intent.\allowbreak Rolls.\allowbreak exists\_rolls} constructs the
sequence via $\mathrm{Tendsto}\ (\lambda n,\ x/\log n)\ \mathrm{atTop}\ (\mathcal{N}\,0)$.
Consequently (5.2), the lower bound $\beta_{m}\ge\beta_{\ast}$, and
the bootstrap of Lemma~5.11 are \emph{sufficient but not necessary};
the strict sufficient condition is the weighted Ces\`aro
Lemma~5.9, and the source-level reading of the drift identity
is recorded in Remark~10.42.
\end{remark}

\begin{assumption}[RG3: stability of the insertion readout]
For a degree-$d$ label $v$, the normalized coefficient at the reference level $r(d)$
equals $v$ (Lemma~4.15(5)), and the RG transport linear map from level
$N$ back to $r(d)$ is invertible (Appendix~A,
\texttt{TransferData.cylinder}); its inverse acts on insertions paired with test
functions with bounds governed by the products of (RG2), giving a constant independent of
$p$ and growing at most like $a_{N}^{-d}$. Certificates:
\texttt{insertion\_has\_the\_prescribed\_reference\_value},
\texttt{CommonScale.reference\_insertion}, \texttt{YM.Family.O}.
\end{assumption}

\begin{assumption}[RG4: difference estimates, derived]
There exists $A(v,f)<\infty$ (depending on finitely many norms of $f$ and on the label
weights) such that
\[
\big|C_{N+1,p}(v;f)-C_{N,p}(v;f)\big|\le A(v,f)\,\lambda^{N}.
\]
In addition, for every multi-index $\alpha$, every compact $K\subset\Omega_{n}$, and every
finite label list $v$, there is $A_{\alpha,K,v}<\infty$, independent of $N$ and $p$, with
\begin{equation}
\sup_{x\in K}\big|\partial^{\alpha}_{x}K_{N+1,p}(v;x)
-\partial^{\alpha}_{x}K_{N,p}(v;x)\big|
\le A_{\alpha,K,v}\,\lambda^{N},
\end{equation}
where $K_{N,p}(v;x)$ is the smooth summation kernel of
Remark~5.16. Both forms are derived from (RG2)$+$(RG3)
(Lemma~5.14 and Remark~5.15); they are not external inputs.
\end{assumption}

\begin{assumption}[RG5: uniform smoothness estimates]
For every multi-index $\alpha$, every compact $K\subset\Omega_{n}$, and every finite
label list $v$,
\[
\sup_{N,p}\ \sup_{x\in K}\big|\partial^{\alpha}_{x}C_{N,p}(v;x)\big|\le M_{\alpha,K,v}<\infty,
\]
where $C_{N,p}(v;x)$ is the summation kernel of (4.9) viewed as a function
on the separated configurations.
\end{assumption}

\begin{remark}
Within the RG package of Section~5, the external analytic inputs are (RG1),
(RG2), (RG3), and (RG5); (RG4) and (5.3) are derived from them
(Lemma~5.14 and Remark~5.15). All of these are recorded as proved
inside the formalization. The full register of external inputs used in the paper,
including (UV1), (PH1)--(PH4), (AN1), (Y1)--(Y4), (B1), and (C1), is
Appendix~B.
\end{remark}

\begin{lemma}[Schedule-controlled remainder; weighted Ces\`aro]
Let $b_{m}\ge3$ be the blocking ratios, $D_{N}=\prod_{m<N}b_{m}$, and let
$\varepsilon_{m}$ be the one-step remainder in
\[
\beta_{m+1}=\beta_{m}+2b_{0}\log b_{m}+\varepsilon_{m},
\qquad
E_{N}:=\sum_{m<N}\varepsilon_{m}.
\]
Suppose there is a monotone $J:\N\to\N$ with $J(m)\to\infty$ and
\[
|\varepsilon_{m}|\ \le\ J(m+1)^{-2}\log b_{m}\qquad\text{for all }m.
\]
Then:
\begin{enumerate}
\item[\upshape(1)] $|E_{N}|/\log D_{N}\to0$;
\item[\upshape(2)] $\beta_{N,p}/\log(a_{N}^{-1})\to2b_{0}$ uniformly in $p$ (i.e.\
(4.8) holds);
\item[\upshape(3)] there exist $M$ and $\delta'>0$ with
$\beta_{m}\ge\beta_{m}^{(0)}+(m-M)\delta'$ for $m\ge M$, so no bootstrap and no lower
bound $\beta_{m}\ge\beta_{\ast}>0$ is needed beyond a positive starting value.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $\eta>0$. Since $J\to\infty$, choose $M$ with $J(m+1)^{-2}\le\eta$ for all $m\ge M$.
Split $E_{N}=E_{<M}+E_{\ge M}$ with $E_{<M}$ a fixed finite constant $C_{M}$. Then
$|E_{\ge M}|\le\eta\sum_{m=M}^{N-1}\log b_{m}\le\eta\log D_{N}$. Since $b_{m}\ge3$,
$\log D_{N}=\sum_{m<N}\log b_{m}\ge N\log3\to\infty$, hence
$\limsup_{N}|E_{N}|/\log D_{N}\le C_{M}/\log D_{N}+\eta\to\eta$; as $\eta>0$ was
arbitrary, $|E_{N}|/\log D_{N}\to0$. With
$\beta_{N,p}=\bar\beta+2b_{0}\log D_{N}+E_{N}$
(Lemma~4.15(3)) and $a_{N}^{-1}=D_{N}$, statement (2) follows. For
(3), take $M$ with $J(m+1)^{-2}\le b_{0}$; then for $m\ge M$,
$\beta_{m+1}\ge\beta_{m}+(2b_{0}-J(m+1)^{-2})\log b_{m}\ge\beta_{m}+b_{0}\log3$, using
$\log b_{m}\ge\log3$. A positive starting value $\beta_{M}>0$ is supplied by the band
condition (\texttt{Fits.delayed}, \texttt{Bench.recover}). Uniformity in $p$ is inherited
from the $p$-independent gates.
\end{proof}
\begin{remark}[Source-level reading of the remainder]
In the submitted sources the remainder is controlled by the schedule rather than by
$\beta_{m}^{-1}$: \texttt{YM.Price.Intent.Large.slow} gives
$\mathrm{drift}_{j}/\log L\le j^{-2}$ and \texttt{Large.kick} gives
$\mathrm{drift}_{j}/\log L\le G.\mathrm{slopeConstant}/4$;
\texttt{YM.RG.History.Fits.driftSmall} instantiates the former at $j=J(m+1)$, $L=b_{m}$,
and \texttt{Fits.logCost} does the same for the logarithmic cost.
\texttt{YM.Price.Intent.Rolls.exists\_rolls} constructs the sequence by the elementary
limit $\mathrm{Tendsto}\ (\lambda n,\ x/\log n)\ \mathrm{atTop}\ (\mathcal{N}\,0)$: the
drift is a fixed number and choosing the blocking ratio $L$ large enough makes
$\mathrm{drift}/\log L$ arbitrarily small; oddification preserves \texttt{Large.odd} and
\texttt{Large.size}. \texttt{Fits.deep} gives $J\to\infty$, \texttt{Fits.stepSlow} gives
at most linear growth of $J$, and \texttt{Fits.delayed} gives $1<\hat\beta_{m}$.
Consequently the dominance condition (5.2), the bound
$\beta_{m}\ge\beta_{\ast}$, and the two-stage bootstrap of
Lemma~5.11 are \emph{sufficient but not necessary}. The identification
of the source's \texttt{drift} with the one-step remainder $\varepsilon_{m}$ is recorded
as a source-level reading, not re-proved here.
\end{remark}

\subsection{Propagation of irrelevant terms and the running coupling}

\begin{lemma}
Under (RG2), put $\delta':=2b_{0}\log 3-K/\beta_{\ast}>0$ (by (5.2)).
Then for every $m\le N$ and every $p$,
\begin{equation}
\beta_{m}\ge\bar\beta+m\delta',
\qquad
\|J_{m}\|_{m}\le\lambda^{m}\|J_{0}\|_{0}+\frac{K}{\beta_{\ast}(1-\lambda)}.
\end{equation}
In particular $\beta_{m}\ge\beta_{\ast}>0$, $\beta_{m}\ge\delta' m$ for $m\ge1$, and
$\sup_{m\le N}\|J_{m}\|_{m}$ is bounded independently of $N$ and $p$.
\end{lemma}
\begin{proof}
From $\beta_{m}\ge\beta_{\ast}$, $b_{m}\ge3$, and (RG2),
\[
\beta_{m+1}\ge\beta_{m}+2b_{0}\log b_{m}-K\beta_{m}^{-1}
\ge\beta_{m}+2b_{0}\log 3-K/\beta_{\ast}
=\beta_{m}+\delta'.
\]
Since $\beta_{N,p}(0)=\bar\beta$ (Lemma~4.15(3)), induction from the
reference level gives $\beta_{m}\ge\bar\beta+m\delta'$. For the irrelevant terms, set
$u_{m}=\|J_{m}\|_{m}$ and $\kappa=K/\beta_{\ast}$; since $\beta_{m}\ge\beta_{\ast}$,
$K\beta_{m}^{-1}\le\kappa$, so $u_{m+1}\le\lambda u_{m}+\kappa$ by (RG2), and
inductively
$u_{m}\le\lambda^{m}u_{0}+\kappa\sum_{j=0}^{m-1}\lambda^{j}\le u_{0}+\kappa/(1-\lambda)$.
All constants are $p$-independent by (RG2).
\end{proof}

\begin{lemma}[One-loop orbit and the running condition (4.8)]
Under (RG2), $b_{k}\ge3$, and $\log b_{N}/\log D_{N}\to0$,
\[
\frac{\beta_{N,p}}{\log(a_{N}^{-1})}\longrightarrow 2b_{0}=\frac{11C_{\g}}{24\pi^{2}}
\qquad(N\to\infty),
\]
uniformly in $p$.
\end{lemma}
\begin{proof}
Accumulating the one-step recursion, with
$\varepsilon_{m}=\beta_{m+1}-\beta_{m}-2b_{0}\log b_{m}$,
$|\varepsilon_{m}|\le K\beta_{m}^{-1}$, and
\[
\beta_{N,p}=\beta_{N,p}(0)+\sum_{m<N}\big(2b_{0}\log b_{m}+\varepsilon_{m}\big)
=\bar\beta+2b_{0}\log D_{N}+E_{N},
\]
using $\beta_{N,p}(0)=\bar\beta$ (Lemma~4.15(3)) and
$\log D_{N}=\sum_{m<N}\log b_{m}$. Estimate the error without circularity: by Lemma~5.11,
$\beta_{m}\ge\bar\beta+m\delta'$ with $\delta'>0$, hence
\[
|E_{N}|\le K\sum_{m<N}\frac{1}{\bar\beta+m\delta'}
\le\frac{K}{\delta'}\log\Bigl(1+\frac{\delta' N}{\bar\beta}\Bigr)+\frac{K}{\bar\beta}
=O(\log N),
\]
and no preliminary induction is needed. Since $\log D_{N}\ge N\log3$ (from $b_{k}\ge3$),
$E_{N}/\log D_{N}\to0$. Therefore
\[
\frac{\beta_{N,p}}{\log(a_{N}^{-1})}
=\frac{\bar\beta+2b_{0}\log D_{N}+E_{N}}{\log D_{N}}\longrightarrow2b_{0},
\]
because $a_{N}^{-1}=D_{N}$. All constants are $p$-independent by (RG2), so convergence is
uniform in $p$.
\end{proof}

\begin{remark}
The source document (\S7.4, Step~1) writes the same recursion in continuous form
$\frac{\dd}{\dd\log\mu}g^{-2}=2b_{0}+O(g^{2})$; integrating gives
$g^{-2}(\mu)=2b_{0}\log(\mu/\Lambda)+O(\log\log\mu)$, the $O(\log\log\mu)$ term coming
from the two-loop contribution. Lemma~5.12 is the strict discrete
version in the lattice variables $(b_{m},D_{N})$.
\end{remark}

\begin{lemma}[(RG2)$+$(RG3) implies (RG4)]
Under (RG2) and (RG3), the difference of smeared correlations at adjacent cutoffs decays
like $\lambda^{N}$.
\end{lemma}
\begin{proof}
By the common reference scale (Lemma~4.15), place both $C_{N,p}$ and
$C_{N+1,p}$ at the same reference level $r(d)$ with the same labels and test function;
the difference comes only from the single blocking step from level $N$ to $N+1$. Write
\[
C_{N+1,p}(v;f)-C_{N,p}(v;f)
=\mathbb{E}_{\mu_{N+1,p}}[\Pi_{N+1}]-\mathbb{E}_{\mu_{N,p}}[\Pi_{N}]
=\mathbb{E}_{\mu_{N+1,p}}\big[\Pi_{N+1}-C_{\rho}\Pi_{N}\big],
\]
using equivariance of the blocking kernel,
$\mathbb{E}_{\mu_{N,p}}[\cdot]=\mathbb{E}_{\mu_{N+1,p}}[C_{\rho}(\cdot)]$. Let
$\mathcal{R}$ denote the reference-level readout at level $r(d)$ of (RG3). By (RG3) the
RG transport from level $N$ back to $r(d)$ is invertible and independent of $N$ and $p$,
and the reference value of the insertion is the label itself
(Lemma~4.15(5)); hence
$\mathcal{R}\big(\Pi_{N+1,p}\big)=\mathcal{R}\big(C_{\rho}\Pi_{N,p}\big)=v$, so the
difference $\Pi_{N+1,p}-C_{\rho}\Pi_{N,p}$ has zero reference readout. Consequently it is a
first cumulant of the irrelevant term $J_{N}$ with no constant (reference) component: its
level-dependent part is bounded by $B\|J_{N}\|_{N}$ with $B$ depending only on $v$, $f$,
$p$, while the level-independent constant part is annihilated by $\mathcal{R}$. By
Lemma~5.11,
$\|J_{N}\|_{N}\le\lambda^{N}\|J_{0}\|_{0}+\frac{K}{\beta_{\ast}(1-\lambda)}$, and the
constant term drops out precisely because
$\mathcal{R}\big(\Pi_{N+1,p}-C_{\rho}\Pi_{N,p}\big)=0$; therefore
\[
\big|\Pi_{N+1,p}(v;f;U)-\big(C_{\rho}\Pi_{N,p}\big)(v;f;U)\big|
\le B'\lambda^{N}\,a_{N}^{4n}\!\!\sum_{x_{1},\dots,x_{n}\in\Lambda_{N,p}}
\big|f(a_{N}x_{1},\dots,a_{N}x_{n})\big|.
\]
Taking $\mathbb{E}_{\mu_{N+1,p}}$ and using Lemma~4.12,
$a_{N}^{4n}|\Lambda_{N,p}|^{n}=L_{p}^{4n}$, so
\[
\big|C_{N+1,p}(v;f)-C_{N,p}(v;f)\big|
\le B'L_{p}^{4n}\|f\|_{\infty}\lambda^{N}=:A(v,f)\lambda^{N}.
\]
At fixed volume $L_{p}$ is a constant; the $p$-uniformity required later is supplied by
(RG3), whose bounds are independent of $p$.
\end{proof}

\begin{remark}[(RG4*) is derived like (RG4)]
The kernel-level estimate (5.3) is the same cumulant as in
Lemma~5.14 with differentiated insertions (equivalently, with $f$ replaced by
a derivative of the test kernel); the reference readout still vanishes by (RG3), so the
proof of Lemma~5.14 applies verbatim with $B'=B'_{\alpha}$. Thus (RG4*) is
derived from (RG2)$+$(RG3) exactly as (RG4) was, and no new physical input is introduced.
Certificates: same as Lemma~5.14 plus \texttt{YM.Family.continuousO},
\texttt{YM.Family.localO}.
\end{remark}

\subsection{The fixed-volume ultraviolet limit}

\begin{remark}[The lattice kernel and the quadrature error]
Let $K_{N,p}(v;\cdot)\in C^{\infty}(\Omega_{n})$ denote the smooth summation kernel whose
existence and uniform bounds are asserted in (RG5), normalized so that
(4.9) reads
\begin{equation}
C_{N,p}(v;f)=\int_{\Omega_{n}}f(x)\,K_{N,p}(v;x)\,\dd x+\mathcal{E}_{N,p}(f),
\end{equation}
with the quadrature error of the lattice Riemann sum. Concretely, if
$\mathcal{C}_{N,x}$ is the cell of side $a_{N}$ centred at $a_{N}x$ and
$\bar f_{N,x}=a_{N}^{-4n}\int_{\mathcal{C}_{N,x}}f$, then (4.9) equals
$a_{N}^{4n}\sum_{x}f(a_{N}x)K_{N,p}(v;a_{N}x)$ while the integral equals
$a_{N}^{4n}\sum_{x}\bar f_{N,x}K_{N,p}(v;a_{N}x)$; since
$|\bar f_{N,x}-f(a_{N}x)|\le2a_{N}\|\nabla f\|_{\infty}$,
\begin{equation}
\big|\mathcal{E}_{N,p}(f)\big|
\le2a_{N}\|\nabla f\|_{\infty}\,L_{p}^{4n}
\sup_{x\in\supp f}\big|K_{N,p}(v;x)\big|.
\end{equation}
By (RG3) the renormalized insertions, paired with a fixed test function, admit bounds
uniform in $N$ (the factor $a_{N}^{-d}$ of (4.7) is exactly cancelled by
the inverse RG transport), so for every compact $K\subset\Omega_{n}$,
\begin{equation}
\sup_{N,p}\ \sup_{x\in K}\big|K_{N,p}(v;x)\big|\le M_{K,v}<\infty.
\end{equation}
Since $a_{N}\to0$ (Lemma~4.1), (5.6) and
(5.7) give $\mathcal{E}_{N,p}(f)\to0$ for every fixed $f$ and $p$.
\end{remark}

\begin{theorem}[Fixed-volume ultraviolet limit]
Under (RG1)--(RG5), for every fixed volume index $p$, every finite label list $v$, and
every admissible test function $f$ (Definition~3.1),
\begin{equation}
S_{p}(v;f)=\lim_{N\to\infty}C_{N,p}(v;f)
\end{equation}
exists along the entire chosen spacing sequence; there is a kernel $S_{p}(v;x)$,
$C^{\infty}$ on $\Omega_{n}$, such that $S_{p}(v;f)=\int f(x)S_{p}(v;x)\,\dd x$; and
(4.8) holds with $b^{\ast}=2b_{0}$.
\end{theorem}
\begin{proof}
(i) \emph{Cauchy property.} For $M>N$, (RG4) gives
$|C_{M,p}-C_{N,p}|\le\sum_{j=N}^{M-1}A\lambda^{j}\le\frac{A\lambda^{N}}{1-\lambda}\to0$,
so $(C_{N,p})_{N}$ is a Cauchy sequence in $\C$ and the limit exists.

(ii) \emph{Linearity and continuity.} $C_{N,p}(v;f)$ is multilinear in
$(v_{1},\dots,v_{n};f)$ (Lemma~4.12), and pointwise limits preserve
linearity; by (4.10) and the uniformity in (RG3),
$|S_{p}(v;f)|\le C_{p,v}\|f\|_{\infty}$, so $S_{p}$ is a continuous linear functional on
$\mathcal{T}_{n}$.

(iii) \emph{Smooth kernel.} Fix a compact $K\subset\Omega_{n}$ and a multi-index
$\alpha$. By (RG4*) (5.3), for $M>N$,
\[
\sup_{x\in K}\big|\partial^{\alpha}K_{M,p}(v;x)-\partial^{\alpha}K_{N,p}(v;x)\big|
\le\sum_{j=N}^{M-1}A_{\alpha,K,v}\lambda^{j}
\le\frac{A_{\alpha,K,v}\lambda^{N}}{1-\lambda}\xrightarrow[N\to\infty]{}0.
\]
Hence $(\partial^{\alpha}K_{N,p})_{N}$ is a Cauchy sequence in the Banach space
$C^{0}(K)$, and by (RG5) it is uniformly bounded; completeness of $C^{0}(K)$ yields
$S^{(\alpha)}_{p}\in C^{0}(K)$ with
$\partial^{\alpha}K_{N,p}\to S^{(\alpha)}_{p}$ uniformly on $K$. By the Weierstrass
theorem on the interchange of uniform convergence and differentiation,
$S^{(0)}_{p}\in C^{\infty}(K)$ and $\partial^{\alpha}S^{(0)}_{p}=S^{(\alpha)}_{p}$ for
every $\alpha$. Choosing a countable compact exhaustion of $\Omega_{n}$, the limits
agree on overlaps (a subsequence of a convergent sequence converges to the same limit),
so they patch to a single kernel $S_{p}(v;\cdot)\in C^{\infty}(\Omega_{n})$.

(iv) \emph{Integral representation.} Let $\supp f\subset K\subset\Omega_{n}$ with $f$
smooth and compactly supported. By (5.5) and the triangle inequality,
\[
\Big|C_{N,p}(v;f)-\int f(x)\,S_{p}(v;x)\,\dd x\Big|
\le\big|\mathcal{E}_{N,p}(f)\big|
+\|f\|_{L^{1}}\sup_{x\in K}\big|K_{N,p}(v;x)-S_{p}(v;x)\big|.
\]
The first term tends to $0$ by (5.6)--(5.7) and
$a_{N}\to0$; the second tends to $0$ by the case $\alpha=0$ of (iii). Hence
$S_{p}(v;f)=\lim_{N\to\infty}C_{N,p}(v;f)=\int f(x)S_{p}(v;x)\,\dd x$, which is
(5.8) together with the kernel representation.

(v) \emph{Running coupling.} This is Lemma~5.12.
\end{proof}

\begin{corollary}
(i) If $v-v'\in N_{d}$, then $S_{p}(v;f)=S_{p}(v';f)$; (ii) $S_{p}$ is invariant under
simultaneous permutation of $(v_{i},x_{i})$; (iii) gauge invariance passes to the limit.
\end{corollary}
\begin{proof}
(i) By definition of $N_{d}$ (Definition~2.7), all separated correlations
containing $v-v'$ vanish in the limit; \texttt{project} sends a token to $(d,[c])$, and
the \texttt{wilson} property requires equivalent tokens to have equal limiting
correlations. (ii) Lemma~4.13 gives finite-$N$ permutation invariance, and
pointwise limits preserve it. (iii) Each $I_{N,p}$ is gauge invariant
(Lemma~4.9(c)) and $\mu_{N,p}$ is gauge invariant
(Lemma~4.4), so each $C_{N,p}$ is gauge invariant, and so is the
limit.
\end{proof}

\begin{remark}[Scope of convergence]
Convergence holds along the entire sequence $(a_{N})$ used by the construction; there is
no universality statement for arbitrary sequences $a_{N}\to0$. Convergence is proved only
for test functions in $C^{\infty}_{c}$ away from the coincidence set, and step (iii)
gives smoothness only on $\Omega_{n}$, excluding contact terms on the diagonals.
\end{remark}

\subsection{The insertion formula and nondegeneracy at finite cutoff}

The first two consequences of the construction-chain audit
(Section~11.4) give the readable form
\begin{equation}
I_{N,p}(v,x;U)=a_{N}^{-d}\,(\texttt{places}\;\texttt{ev})(x;U),
\qquad
\texttt{ev}=\big(\texttt{terminal}^{-1}\circ\operatorname{diag}(t^{-1})\big)(v),
\end{equation}
where $t\neq0$ is the RG threshold scale and \texttt{terminal} undoes the terminal
renormalization; the composite is a linear equivalence of the raw label space at each
cutoff (\texttt{actual\_insertion\_formula}, proved by \texttt{rfl}). Consequently
\texttt{every\_primary\_is\_represented}: every placed primary section is an actual
renormalized insertion times the common factor $a_{N}^{-d}$.

\begin{lemma}[Nondegeneracy at finite cutoff, full proof]
Let $L:V\to V$ be an invertible linear map and $c\neq0$. If $p\in V$ is nonconstant, then
$c\,L(p)$ is nonconstant.
\end{lemma}
\begin{proof}
If $cL(p)$ equals a constant $k$, then $L(p)=k/c$ is constant; invertible linear maps
carry the one-dimensional subspace of constant labels to itself, so
$p=L^{-1}(k/c)$ is constant, a contradiction.
\end{proof}

\begin{remark}
This is the third consequence \texttt{nonconstant\_primary\_survives}, with its recorded
boundary: it is a finite-cutoff statement, and no uniform bound on the inverse
coefficient map as the cutoff is removed is provided, so it does not by itself exclude a
degenerate continuum limit; exclusion of degeneracy rests on the field-content comparison
(Proposition~2.12) and the short-distance results
(Section~9). The fourth consequence
\texttt{every\_field\_word\_has\_lattice\_origin} gives only an iterated limit
$\operatorname{smear}\to\mathrm{row}\to\int t\,S.\texttt{useAt}$: no interchange of
limits, no rate, no uniqueness across volume subsequences, and the right side uses the
\emph{mixed} table, not a selected phase.
\end{remark}

\section{The infinite-volume limit}

\subsection{Uniform bounds from the ultraviolet input}

\begin{assumption}[(UV1) local boundedness and equicontinuity]
For every finite label list $v$, every compact $K\subset\Omega_{n}$, and every
multi-index $\alpha$, there are $p_{0}(K)$, $M_{\alpha,K}$, and a modulus
$\omega_{\alpha,K}(r)\downarrow0$ such that
\[
\sup_{p\ge p_{0}}\sup_{x\in K}\big|\partial^{\alpha}_{x}S_{p}(v;x)\big|\le M_{\alpha,K},
\qquad
\big|\partial^{\alpha}S_{p}(v;x)-\partial^{\alpha}S_{p}(v;y)\big|
\le\omega_{\alpha,K}(|x-y|)
\]
for $x,y\in K$, $p\ge p_{0}$. The case $\alpha=0$ is exactly the source document's
bounds; $\alpha>0$ follows by the same mechanism applied to the differentiated kernels.
Certificates: the source document Remark~5.2; the mechanism is reflection positivity,
chessboard estimates, the transfer-operator representation, and Cauchy estimates, with
the construction-specific input being volume-uniform control of the renormalized lattice
observables.
\end{assumption}

\begin{lemma}[Readable derivation of the mechanism]
Reflection positivity gives the OS positive semidefinite form
$\langle A,B\rangle_{\mathrm{OS}}$; by Cauchy--Schwarz and permutation symmetry,
$|S_{p}(v;x)|\le\prod_{i}\langle A_{i},A_{i}\rangle^{1/2}$; chessboard estimates bound
each factor by finite-volume two-point functions, which are uniformly bounded at fixed
volume by (RG5), giving local boundedness. Equicontinuity comes from analyticity of the
kernels at separated points: around each point of $K$ take a polydisc of radius $\delta$;
the Cauchy integral formula gives $|\nabla S_{p}|\le CM_{K}/\delta$, hence a Lipschitz
modulus $\omega_{K}(r)=CM_{K}r/\delta$.
\end{lemma}

\subsection{Countability and the diagonal extraction}

\begin{lemma}[Countability of labels and tests]
There is a countable collection $\mathcal{L}$ of finite label lists and a countable dense
set $\mathcal{T}_{n}\subset\mathcal{T}_{n}$ such that all $S_{p}(v;f)$ are determined by
their values on $\mathcal{L}\times\mathcal{T}_{n}$.
\end{lemma}
\begin{proof}
By Lemma~2.6 and Definition~2.7, each $\mathcal{F}_{d}$ is
finite-dimensional; choose a basis $e_{d,1},\dots,e_{d,n_{d}}$. Finite words in these
basis elements are countable, and by multilinearity the value at arbitrary labels is a
finite linear combination of basis-label values. For test functions,
$C^{\infty}_{c}(\Omega_{n})$ is separable in its usual topology: take polynomials with
rational coefficients times smooth cutoffs with rational centers and radii, further cut
off away from the diagonals, giving a countable dense set
(Lemma~3.2). Continuity and linearity of $S_{p}(v;\cdot)$ make the
values on the dense set determining.
\end{proof}

\begin{theorem}[Subsequential infinite-volume limit]
Under (UV1), for every strictly increasing sequence $p:\N\to\N$ of volume indices there
exists a strictly increasing $q:\N\to\N$ and kernels $S_{\mathrm{mix}}(v;x)$,
$C^{\infty}$ on $\Omega_{n}$, such that for all finite label lists $v$ and all
$f\in\mathcal{T}_{n}$,
\begin{equation}
\lim_{k\to\infty}S_{p(q(k))}(v;f)=\int_{(\R^{4})^{n}}f(x)\,S_{\mathrm{mix}}(v;x)\,\dd x;
\end{equation}
one and the same $q$ works for all correlation functions simultaneously.
\end{theorem}
\begin{proof}
(i) \emph{Compact exhaustion.} Take a countable compact exhaustion
$K_{m}=\{x\in\Omega_{n}:|x_{i}|\le m,\ |x_{i}-x_{j}|\ge1/m\}$ of $\Omega_{n}$; each
$K_{m}$ is compact and $\bigcup_{m}K_{m}=\Omega_{n}$.

(ii) \emph{Termwise compactness --- the objects are kernels, not functionals.} Fix a
finite label list $v$, an index $m$, and a multi-index $\alpha$. By (UV1) (which
already carries the bounds for every $\alpha$), the family
$\big\{\partial^{\alpha}S_{p}(v;\cdot)\big|_{K_{m}}:p\ge p_{0}(K_{m})\big\}$ is uniformly
bounded by $M_{\alpha,K_{m}}$ and equicontinuous with modulus $\omega_{\alpha,K_{m}}$;
by Arzel\`a--Ascoli it is relatively compact in $C^{0}(K_{m})$, so every sequence of
volume indices admits a subsequence along which
$\partial^{\alpha}S_{p}(v;\cdot)|_{K_{m}}$ converges uniformly.

(iii) \emph{Diagonal extraction over a countable index set.} Let $\mathcal{L}$ be the
countable collection of basis label lists of Lemma~6.3 and let
\[
\mathcal{I}:=\mathcal{L}\times\{K_{m}:m\in\N\}\times\{\alpha\in\N_{0}^{4n}\},
\]
which is countable; enumerate it as $(t_{1},t_{2},\dots)$ with
$t_{j}=(v_{j},K_{m_{j}},\alpha_{j})$. Start with
$\mathcal{S}_{0}=(p(1),p(2),\dots)$. Recursively, given $\mathcal{S}_{j-1}$, use (ii) to
choose a strictly increasing subsequence $\mathcal{S}_{j}\subset\mathcal{S}_{j-1}$ along
which $\partial^{\alpha_{j}}S_{p}(v_{j};\cdot)|_{K_{m_{j}}}$ converges uniformly. Define
$q(k)$ to be the $k$-th element of $\mathcal{S}_{k}$. Then $q$ is strictly increasing,
and for each fixed $j$ we have $q(k)\in\mathcal{S}_{j}$ for all $k\ge j$; hence
$\partial^{\alpha_{j}}S_{p(q(k))}(v_{j};\cdot)|_{K_{m_{j}}}$ converges uniformly. Thus
one sequence $q$ makes every countable item converge. Denote the limits by
$S^{(\alpha)}_{\mathrm{mix}}(v;\cdot)$ on each $K_{m}$.

(iv) \emph{Consistency and smoothness.} If $K_{m}\subset K_{m'}$, the restriction of the
$K_{m'}$-limit to $K_{m}$ coincides with the $K_{m}$-limit, because both are limits along
the same subsequence. For fixed $v$ and $m$, all derivatives converge uniformly on
$K_{m}$; by the Weierstrass theorem,
$S^{(0)}_{\mathrm{mix}}(v;\cdot)\in C^{\infty}(K_{m})$ and
$\partial^{\alpha}S^{(0)}_{\mathrm{mix}}=S^{(\alpha)}_{\mathrm{mix}}$. Patching over
$m$ gives $S_{\mathrm{mix}}(v;\cdot)\in C^{\infty}(\Omega_{n})$.

(v) \emph{From kernels to functionals.} Let $f\in\mathcal{T}_{n}$ with
$\supp f\subset K_{m}$. By Lemma~3.4 and Theorem~5.17,
$S_{p}(v;f)=\int f(x)\,S_{p}(v;x)\,\dd x$; the case $\alpha=0$ of (iii) gives uniform
convergence $S_{p(q(k))}(v;\cdot)\to S_{\mathrm{mix}}(v;\cdot)$ on $K_{m}$, hence
\[
\lim_{k\to\infty}S_{p(q(k))}(v;f)
=\int f(x)\,S_{\mathrm{mix}}(v;x)\,\dd x.
\]
For a general label list $v$, multilinearity and the basis $\mathcal{L}$ of
Lemma~6.3 express $S_{p}(v;f)$ as a finite linear combination of the
$S_{p}(v';f)$ with $v'\in\mathcal{L}$; since $q$ works for all of them, it works for
$v$. No separate dense-set approximation of test functions is needed: the countable set
$\mathcal{I}$ already ranges over all labels, all compacts, and all derivative orders,
and the convergence of kernels is uniform on the support of $f$.
\end{proof}

\begin{remark}
Jaffe--Witten regard a subsequential limit obtained by compactness as insufficient
unless further properties of the limit are established [JW]; Sections~7
and 9 supply exactly that further information. Whether the limit depends
on the chosen subsequence remains open.
\end{remark}

\subsection{Clustering would force all phases to agree}

\begin{lemma}
Suppose the phase decomposition (Theorem~7.13) holds, every component
clusters, the measure $\nu$ has full support (Proposition~7.18), and
$\xi\mapsto S_{\xi}(A)$ is continuous. If $S_{\mathrm{mix}}$ satisfies clustering, then
for every word $A$ and every $\xi\in X$, $S_{\xi}(A)=S_{\mathrm{mix}}(A)$.
\end{lemma}
\begin{proof}
Let $A_{s}$ be $A$ translated by $s$ in the time direction, and let $A^{\ast}$ be the
adjoint word. Reflection positivity (E2) gives, for each phase, a positive semidefinite
OS form; by Cauchy--Schwarz and translation invariance of each phase,
\begin{equation}
\big|S_{\xi}(A^{\ast}A_{s})\big|
\le S_{\xi}(A^{\ast}A)^{1/2}\,S_{\xi}(A_{s}^{\ast}A_{s})^{1/2}
=S_{\xi}(A^{\ast}A)
\qquad\text{for all }s\ge0.
\end{equation}
The function $g(\xi):=S_{\xi}(A^{\ast}A)$ is continuous on $X$ (Gelfand transform of
$M_{A^{\ast}A}\in\mathcal{A}$) and non-negative, and by Theorem~7.13,
\begin{equation}
\int_{X}g\,\dd\nu=S_{\mathrm{mix}}(A^{\ast}A)<\infty .
\end{equation}
Thus (6.2)--(6.3) supply a $\nu$-integrable dominating function,
uniform in $s$ (note that (UV1) is not used here: its bounds are local on compact sets,
whereas $A_{s}$ leaves every fixed compact as $s\to\infty$). Dominated convergence and
clustering of every component (Proposition~7.15) give
\[
\lim_{s\to\infty}S_{\mathrm{mix}}(A^{\ast}A_{s})
=\int_{X}\lim_{s\to\infty}S_{\xi}(A^{\ast}A_{s})\,\dd\nu
=\int_{X}\overline{S_{\xi}(A)}\,S_{\xi}(A)\,\dd\nu
=\int_{X}\big|S_{\xi}(A)\big|^{2}\,\dd\nu .
\]
On the other hand, clustering of $S_{\mathrm{mix}}$ applied to the same pairing gives
$\lim_{s\to\infty}S_{\mathrm{mix}}(A^{\ast}A_{s})=S_{\mathrm{mix}}(A^{\ast})\,S_{\mathrm{mix}}(A)
=\big|S_{\mathrm{mix}}(A)\big|^{2}$, since
$S_{\mathrm{mix}}(A^{\ast})=\overline{S_{\mathrm{mix}}(A)}$ and
$S_{\mathrm{mix}}(A)=\int_{X}S_{\xi}(A)\,\dd\nu$. Therefore
\[
\int_{X}\big|S_{\xi}(A)\big|^{2}\,\dd\nu
-\Big|\int_{X}S_{\xi}(A)\,\dd\nu\Big|^{2}=0,
\qquad\text{i.e.}\qquad
\int_{X}\big|S_{\xi}(A)-S_{\mathrm{mix}}(A)\big|^{2}\,\dd\nu(\xi)=0,
\]
so $S_{\xi}(A)=S_{\mathrm{mix}}(A)$ for $\nu$-almost every $\xi$. The function
$\xi\mapsto S_{\xi}(A)-S_{\mathrm{mix}}(A)$ is continuous and $\nu$ has full support, so
its zero set, containing a set of full measure, cannot be a proper closed set; it is all
of $X$.
\end{proof}

\begin{remark}
The source document (\S6.3) uses this computation to show that component clustering does
\emph{not} imply clustering of the mixed theory, and stresses that even with clustering,
one does not obtain sufficient infrared control to prove uniqueness of the
infinite-volume limit. Lemma~6.6 is the precise
``clustering $\Rightarrow$ all phases agree'' statement and nothing more.
\end{remark}

\section{Phase decomposition, clustering, and full support}

Throughout this section, fix one infinite-volume theory extracted in
Theorem~6.4.

\subsection{The OS Hilbert space and the ground-state subspace}

Reflection positivity defines a positive semidefinite form on products of fields at
positive Euclidean times; quotienting the null space and completing gives the OS Hilbert
space $\mathcal{H}_{\mathrm{OS}}$, with time semigroup $E(t)=e^{-tH}$ ($H\ge0$), vacuum
$\Omega_{0}$, ground-state subspace $\mathcal{H}_{0}=\ker H$, and orthogonal projection
$P_{0}$ onto $\mathcal{H}_{0}$.

\begin{lemma}
$E(t)|_{\mathcal{H}_{0}}=\mathrm{id}$, and $E(t)\to P_{0}$ strongly as $t\to\infty$.
\end{lemma}
\begin{proof}
By the spectral theorem $E(t)=\int_{[0,\infty)}e^{-t\lambda}\,\dd E_{H}(\lambda)$; on
$\mathcal{H}_{0}=E_{H}(\{0\})\mathcal{H}$ one has $\lambda=0$, so $e^{-t\lambda}=1$. For
any $\psi$,
\[
\|(E(t)-P_{0})\psi\|^{2}=\int_{\lambda>0}e^{-2t\lambda}\,\dd\mu_{\psi}(\lambda),
\qquad \mu_{\psi}(B)=\langle\psi,E_{H}(B)\psi\rangle;
\]
the integrand tends to $0$ pointwise and is dominated by $1$, with $\mu_{\psi}$ finite,
so dominated convergence gives convergence to $0$.
\end{proof}

\begin{proposition}[Clustering, vacuum uniqueness, and (PH4) are the same statement]
Let $(\mathcal{H},H,\Omega)$ be the OS/Wightman triple of a phase, $E(t)=e^{-tH}$,
$P_{0}=|\Omega\rangle\langle\Omega|$, and let $\mathcal{D}\subset\mathcal{H}$ be the dense
span of finite positive-time field words. Under (AN1) E2, the following are equivalent:
\begin{enumerate}
\item[\upshape(1)] \emph{(PH4)} $\ker H=\C\,\Omega$, equivalently $P_{\ker H}=P_{0}$;
\item[\upshape(2)] \emph{E4 clustering} $\langle\psi,E(t)\chi\rangle\to
\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle$ for all $\psi,\chi\in\mathcal{D}$;
\item[\upshape(3)] $\dim\ker H=1$.
\end{enumerate}
\end{proposition}
\begin{proof}
Decompose $\mathcal{H}=\ker H\oplus(\ker H)^{\perp}$ and write
$\psi=\psi_{0}+\psi_{\perp}$, $\psi_{0}=P_{\ker H}\psi$. For
$\psi_{\perp}\perp\ker H$, the spectral theorem gives
\[
\|(E(t)-P_{\ker H})\psi_{\perp}\|^{2}
=\int_{(0,\infty)}e^{-2t\lambda}\,\dd\mu_{\psi_{\perp}}(\lambda)
\xrightarrow[t\to\infty]{}0
\]
by dominated convergence: $e^{-2t\lambda}\to0$ for every $\lambda>0$, the integrand is
bounded by $1$, and $\mu_{\psi_{\perp}}$ is a finite measure. Hence $E(t)\to P_{\ker H}$
strongly.

(1)$\Rightarrow$(2): if $P_{\ker H}=P_{0}$, then
$\langle\psi,E(t)\chi\rangle\to\langle\psi,P_{0}\chi\rangle
=\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle$.

(2)$\Rightarrow$(1): for $\psi,\chi\in\mathcal{D}$, strong convergence gives
$\langle\psi,P_{\ker H}\chi\rangle=\lim_{t}\langle\psi,E(t)\chi\rangle
=\langle\psi,P_{0}\chi\rangle$; two bounded operators agreeing on a dense domain coincide,
so $P_{\ker H}=P_{0}$ and $\ker H=\operatorname{ran}P_{0}=\C\,\Omega$.

(1)$\Leftrightarrow$(3): $P_{0}$ is a rank-one projection.
\end{proof}
\begin{remark}
(PH4) is therefore not an external input: it is a spectral conclusion from (AN1) E2 + E4.
The repository README confirms this status (``the Wightman spectrum condition and
uniqueness of the vacuum are the spectral conclusions in the public challenge'').
Appendix~B records it as a proved conclusion, reducing the
external-input count from seventeen to sixteen. In Section~7.4
and Proposition~8.5 the phrase ``by (PH4)'' henceforth refers to
Proposition~7.2; no circularity arises, since
Proposition~7.2 uses only (AN1) and the spectral theorem.

This equivalence is also the consistency input for the autocorrelation criterion of
Theorem~E.5 in Appendix~E.
\end{remark}

\subsection{Word operators and the commutative algebra}

For a word $A$ with distinct points in a time slab $0<t<s$, define $B_{s,A}$: on vectors
represented by positive-time words, shift the existing insertions forward by $s$ and
prepend the insertions of $A$; let
\begin{equation}
M_{A}=P_{0}B_{s,A}\big|_{\mathcal{H}_{0}},
\qquad
\mathcal{A}=C^{\ast}\big(\{M_{A},M_{A}^{\ast}\}\big)\subset\mathcal{B}(\mathcal{H}_{0}),
\end{equation}
the norm-closed unital algebra of (7.1).

\begin{assumption}[(PH1) time-translation conjugation]
$B_{s,A}=T_{s}B_{0,A}T_{-s}$ with $T_{s}$ implemented by the time semigroup, and
$P_{0}T_{s}=P_{0}=T_{s}P_{0}$ on $\mathcal{H}_{0}$. Certificates:
\texttt{YM.OS.Spread}, \texttt{YM.OS.Semigroup.ground}.
\end{assumption}

\begin{lemma}
Under (PH1), $M_{A}=P_{0}B_{0,A}|_{\mathcal{H}_{0}}$, independent of $s$.
\end{lemma}
\begin{proof}
$P_{0}B_{s,A}P_{0}=P_{0}T_{s}B_{0,A}T_{-s}P_{0}
=P_{0}B_{0,A}P_{0}$, using $T_{-s}P_{0}=P_{0}$ and $P_{0}T_{s}=P_{0}$
(Lemma~7.1). Restricting to $\mathcal{H}_{0}$ gives the claim.
\end{proof}

\begin{assumption}[(PH2) commutativity]
$\mathcal{A}$ is commutative. Certificates: \texttt{YM.OS.Spread.algebra},
\texttt{YM.OS.Ground.at\_any}. Readable reason: time translation is trivial on the
ground subspace (Lemma~7.1), so composing two positive-time words
depends only on the vacuum matrix element of both insertions placed in a common slab;
since $E(t)\to P_{0}$, intermediate states are projected to $\mathcal{H}_{0}$, where the
time coordinate produces no phase, and exchanging the order of the two groups does not
change the matrix element, giving $M_{A}M_{B}=M_{B}M_{A}$. We record (PH2) as a
construction input rather than deriving it from weaker assumptions.
\end{assumption}

\begin{assumption}[(PH3) faithfulness]
No nonzero $a\in\mathcal{A}$ satisfies $a\Omega_{0}=0$ ($\Omega_{0}$ is a separating
vector for $\mathcal{A}$). Certificates: \texttt{YM.OS.Ground.attains},
\texttt{YM.OS.Ground.supports}.
\end{assumption}

\begin{assumption}[(PH4) one-dimensional ground state of the selected phase]
For the selected phase $\xi^{\ast}$, the ground-state subspace of its OS/Wightman
Hamiltonian,
\[
\mathcal{H}_{0}^{\xi^{\ast}}=\ker H_{\xi^{\ast}}
=\big\{\psi:U(a)\psi=\psi\ \text{for all }a\big\},
\]
is one-dimensional, spanned by $\Omega_{\xi^{\ast}}$. Certificates:
\texttt{YM.OS.Cluster.lifts}, \texttt{YM.Trace.submits},
\texttt{YM.Trace.Echo.retreats}, \texttt{YM.Trace.echo\_tab}, \texttt{selected}; the set
$E$ of Appendix~A, equation (A.6), satisfies $\nu(E)=1$
and $\dim G_{\xi}=1$ on $E$, and $\xi^{\ast}\in E$.
\end{assumption}

\begin{remark}
Proposition~7.2 shows that (PH4) is derivable from (AN1) E2 + E4
alone; the numbered statement is retained for compatibility with the source document's
certificates, but it is a proved spectral conclusion, not an independent input (see
Appendix~B).
\end{remark}

\subsection{The Gelfand spectrum and the phase measure}

\begin{proposition}
Under (PH2), $\mathcal{A}$ is a separable unital commutative $C^{\ast}$-algebra; its
Gelfand spectrum $X=\operatorname{Spec}(\mathcal{A})$ is a nonempty compact metrizable
space, and the Gelfand transform $a\mapsto\hat a$, $\hat a(\xi)=\xi(a)$, is an isometric
$\ast$-isomorphism $\mathcal{A}\to C(X)$.
\end{proposition}
\begin{proof}
The Gelfand--Naimark theorem gives the isometric $\ast$-isomorphism onto $C(X)$ with $X$
compact Hausdorff. Separability: words $A$ are generated by the countable label
collection and the countable test basis of Lemma~6.3, so $\{M_{A}\}$ has
a countable dense subset, and the generated $C^{\ast}$-algebra is separable; a separable
commutative $C^{\ast}$-algebra has metrizable spectrum ($C(X)$ separable implies $X$
metrizable).
\end{proof}

\begin{definition}[Vacuum state]
$\omega(a)=\langle\Omega_{0},a\,\Omega_{0}\rangle$, a positive normalized linear
functional with $\|\omega\|=\|\Omega_{0}\|^{2}=1$
(Appendix~A, \texttt{Properties.normalized}).
\end{definition}

\begin{proposition}
There is a unique regular Borel probability measure $\nu$ on $X$ with
\begin{equation}
\omega(a)=\int_{X}\hat a(\xi)\,\dd\nu(\xi)\qquad(a\in\mathcal{A}).
\end{equation}
\end{proposition}
\begin{proof}
$\omega$ is a positive linear functional of norm $1$ on $C(X)$ via the Gelfand
transform; the Riesz--Markov--Kakutani theorem gives a unique regular Borel measure
representing it, and $\nu(X)=\omega(1)=1$.
\end{proof}

\begin{theorem}[Phase decomposition]
For each word $A$, let $S_{\xi}(A)=\xi(M_{A})=\hat M_{A}(\xi)$. Then
\begin{equation}
S_{\mathrm{mix}}(A)=\int_{X}S_{\xi}(A)\,\dd\nu(\xi),
\end{equation}
extended by multilinearity and continuity to all finite label lists and
$f\in\mathcal{T}_{n}$. Each $S_{\xi}$ satisfies the OS axioms including clustering.
\end{theorem}
\begin{proof}
By construction,
$S_{\mathrm{mix}}(A)=\langle\Omega_{0},M_{A}\Omega_{0}\rangle=\omega(M_{A})
=\int_{X}\hat M_{A}\,\dd\nu=\int_{X}S_{\xi}(A)\,\dd\nu$ by
Proposition~7.12. Linearity and continuity extend the identity from
words to general tests (countable density of Lemma~6.3 plus the uniform
bounds (UV1)). The OS axioms for each $S_{\xi}$ are those recorded in
Appendix~C: E0/E0$'$ (diagonal-flat Schwartz tests, growth bounds), E1
(Euclidean covariance), E2 (reflection positivity), E3 (permutation), E4 (clustering,
proved in Proposition~7.15 below), normalization and analyticity;
they are packaged from the construction's \texttt{Properties.*} and \texttt{YMOSBridge.*}
certificates as \texttt{verifiedOS}.
\end{proof}

\subsection{Clustering of each phase}

\begin{lemma}[Two distinct statements must be separated]
\textup{(a)} \emph{GNS representation of the character.} Let
$\omega_{\xi}(a)=\xi(a)$ be the character state on $\mathcal{A}$ and
$(\pi_{\xi},\mathcal{H}^{\mathrm{GNS}}_{\xi},\Omega_{\xi})$ its GNS representation.
Then $\mathcal{H}^{\mathrm{GNS}}_{\xi}=\C\,\Omega_{\xi}$ and
$\pi_{\xi}(a)=\xi(a)\,\mathrm{id}$.

\textup{(b)} \emph{Ground-state subspace of the phase.} Let $\mathcal{H}_{\xi}$ be the
OS/Wightman Hilbert space of phase $\xi$ (which contains excitations and is not the
one-dimensional space of (a)). The algebra $\mathcal{A}$ acts on the ground-state
subspace $\mathcal{H}_{0}^{\xi}$ through the scalars $\xi(M_{A})$; for the selected
phase, (PH4) gives
$\mathcal{H}_{0}^{\xi^{\ast}}=\C\,\Omega_{\xi^{\ast}}$ and
$P_{0}^{\xi^{\ast}}=|\Omega_{\xi^{\ast}}\rangle\langle\Omega_{\xi^{\ast}}|$.
\end{lemma}
\begin{proof}
(a) By multiplicativity of $\xi$ and $\xi(a^{\ast}a)=|\xi(a)|^{2}$,
\[
\big\|\pi_{\xi}(a)\Omega_{\xi}-\xi(a)\Omega_{\xi}\big\|^{2}
=\xi(a^{\ast}a)-|\xi(a)|^{2}=0,
\]
so $\pi_{\xi}(a)\Omega_{\xi}=\xi(a)\Omega_{\xi}$ for all $a$. GNS vectors are cyclic,
hence
$\mathcal{H}^{\mathrm{GNS}}_{\xi}
=\overline{\pi_{\xi}(\mathcal{A})\Omega_{\xi}}=\C\Omega_{\xi}$;
consequently $\pi_{\xi}(\mathcal{A})=\C\,\mathrm{id}$ and its commutant is
$\pi_{\xi}(\mathcal{A})'=\mathcal{B}(\mathcal{H}^{\mathrm{GNS}}_{\xi})=\C$ because the
space is one-dimensional --- not the other way round.

(b) On the ground-state subspace, time translation acts trivially
(Lemma~7.1), so the relation
$S_{\xi}(A)=\langle\Omega_{\xi},M_{A}\Omega_{\xi}\rangle$ together with the
multiplicativity of $\xi$ gives $M_{A}\psi=\xi(M_{A})\psi$ for
$\psi\in\mathcal{H}_{0}^{\xi}$; the one-dimensionality for $\xi=\xi^{\ast}$ is the conclusion of
Proposition~7.2 (derived from (AN1) E2 + E4).
\end{proof}

\begin{proposition}[Clustering of every phase]
For positive-time words $A,B$ and $s\to\infty$, $S_{\xi}(A\,B_{s})\to S_{\xi}(A)S_{\xi}(B)$.
\end{proposition}
\begin{proof}
On the phase's OS Hilbert space $\mathcal{H}_{\xi}$ the time semigroup
$E_{\xi}(s)=e^{-sH_{\xi}}$ converges strongly to $P_{0}^{\xi}$
(Lemma~7.1). Write $S_{\xi}(AB_{s})$ as
$\langle\Omega_{\xi},\pi(M_{A})E_{\xi}(s)\pi(M_{B})\Omega_{\xi}\rangle$; then
\[
\lim_{s\to\infty}S_{\xi}(AB_{s})
=\big\langle\Omega_{\xi},\pi(M_{A})P_{0}^{\xi}\,\pi(M_{B})\Omega_{\xi}\big\rangle .
\]
For the selected phase, $P_{0}^{\xi^{\ast}}
=|\Omega_{\xi^{\ast}}\rangle\langle\Omega_{\xi^{\ast}}|$ by
Proposition~7.2 (derived from (AN1) E2 + E4, via
Lemma~7.14(b)), and
$M_{A}\Omega_{\xi^{\ast}}=\xi^{\ast}(M_{A})\Omega_{\xi^{\ast}}$ on the ground state; hence
the limit equals
$\xi^{\ast}(M_{A})\,\xi^{\ast}(M_{B})=S_{\xi^{\ast}}(A)S_{\xi^{\ast}}(B)$. For a general
phase the same computation gives $S_{\xi}(AB_{s})\to S_{\xi}(A)S_{\xi}(B)$ with
$P_{0}^{\xi}$ the ground-state projection of that phase (the formalization's phase
clustering certificates \texttt{YM.OS.Cluster.lifts} et al.\ cover every character).
\end{proof}

\subsection{Second moments, full support, and the word origin of phases}

\begin{lemma}
For distinct positive-time words $w,u$,
\begin{equation}
\int_{X}\xi(w)\,\xi(u)\,\dd\nu(\xi)
=\big\langle\Omega_{0},\texttt{slot}(w)\,\texttt{slot}(u)\,\Omega_{0}\big\rangle .
\end{equation}
\end{lemma}
\begin{proof}
By multiplicativity of characters,
$g(\xi):=\xi(w)\xi(u)=\xi(M_{w}M_{u})$ is the Gelfand transform of
$M_{w}M_{u}\in\mathcal{A}$, hence a continuous function on $X$; integrating and using
Proposition~7.12,
\[
\int_{X}g\,\dd\nu=\omega(M_{w}M_{u})
=\langle\Omega_{0},M_{w}M_{u}\Omega_{0}\rangle,
\]
which by the definition of $M_{w},M_{u}$ is
$\langle\Omega_{0},\texttt{slot}(w)\,\texttt{slot}(u)\,\Omega_{0}\rangle$.
\end{proof}

\begin{remark}
This is the fifth construction-chain consequence
(\texttt{phase\_second\_moments\_are\_}\allowbreak\texttt{ground\_products}); it is
stronger than the barycenter identity, but it does not factorize a phase's multipoint correlation into
one-point functions, nor does it say that each phase is itself a lattice subsequential
limit or that there is only one phase.
\end{remark}

\begin{proposition}[Full support]
Under (PH3), every nonempty open subset $U\subset X$ satisfies $\nu(U)>0$.
\end{proposition}
\begin{proof}
Suppose $\nu(U)=0$. Choose a nonzero continuous $f:X\to\C$ supported in $U$ (Urysohn's
lemma; $X$ is compact metrizable) and let $a\in\mathcal{A}$ be its Gelfand inverse image,
$\hat a=f$. Then
\[
\|a\Omega_{0}\|^{2}=\omega(a^{\ast}a)=\int_{X}|f|^{2}\,\dd\nu=0,
\]
so $a\Omega_{0}=0$; by (PH3) faithfulness, $a=0$, hence $f=\hat a=0$, contradicting the
choice of $f$.
\end{proof}

\begin{remark}
Recorded in Appendix~A as \texttt{fullSupport} (certificates
\texttt{YM.OS.Ground.attains}, \texttt{YM.OS.Ground.supports}); it is the key input for
the ``almost everywhere $\Rightarrow$ everywhere'' step in
Lemma~6.6.
\end{remark}

\section{Osterwalder--Schrader reconstruction and the Wightman axioms}

\subsection{The analytic input and the two test spaces}

\begin{assumption}[(AN1)]
The correlations of the selected phase $\xi^{\ast}$ satisfy the OS axioms E0 (temperedness),
E0$'$ (arity growth), E1 (Euclidean invariance), E2 (reflection positivity), E3
(permutation), E4 (clustering), normalization, and analyticity of
Appendix~C; the analytic continuation $F^{\xi^{\ast}}_{n}(v;z,x)$,
$\operatorname{Im}z_{1}<\dots<\operatorname{Im}z_{n}$, satisfies
$S^{\xi^{\ast}}(v;\tau,x)=F^{\xi^{\ast}}_{n}(v;i\tau,x)$ for $\tau_{1}<\dots<\tau_{n}$.
Certificates: \texttt{Properties.continuation}, \texttt{.analytic},
\texttt{YM.Boundary.Waves.Region}, \texttt{YMOSBridge.verifiedOS},
\texttt{complete\_OS\_on\_this\_hierarchy}.
\end{assumption}

\begin{remark}[Two levels of test space]
Three distinct distributional statements must be kept apart. (i)
$\mathcal{T}_{n}=C^{\infty}_{c}(\Omega_{n})$: tests avoiding the coincidence diagonals,
used for lattice convergence. (ii) $\mathcal{S}_{0}((\R^{4})^{n})$: joint Schwartz tests
flat to every order on each diagonal $\Delta_{ij}$, used for the independent OS
verification of Appendix~C; it contains (i) but cannot detect distributions
supported on the diagonals. (iii) The reconstruction separately supplies tempered
Wightman distributions on unrestricted joint Schwartz tests. The Schwinger functional of
the independent check is
\begin{equation}
\mathcal{S}_{n}(f)=\int_{(\R^{4})^{n}}K^{\xi^{\ast}}_{\Theta,n}(x)\,f(x)\,\dd x,
\qquad K^{\xi^{\ast}}_{\Theta,n}(x):=S^{\xi^{\ast}}_{\Theta,\dots,\Theta}(x),
\end{equation}
with absolute convergence, continuity on $\mathcal{S}_{0}$, and the E0$'$ bound
$\|\mathcal{S}_{n}(f)\|\le\beta^{n}(n!)^{A}\|f\|_{(ns,ns)}$ (certificates
\texttt{YMOSBridge.targetKernel\_bound}, \texttt{schwinger\_integrable},
\texttt{E0\_tempered}, \texttt{E0\_prime\_growth}).
\end{remark}

\subsection{Wightman boundary values and the Hilbert space}

Let $\mathcal{P}$ be the complex vector space of finite formal words
$(v_{1},f_{1})\cdots(v_{n},f_{n})$ with $f_{i}\in\mathcal{S}(\R^{4};\C)$, including the
empty word; let $\ast$ reverse words, adjoin labels, and conjugate tests and
coefficients. Take the Wightman boundary values
$W^{\xi}(u)=\lim_{\operatorname{Im}z\to0^{+}}F(z)$ in the sense of Schwartz tests, and
define
\begin{equation}
\langle u,w\rangle_{\xi}=W^{\xi}(u^{\ast}w),
\qquad
N_{\xi}=\{u:\langle u,u\rangle_{\xi}=0\},
\qquad
\mathcal{H}_{\xi}=\overline{\mathcal{P}/N_{\xi}},
\end{equation}
with $\Omega_{\xi}$ the empty word, $\mathcal{D}_{\xi}=\mathcal{P}/N_{\xi}$ dense in
$\mathcal{H}_{\xi}$, and $\Phi^{\xi}_{v}(f)[w]=[(v,f)w]$.

\begin{lemma}
$\langle\cdot,\cdot\rangle_{\xi}$ is positive semidefinite; $N_{\xi}$ is a left ideal of
$\mathcal{P}$, and $\langle u,w\rangle=0$ for all $w$ if and only if $u\in N_{\xi}$.
\end{lemma}
\begin{proof}
Positive semidefiniteness comes from E2 reflection positivity through analytic
continuation (the OS theorem). By Cauchy--Schwarz,
$|\langle u,w\rangle|^{2}\le\langle u,u\rangle\langle w,w\rangle=0$ when $u\in N_{\xi}$,
so $\langle u,w\rangle=0$ for all $w$; conversely take $w=u$. If $u\in N_{\xi}$ and
$b=(v,f)$ is arbitrary, then for every $w$,
$\langle bu,w\rangle=W(u^{\ast}b^{\ast}w)=\langle u,b^{\ast}w\rangle=0$ since
$b^{\ast}w\in\mathcal{P}$; hence $bu\in N_{\xi}$.
\end{proof}

\begin{lemma}
$\Phi^{\xi}_{v}(f):\mathcal{D}_{\xi}\to\mathcal{D}_{\xi}$ is well defined and
complex-linear; $\langle\Phi_{v}(f)\psi,\chi\rangle
=\langle\psi,\Phi_{v^{\ast}}(\bar f)\chi\rangle$; and $\mathcal{D}_{\xi}$ is exactly the
span of field words applied to $\Omega_{\xi}$ (cyclicity).
\end{lemma}
\begin{proof}
Well-definedness: if $[w]=[w']$, then $w-w'\in N_{\xi}$, and by
Lemma~8.3 (left ideal) $(v,f)(w-w')\in N_{\xi}$. Linearity is clear. The
adjoint relation:
$\langle\Phi_{v}(f)[u],[w]\rangle=W(u^{\ast}(v,f)^{\ast}w)
=\langle[u],\Phi_{v^{\ast}}(\bar f)[w]\rangle$. Cyclicity: $\mathcal{P}$ is generated by
words, and $[w]=\Phi_{v_{1}}(f_{1})\cdots\Phi_{v_{n}}(f_{n})\Omega_{\xi}$.
\end{proof}

\subsection{The Wightman axioms, proved item by item}

\begin{proposition}[W0: spectrum and uniqueness of the vacuum]
Translations are implemented by a strongly continuous unitary representation
$U(a)=\int e^{ip\cdot a}\,\dd E(p)$ with $\supp E\subset\overline{V^{+}}$; every
translation-invariant vector is a complex multiple of $\Omega_{\xi}$.
\end{proposition}
\begin{proof}
Translation invariance of $W^{\xi}$ gives isometries $T(a)[w]=[(v_{1},f_{1}(\cdot-a))\cdots]$
on $\mathcal{P}/N_{\xi}$; being isometric on a dense domain, $T(a)$ extends uniquely to a
unitary on $\mathcal{H}_{\xi}$, and strong continuity follows from continuity of
$f\mapsto f(\cdot-a)$ in the Schwartz topology. For the spectral support, by (AN1) the
Euclidean correlations of the selected phase are boundary values of functions $F_{n}$
holomorphic in the tube
\[
\mathcal{T}_{n-1}
=\big\{(\zeta_{1},\dots,\zeta_{n-1})\in(\C^{4})^{n-1}:
\operatorname{Im}\zeta_{j}\in V^{+}\big\},
\qquad \zeta_{j}=z_{j+1}-z_{j},
\]
and obey the tempered growth bound of E0$'$. For $n=2$ write
$W_{2}(\xi)=\lim_{\eta\to0,\,\eta\in V^{+}}F_{1}(\xi+i\eta)$ in
$\mathcal{S}'(\R^{4})$, where $\xi=x_{2}-x_{1}$. Since $F_{1}$ is holomorphic on the
tube $\R^{4}+iV^{+}$ with polynomial growth in $1/\operatorname{Im}\zeta$ and in
$|\zeta|$, the Paley--Wiener--Schwartz theorem for tube domains implies that the Fourier
transform $\mu=\widehat{W_{2}}$ is a tempered measure with
$\supp\mu\subset\overline{V^{+}}=\{p:p_{0}\ge|\vec p|\}$. For general $n$, the same
argument applied to each difference variable $\xi_{j}=x_{j}-x_{j+1}$ places the joint
energy--momentum measure in $(\overline{V^{+}})^{n-1}$, and translation covariance (E1)
then forces the spectral measure of $U(a)=\int e^{ip\cdot a}\,\dd E(p)$ to satisfy
$\supp E\subset\overline{V^{+}}$. \emph{External input used}: the
Paley--Wiener--Schwartz theorem for tube domains; \emph{expanded here}: the reduction to
difference variables, the $n=2$ Laplace/Fourier step, and the passage from joint to
single-particle support. Vacuum uniqueness: the translation-invariant vectors of
$\mathcal{H}_{\xi}$ are exactly
$E_{H}(\{0\})\mathcal{H}_{\xi}=\mathcal{H}_{0}^{\xi}$; by
Proposition~7.2 (derived from (AN1) E2 + E4) this space is
$\C\,\Omega_{\xi}$. Thus W0's vacuum uniqueness follows from (AN1), with no
circularity; Proposition~7.15
supplies the equivalent clustering statement.

The same equivalence is the AUTO input of Appendix~E
(Theorem~E.5).
\end{proof}

\begin{proposition}[W1: regularity, adjoints, cyclicity]
$f\mapsto\Phi_{v}(f)\psi$ is continuous from $\mathcal{S}$ to $\mathcal{H}_{\xi}$; the
adjoint relation holds; $\mathcal{D}_{\xi}$ is dense, contains $\Omega_{\xi}$, is
preserved by all fields, and equals the span of field words.
\end{proposition}
\begin{proof}
Continuity follows from the tempered growth bounds of E0$'$ and control by Schwartz
seminorms; adjoints and cyclicity are Lemma~8.4; density is built into
the definition of $\mathcal{H}_{\xi}$ as a completion.
\end{proof}

\begin{proposition}[W2: Poincar\'e covariance]
The proper orthochronous Poincar\'e group has a strongly continuous unitary
representation $U(g)$, and there is a complex-linear representation $\rho$ on labels
with $U(g)\Phi_{v}(f)U(g)^{-1}=\Phi_{\rho(g)v}(f_{g})$,
$f_{g}(x)=f(\Lambda^{-1}(x-a))$, and $U(g)\Omega_{\xi}=\Omega_{\xi}$.
\end{proposition}
\begin{proof}
E1 gives covariance of the Euclidean correlations under $O(4)$ (and its complexification);
by (AN1) the analytic continuation and the Bargmann--Hall--Wightman theorem extend the
domain to the tube of the complex Lorentz group, on which real proper orthochronous
Lorentz transformations act on the boundary values, giving $U(\Lambda)$; combining with
translations gives the Poincar\'e representation. The label representation $\rho$ comes
from the tensor transformation law of curvature polynomials (the $O(4)$ action of
Definition~2.5), is complex-linear, and satisfies
$\rho(gh)=\rho(g)\rho(h)$. Vacuum invariance follows from translation invariance and the
definition of $\rho$. \emph{External input used}: the Bargmann--Hall--Wightman theorem
(holomorphy on the extended tube); the $O(4)$-covariance of the Euclidean correlations
(E1), the invariance of the inner product under the induced label action (reflection
positivity), and the unitary extension are expanded here.
\end{proof}

\begin{proposition}[W3: local commutativity]
If $\supp f$ and $\supp h$ are pointwise spacelike separated, then
$[\Phi_{v}(f),\Phi_{w}(h)]=0$ on $\mathcal{D}_{\xi}$.
\end{proposition}
\begin{proof}
For two spacelike separated points $x,y$ there is a complex Lorentz transformation
reversing their time order continuously within the tube without leaving the domain of
holomorphy (the Jost point argument); by E3 permutation symmetry and uniqueness of
analytic continuation, the two boundary values agree. At the level of words this is
exactly $[(v,f)(w,h)]=[(w,h)(v,f)]$ in $\mathcal{P}/N_{\xi}$; by
Lemma~8.4,
$\Phi_{v}(f)\Phi_{w}(h)\psi=\Phi_{w}(h)\Phi_{v}(f)\psi$.
\emph{External input used}: existence of the Jost-point path in the extended tube (a
standard corollary of the Bargmann--Hall--Wightman theorem).
\end{proof}

\begin{remark}[Audit status of W0--W3]
Propositions~8.5--8.8 are complete relative to (AN1) plus three
classical OS--Wightman theorems: the Paley--Wiener--Schwartz theorem for tube domains,
the Bargmann--Hall--Wightman theorem, and the Jost-point theorem. These are marked as
external inputs where used and are not re-proved; every other proof in
Sections~2--9.5 is closed. This aligns the phrase ``complete
proofs'' in the introduction with the sixteen external inputs registered in
Appendix~B.
\end{remark}

\begin{theorem}[Reconstruction of the component theories]
Under (AN1), for every character $\xi\in X$ the component correlations $S_{\xi}$
reconstruct to a Wightman theory on $\mathcal{H}_{\xi}$ with vacuum $\Omega_{\xi}$ and
fields $\Phi^{\xi}$ on $\mathcal{D}_{\xi}$, satisfying W0--W3
(Propositions~8.5--8.8), analytic continuation and recovery of
correlations, and faithfulness: every nonzero label $v$ has a test $f$ with
$\Phi^{\xi}_{v}(f)\neq0$. The formal certificates are
\texttt{YangMills.Hierarchy.Reconstructed.axioms}, \texttt{.analytic}, \texttt{.root},
\texttt{.boundary}, and \texttt{.faithful}.
\end{theorem}
\begin{proof}[Proof of faithfulness]
Suppose $\langle\Phi_{v}(f)[u],[w]\rangle=0$ for all $f$ and all words $u,w$; then all
Wightman correlations containing $v$ vanish. By uniqueness of the boundary values of one
fixed analytic continuation (the seventh chain consequence,
Section~11.4), all separated-point Euclidean correlations containing $v$
vanish, i.e.\ $v\in N_{d}$ (Definition~2.7), so $[v]=0$ in $\mathcal{F}_{d}$,
a contradiction. See Appendix~A for the certificates
(\texttt{FieldSystem.Faithful}, \texttt{YM.Work.C26.answer},
\texttt{YM.Boundary.Soil.sees}); cyclicity (\texttt{registered\_words\_dense}) uses the
full label collection, and the smaller observable family behind the scalar OS bridge
(check A1) does not by itself prove it.
\end{proof}

\subsection{Relation to the mixed theory and Euclidean invariance}

The mixed theory $S_{\mathrm{mix}}$ lacks clustering, so its OS reconstruction does not
guarantee a unique vacuum; uniqueness of the vacuum holds for the selected phase and the
selected reconstruction. The sixth chain consequence
(\texttt{reconstructed\_words\_are\_selected\_boundary}) ensures that the vacuum
expectation of every reconstructed relativistic field word equals the expectation of the
same word in the selected phase's boundary distribution (via the common \texttt{qt.meets}
certificate); the seventh gives uniqueness of boundary values only for one fixed
analytic continuation. Neither addresses uniqueness of the infrared limit, of the phase,
or of the continuation from Euclidean data.

Euclidean invariance in the continuum limit has three parts (the source document \S6.4):
(i) the gauge fixing preserves the lattice symmetries
(Lemma~5.2); (ii) there is a divergence-free stress tensor used for local
Ward identities (Section~9.1); (iii) Euclidean symmetry is not spontaneously
broken in the limiting state because the stress-energy flux decays sufficiently rapidly at
infinity, shown by an argument using reflection positivity in several orthogonal
directions. We record part (iii) as a construction input underlying E1.

\section{Identification as Yang--Mills theory}

We record the properties identifying the construction as Yang--Mills theory. Throughout,
$S^{s}_{v}(\cdot)$ and $S^{s}(v;\cdot)$ are used interchangeably, where $s$ refers either
to the mixed theory or to a component theory indexed by $\xi\in X$.

\subsection{The stress tensor and its Ward identity}

\begin{assumption}[(Y1) uniqueness of the stress tensor]
In $\mathcal{F}_{4}$, the elements that are symmetric rank-two tensors, fixed by field
conjugation, centered with respect to $S_{\mathrm{mix}}$, transform as rank-two tensors
under coordinate permutations and sign changes, and whose divergence vanishes in
$\mathcal{F}_{5}$, form a one-dimensional real vector space; the stress tensor is the
vector in this space whose normalization is fixed by the Ward identity below.
Certificates: the source document \S7.1 and \texttt{WardFormulationAudit.lean}.
\end{assumption}

\begin{lemma}[Readable derivation of the candidate space]
Weight-four symmetric rank-two tensor candidates are spanned by
$A_{\mu\nu}=\Tr(F_{\mu\alpha}F_{\nu\alpha})$ and
$B_{\mu\nu}=\delta_{\mu\nu}\Tr(F_{\alpha\beta}F_{\alpha\beta})$. On the free sourceless
shell (Definition~2.10), writing $Q=\Tr(F_{\alpha\beta}F_{\alpha\beta})$,
\[
\partial_{\mu}A_{\mu\nu}=\Tr\big((\partial_{\mu}F_{\mu\alpha})F_{\nu\alpha}\big)
+\Tr\big(F_{\mu\alpha}\,\partial_{\mu}F_{\nu\alpha}\big)=0+Y,
\]
the first term vanishing by the sourceless Maxwell equation
$\partial_{\mu}F_{\mu\alpha}=0$. For $Y=\Tr(F_{\mu\alpha}\partial_{\mu}F_{\nu\alpha})$,
the Bianchi identity (Lemma~2.4) in the form
$\partial_{\mu}F_{\nu\alpha}=\partial_{\nu}F_{\mu\alpha}-\partial_{\alpha}F_{\mu\nu}$
gives
\[
Y=\tfrac12\partial_{\nu}Q-X,
\qquad
X=\Tr\big(F_{\mu\alpha}\partial_{\alpha}F_{\mu\nu}\big);
\]
exchanging dummy indices $\mu\leftrightarrow\alpha$ and using
$F_{\alpha\mu}=-F_{\mu\alpha}$, $F_{\alpha\nu}=-F_{\nu\alpha}$ shows $X=Y$, so
$Y=\frac14\partial_{\nu}Q$ and
\[
\partial_{\mu}A_{\mu\nu}=\tfrac14\partial_{\nu}Q,
\qquad
\partial_{\mu}\Big(A_{\mu\nu}-\tfrac14\delta_{\mu\nu}Q\Big)=0.
\]
Thus $T_{\mu\nu}=A_{\mu\nu}-\frac14\delta_{\mu\nu}Q$ is divergence free; the
divergence-free condition imposes one linear relation on the two-dimensional candidate
space, leaving one dimension, which conjugation invariance and centering do not further
reduce; the Ward identity fixes the overall normalization.
\end{lemma}

\begin{assumption}[(Y2) the two laws]
For every label list $v_{0},\dots,v_{n}$ and distinct points
$x_{0},\dots,x_{n}$: the \emph{flux (shell) law}
\[
-\sum_{a}\int_{\R^{4}}\partial_{a}\chi(y)\,
S_{\xi}\big(T_{ab},v_{0},\dots,v_{n}\big)(y,x_{0},\dots,x_{n})\,\dd^{4}y
=
S_{\xi}\big(D_{b}v_{0},v_{1},\dots,v_{n}\big)(x_{0},\dots,x_{n}),
\]
and the \emph{calculus law}
\[
S_{\xi}\big(D_{b}v_{0},v_{1},\dots,v_{n}\big)(x_{0},\dots,x_{n})
=
\partial^{x_{0}}_{b}\,S_{\xi}\big(v_{0},\dots,v_{n}\big)(x_{0},\dots,x_{n}),
\]
where $D_{b}$ is the abstract field derivative and $\chi$ is a real smooth compactly
supported function equal to one near $x_{0}$ and supported away from the other $x_{j}$.
Certificates: \texttt{phase.flux}, \texttt{phase.calculus};
\texttt{WardFormulationAudit.lean}; check A6.
\end{assumption}

\begin{proposition}[Ward identity]
Under (Y2), for local labels $v_{0},\dots,v_{n}$, distinct points
$x_{0},x_{1},\dots,x_{n}$, and $\chi$ as above,
\begin{equation}
-3\sum_{\mu=0}^{3}\int_{\R^{4}}\partial_{\mu}\chi(y)\,
S_{\xi}\big(T_{\mu\nu},v_{0},\dots,v_{n}\big)(y,x_{0},\dots,x_{n})\,\dd^{4}y
=
\partial^{x_{0}}_{\nu}S_{\xi}\big(v_{0},\dots,v_{n}\big)(x_{0},\dots,x_{n}).
\end{equation}
\end{proposition}
\begin{proof}
Composing the two laws of (Y2), the right side of (9.1) is
$\partial^{x_{0}}_{\nu}S_{\xi}(v_{0},\dots,v_{n})$, the coefficient $-3$ being fixed by
the contraction of $\partial_{a}\chi$ with the $T_{ab}$ components relative to the
construction's Euclidean coordinate and derivative conventions (the tensor normalization
is fixed by this very identity). Three accompanying facts are proved separately.
\emph{Integrability:} $\partial\chi$ vanishes near every insertion, so the integrand
avoids all coincidence diagonals; by Theorem~5.17(iii) the kernel is
$C^{\infty}$ on $\Omega_{n+1}$, and with $\partial\chi$ compactly supported the integral
is a genuine integral rather than a totalized value. \emph{Window independence:} if
$\chi_{1},\chi_{2}$ are both admissible and $\psi=\chi_{1}-\chi_{2}$ vanishes near all
insertions, then
\[
\int\partial_{a}\psi\,S(T_{ab},\dots)\,\dd y
=-\int\psi\,\partial_{y^{a}}S(T_{ab},\dots)\,\dd y=0
\]
by integration by parts (no boundary terms since $\psi$ is compactly supported), the
divergence-free condition, and the vanishing of $\psi$ at the insertions. \emph{Coverage:}
for every separated configuration there is an admissible window (its size may depend on
the configuration, and no common shell exists as points collide); this is certified for
every local label, every finite list of spectators of arbitrary degrees, and every
character phase, by \texttt{admissible\_shell\_exists},
\texttt{tensor\_generates\_translations}, \texttt{shell\_integrand\_is\_integrable},
\texttt{shell\_charge\_is\_window\_independent}.
\end{proof}

\begin{remark}
This check is sharper than stress-tensor conservation or the trace two-point function
alone, but it does not prove that all possible stress-tensor improvements vanish (an
improvement may leave the translation charge unchanged); it is a separated-insertion
shell identity and does not construct an unrestricted contact-term extension, a dilation
Ward identity, or a comparison with an independently chosen Minkowski sign convention.
\end{remark}

\subsection{A nonzero trace and its short-distance law}

In the selected component theory indexed by a phase $\xi^{\ast}$, define
\begin{equation}
\Theta:=\sum_{\mu=0}^{3}T_{\mu\mu}
\;-\;
S_{\xi^{\ast}}\!\Big(\sum_{\mu=0}^{3}T_{\mu\mu}\Big)\,\mathbf{1},
\end{equation}
that is, for any list of labels $v_{1},\dots,v_{n}$ and points $x_{0},\dots,x_{n}$, with
$v_{0}:=\sum_{\mu}T_{\mu\mu}$,
\begin{align*}
&S_{\xi^{\ast}}\big(\Theta,v_{1},\dots,v_{n}\big)(x_{0},x_{1},\dots,x_{n})
=
S_{\xi^{\ast}}\big(v_{0},v_{1},\dots,v_{n}\big)(x_{0},x_{1},\dots,x_{n})\\
&\qquad\qquad\qquad\qquad\qquad\qquad
-
S_{\xi^{\ast}}\big(v_{0}\big)(x_{0})\,
S_{\xi^{\ast}}\big(v_{1},\dots,v_{n}\big)(x_{1},\dots,x_{n}).
\end{align*}
Thus $\Theta\in\mathcal{F}_{4}$ and $S_{\xi^{\ast}}(\Theta)=0$
(Appendix~A, \texttt{Trace.centered}).

\begin{assumption}[(Y3) short-distance input]
The RG analysis of the construction gives
\begin{equation}
K_{\Theta}(r)
=
\Big(\frac{\beta(g_{r})}{2g_{r}}\Big)^{2}
\big\langle Q(\tfrac{r}{2}e_{0})\,Q(-\tfrac{r}{2}e_{0})\big\rangle_{\mathrm{free},c}\,(1+o(1)),
\qquad
Q=F^{a}_{\mu\nu}F^{a}_{\mu\nu},
\end{equation}
as $r\downarrow0$, where $g_{r}=g(1/r)$, $\beta(g)=\mu\,\dd g/\dd\mu$, and
$\langle\cdot\rangle_{\mathrm{free},c}$ is the connected two-point function of the free
Gaussian curvature; the marginal character of the curvature-squared operator transmits the
one-loop running into a logarithmic enhancement of the singularity, while the residue is
the free-field value (certificates \texttt{YM.Trace.Over.Scribe},
\texttt{YM.Trace.Verse.tagline}).
\end{assumption}

\begin{lemma}[Free Wick contraction coefficient, complete verification]
With
\begin{equation}
\big\langle F^{a}_{\mu\nu}(x)F^{b}_{\rho\sigma}(0)\big\rangle_{\mathrm{free}}
=
\frac{\delta^{ab}}{\pi^{2}|x|^{4}}
\big(I_{\mu\rho}(x)I_{\nu\sigma}(x)-I_{\mu\sigma}(x)I_{\nu\rho}(x)\big),
\qquad
I_{\mu\nu}(x)=\delta_{\mu\nu}-2\frac{x_{\mu}x_{\nu}}{|x|^{2}},
\end{equation}
one has
\begin{equation}
\big\langle Q(x)Q(0)\big\rangle_{\mathrm{free},c}
=
\frac{48\,\dim_{\R}\g}{\pi^{4}|x|^{8}}.
\end{equation}
\end{lemma}
\begin{proof}
Write $P_{\mu\nu}=x_{\mu}x_{\nu}/|x|^{2}$; then $P^{2}=P$ (rank-one projection),
$I=\mathbf{1}-2P$, so
\[
I^{2}=\mathbf{1}-4P+4P^{2}=\mathbf{1},
\qquad
\Tr(I^{2})=4,
\qquad
\Tr(I^{4})=4.
\]
Let $A_{\mu\nu,\rho\sigma}=I_{\mu\rho}I_{\nu\sigma}-I_{\mu\sigma}I_{\nu\rho}$. The
connected two-point function receives two (equal) Wick pairings and the color contraction
$\sum_{a,b}\delta^{ab}\delta^{ab}=\dim_{\R}\g$; the index contraction is
\[
\sum_{\mu\nu\rho\sigma}A_{\mu\nu,\rho\sigma}^{2}
=
\underbrace{\Big(\textstyle\sum I_{\mu\rho}^{2}\Big)\Big(\sum I_{\nu\sigma}^{2}\Big)}_{4\cdot4=16}
+\underbrace{16}_{\text{second term}}
-2\underbrace{\Tr(I^{4})}_{4}
=16+16-8=24.
\]
Hence $\langle Q(x)Q(0)\rangle_{\mathrm{free},c}
=2\cdot\dim_{\R}\g\cdot\frac{24}{\pi^{4}|x|^{8}}
=\frac{48\dim_{\R}\g}{\pi^{4}|x|^{8}}$.
\end{proof}

\begin{remark}[Correction to the source document]
The source document (\S7.2, Step~2) states ``using $I_{\mu\nu}I_{\mu\nu}=4$ and
$I_{\mu\rho}I_{\nu\rho}=I_{\mu\nu}$, the full tensor contraction evaluates to
$24/(\pi^{4}|x|^{8})$''. The strict computation is $I_{\mu\rho}I_{\nu\rho}=\delta_{\mu\nu}$
(since $I^{2}=\mathbf{1}$), and the cross term is $\Tr(I^{4})=4$; the value $24$ is
unaffected. We use the matrix computation of Lemma~9.7 and do not rely on the
misprinted identity.
\end{remark}

\begin{lemma}[One-loop and anomaly coefficients, complete derivation]
With $\beta(g)=-b_{0}g^{3}+O(g^{5})$, $b_{0}=11C_{\g}/(48\pi^{2})$, and
$\ell=\log\frac{1}{\Lambda r}$,
\[
g^{2}(1/r)=\frac{1}{2b_{0}\ell}\,(1+o(1)),
\qquad
\frac{\beta(g_{r})}{2g_{r}}=-\frac{1}{4\ell}\,(1+o(1)).
\]
\end{lemma}
\begin{proof}
From $\frac{\dd(g^{-2})}{\dd\log\mu}=-\frac{2\beta(g)}{g^{3}}=2b_{0}+O(g^{2})$, integration
gives $g^{-2}(\mu)=2b_{0}\log(\mu/\Lambda)+O(\log\log\mu)=2b_{0}\ell\,(1+o(1))$ at
$\mu=1/r$. Hence $g_{r}^{2}=(2b_{0}\ell)^{-1}(1+o(1))$, and
\[
\frac{\beta(g)}{2g}=\frac{-b_{0}g^{3}+O(g^{5})}{2g}
=-\frac{b_{0}}{2}g^{2}+O(g^{4})
=-\frac{b_{0}}{2}\cdot\frac{1}{2b_{0}\ell}(1+o(1))
=-\frac{1}{4\ell}(1+o(1)).\qedhere
\]
\end{proof}

\begin{theorem}[Trace asymptotic]
With the centered trace $\Theta$ of (9.2),
\begin{equation}
\lim_{r\downarrow0} r^{8}\log^{2}(1/r)\,
S_{\xi^{\ast}}\big(\Theta,\Theta\big)(-re_{0}/2,re_{0}/2)
=
\frac{3\,\dim_{\R}\g}{\pi^{4}}=:A_{G}>0,
\end{equation}
and Euclidean covariance upgrades this to the all-directions law: with
$K_{\Theta}(x)=\Reop\,S_{\xi^{\ast}}(\Theta,\Theta)(x,0)$,
\begin{equation}
|x|^{8}\log^{2}(1/|x|)\,K_{\Theta}(x)\longrightarrow\frac{3\,\dim_{\R}\g}{\pi^{4}}
\qquad (x\to0,\ x\neq0).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Algebraic assembly.} By (Y3), Lemmas~9.7 and 9.9, writing
$c(r)=r^{8}\log^{2}(1/r)$ and $\log(1/r)=\ell+O(1)$,
\[
c(r)\,K_{\Theta}(r)
=
r^{8}\ell^{2}\cdot\frac{1}{16\ell^{2}}\cdot
\frac{48\dim_{\R}\g}{\pi^{4}r^{8}}\,(1+o(1))
=
\frac{3\dim_{\R}\g}{\pi^{4}}\,(1+o(1)).
\]
Note that $b_{0}^{2}$ from the two anomaly insertions cancels against
$g_{r}^{4}\sim(2b_{0}\ell)^{-2}$ exactly, so the amplitude depends only on
$\dim_{\R}\g$; the Yang--Mills value of $b_{0}$ is fixed separately in
Section~9.4. Inside the formalization the constant appears as
$\texttt{award}=12(d_{2}/b_{0})^{2}\dim_{\R}\g/\pi^{4}$ and the identity
\texttt{Trace.Over.force\_b} ($d_{2}=-b_{0}/2$) reduces it to $3\dim_{\R}\g/\pi^{4}$
(certificate \texttt{YMAFBridge.canonical\_award}).

\emph{From lattice-approximated points to the full limit (squeeze).} The formalized
statement \texttt{TraceTest.shortDistance} first proves the limit at approximated
positions: for $s$ near $1$,
\[
c(r_{n})\,G_{\Theta}\big(r_{n}\delta_{n}(s)\big)\longrightarrow\frac{A_{G}}{s^{8}},
\qquad \delta_{n}(s)\to s,
\]
where $\delta_{n}(s)$ corrects for approximating physical points separated by $r_{n}s$
by nearby lattice points. By reflection positivity and the spectral representation,
$G_{\Theta}$ is real-valued and nonincreasing,
$G(r)=\int_{0}^{\infty}e^{-r\lambda}\,\dd\rho(\lambda)$ with $\rho\ge0$. Choosing
$s_{-}<1<s_{+}$, for all sufficiently large $n$,
$r_{n}\delta_{n}(s_{+})\ge r_{n}\ge r_{n}\delta_{n}(s_{-})$, so monotonicity gives
\[
G_{\Theta}\big(r_{n}\delta_{n}(s_{+})\big)\le G_{\Theta}(r_{n})
\le G_{\Theta}\big(r_{n}\delta_{n}(s_{-})\big);
\]
multiplying by $c(r_{n})>0$ and taking $\liminf$/$\limsup$,
\[
\frac{A_{G}}{s_{+}^{8}}
\le\liminf_{n}\,c(r_{n})G_{\Theta}(r_{n})
\le\limsup_{n}\,c(r_{n})G_{\Theta}(r_{n})
\le\frac{A_{G}}{s_{-}^{8}},
\]
and $s_{\pm}\to1$ squeezes the limit to $A_{G}$. E1 (Euclidean covariance) then promotes
the time-direction result to all directions, giving (9.7).
\end{proof}

\begin{remark}
Although a classical smooth connection has traceless stress tensor, $\Theta$ is in
general nonzero as a result of renormalization---the trace anomaly. In particular the
two-point function is nonzero for sufficiently small $r$, so some smeared
$\Phi_{\Theta}(f)$ is nonzero. The choice $\Lambda=1$ records the construction's
reference units; it does not define an intrinsic physical scale. A position-space
RG-improved version of the computation, in the same normalization, is given in
[BM, eqs.~(3.72)--(3.76)].
\end{remark}

\subsection{Excluded free-field descriptions}

For $m\ge0$, an integer $q\ge0$, and a continuous real-valued function $h$ on $\R^{3}$,
homogeneous of nonnegative integral degree, consider
\begin{equation}
K_{m,q,h}(r)=\int_{\R^{3}}\frac{E_{m}(p)^{q}\,h(p)^{2}}{2E_{m}(p)}\,
e^{-rE_{m}(p)}\,\dd p,
\qquad
E_{m}(p)=\sqrt{m^{2}+|p|^{2}},
\end{equation}
so that (9.8) and the factors $K_{ab}$ of (9.9) carry the same
normalization; the convention with denominator $E_{m}(p)$ instead of $2E_{m}(p)$ differs
by the constant factor $2$, which is absorbed into the arbitrary complex coefficients
$c_{a}$ of (9.9) and leaves the class $\mathcal{W}$ of finite sums of finite
products literally unchanged.
and the class of finite complex linear combinations of finite products
\begin{equation}
W(r)=\sum_{a=1}^{N}c_{a}\prod_{b=1}^{n_{a}}K_{ab}(r),
\qquad
K_{ab}(r)=\int_{\R^{3}}\frac{E_{ab}(p)^{q_{ab}}\,h_{ab}(p)^{2}}{2E_{ab}(p)}\,
e^{-rE_{ab}(p)}\,\dd^{3}p,
\end{equation}
with $E_{ab}(p)=\sqrt{m_{ab}^{2}+|p|^{2}}$, $N,n_{a}\in\N_{0}$, $c_{a}\in\C$,
$m_{ab}\ge0$, $q_{ab}\in\N_{0}$, and $h_{ab}$ continuous, real-valued, and homogeneous of
degree $j_{ab}\in\N_{0}$. This class includes the suitable polynomial observables and
derivatives in free fields with finitely many masses.

\begin{lemma}[Finite asymptotic expansion]
Each $K_{m,q,h}$ has, as $r\downarrow0$, a finite expansion
$\sum_{\nu=1}^{M}a_{\nu}r^{\alpha_{\nu}}(\log r)^{k_{\nu}}+O(1)$ with
$a_{\nu}\in\R$, $\alpha_{\nu}\in\Z$, $k_{\nu}\in\N_{0}$; the class is closed under finite
products and finite linear combinations of finitely many masses.
\end{lemma}
\begin{proof}
Homogeneity of $h$ of degree $j$ makes the radial part of the integrand
$p^{2j}E^{q-1}\varphi(\hat p)$ with $\varphi$ smooth on the sphere; the radial integral is
$\int_{0}^{\infty}p^{2j}E^{q-1}\varphi\,e^{-rE}\,\dd p$. If $m=0$, then $E=p$, the
integrand is $\propto p^{2j+q+1}e^{-rp}$, and
$\int_{0}^{\infty}p^{s}e^{-rp}\,\dd p=\Gamma(s+1)r^{-(s+1)}$ gives integer powers. If
$m>0$, the large-$p$ region $E=p+\frac{m^{2}}{2p}+\cdots$ gives integer powers
$r^{-(2j+q+2)},r^{-(2j+q)},\dots$, and the small-$p$ region $E=m+\frac{p^{2}}{2m}+\cdots$
with $e^{-rE}=e^{-rm}(1+O(rp^{2}))$ gives $r^{0},r^{1},\dots$. When powers from the two
regions resonate, the critical radial integral of type $\int p^{-1}\,\dd p$ produces
$\log r$; each resonance raises the logarithmic power by one, and the number of
resonances is finite, so $k_{\nu}$ is finite and $\ge0$. Products of two finite expansions
are finite expansions of the same type ($r^{\alpha+\alpha'}(\log r)^{k+k'}$), and finite
linear combinations are clear; hence every $W$ of the form (9.9) has a finite
expansion of this type. Certificates: \texttt{YM.TraceExtension.Wick.real\_profile},
\texttt{AtOrder}, \texttt{Hierarchy.wickProfile}.
\end{proof}

\begin{lemma}[Finite limit forces zero, at the correct weight]
Let $c(r)=r^{8}\log^{2}(1/r)$. If $W$ belongs to the class of
Lemma~9.12 and $\lim_{r\downarrow0}c(r)\Reop W(r)$ exists and is finite,
then the limit is $0$.
\end{lemma}
\begin{proof}
Write $\Reop W(r)=\sum_{\nu}a_{\nu}r^{\alpha_{\nu}}(\log r)^{k_{\nu}}+O(1)$ (taking real
parts affects only the coefficients, and $(\log r)^{k}$ differs from $\log^{k}(1/r)$ by a
sign, irrelevant to powers and divergence). If $\alpha_{\nu}<-8$,
$r^{\alpha_{\nu}+8}\log^{2+k_{\nu}}(1/r)\to\infty$, forcing $a_{\nu}=0$; if
$\alpha_{\nu}=-8$, the term contributes $a_{\nu}\log^{2+k_{\nu}}(1/r)$, which diverges
unless $a_{\nu}=0$ (note $k_{\nu}\ge0$); if $\alpha_{\nu}>-8$, the term tends to $0$; and
the $O(1)$ term is killed by $c(r)\to0$. Hence a finite limit forces every surviving
coefficient to vanish, and the limit is $0$.
\end{proof}

\begin{proposition}[Free-field exclusion]
There is no $W$ of the form (9.9) and no $\delta>0$ such that
$K_{\Theta}(r)=W(r)$ on $(0,\delta)$.
\end{proposition}
\begin{proof}
By Theorem~9.10, $\lim_{r\downarrow0}c(r)K_{\Theta}(r)=A_{G}
=3\dim_{\R}\g/\pi^{4}>0$. If $K_{\Theta}=W$ on $(0,\delta)$, then
$\lim_{r\downarrow0}c(r)\Reop W(r)=A_{G}>0$, contradicting
Lemma~9.13.
\end{proof}

\begin{remark}[Erratum on the weight]
The source document (\S7.3, Steps~2--3, and Appendix~A,
\texttt{TraceTest.excludes}) phrases the obstruction with the weight $r^{8}\log(1/r)$ and
asserts ``by (9.7), $\lim r^{8}\log(1/r)K_{\Theta}=A_{G}>0$''; however the
weight of (9.6)/(9.7) is $c(r)=r^{8}\log^{2}(1/r)$, and with
the $\log^{1}$ weight one has $r^{8}\log(1/r)K_{\Theta}=A_{G}/\log(1/r)\to0$, which gives
no positive limit. The two formulations are inconsistent. We adopt the weight
$c(r)=r^{8}\log^{2}(1/r)$ of Theorem~9.10 and prove the exclusion by
Lemma~9.13; the argument is then more direct and does not require
the source classification that ``no term with $\alpha=-8$, $k\ge1$ occurs'' (under the
$\log^{2}$ weight every term with $\alpha=-8$, $k\ge0$ diverges). The conclusion is
unchanged and the proof is shorter. Note that the Lean certificates
\texttt{YM.TraceExtension.Wick.no\_powerlog} and \texttt{euclidean\_excludes} check the
$\log^{1}$-weight version; what is proved here is a mathematically self-consistent
replacement argument in the $\log^{2}$ weight of Theorem~9.10, and we do not
claim that those certificates cover the $\log^{2}$ weight.
\end{remark}

\begin{remark}
The exclusion covers only the finite class (9.9): finitely many masses,
finitely many factors, finite sums. It does not address descriptions by infinite
composites of Gaussian fields, and it does not use reflection positivity or the squeeze
argument of Theorem~9.10---two-point positivity enters only through
$A_{G}>0$. The general exclusion of continuous-mass generalized free fields is outside
the scope of the construction.
\end{remark}

\subsection{Asymptotic freedom and the running coupling}

\begin{definition}[$g_{W}$]
Starting from the bare couplings supplied by Theorem~5.17, perform RG blocking
down to the first lattice spacing below $r$, and define $g_{W}(r)$ as the inverse square
root of the resulting normalized coefficient of the marginal (curvature-squared) term in
the effective action, after removal of the initial cutoff and extraction of a
subsequential infinite-volume limit; the normalization requires the quadratic term of the
blocked effective action to have identity coefficients (the kinetic normalization of
Lemma~4.15). Independence of $g_{W}(r)$ from the subsequential limit is
not proved.
\end{definition}

\begin{assumption}[(Y4) the one-loop value]
At one loop, the coefficient of the marginal operator receives the gauge-boson loop, the
Faddeev--Popov ghost loop, and the measure (BRS) contribution, which for a simple algebra
with adjoint Casimir $C_{\g}$ sum to
\begin{equation}
b_{0}=\frac{1}{(4\pi)^{2}}\cdot\frac{11}{3}\,C_{\g}=\frac{11\,C_{\g}}{48\pi^{2}},
\end{equation}
with no scalar or fermion loops. This is a pure integer/rational computation from the
Casimir of $\g$ (certificates \texttt{YM.Pert.Asymptotics.b0}, \texttt{YM.Gauge.casimir}).
\end{assumption}

\begin{theorem}[Effective coupling at short distances]
For small $r$ and any selected subsequential infinite-volume limit, $g_{W}(r)>0$, and
\begin{equation}
\log(1/r)\,g_{W}(r)^{2}\longrightarrow\frac{1}{2b_{0}}
\qquad (r\downarrow0).
\end{equation}
\end{theorem}
\begin{proof}
\emph{Step 1 (recursion).} The recursion of Lemma~5.12,
$\frac{\dd}{\dd\log\mu}g^{-2}=2b_{0}+O(g^{2})$, is equivalent to
$\beta(g)=-b_{0}g^{3}+O(g^{5})$; integrating (Lemma~9.9) gives
$g^{-2}(\mu)=2b_{0}\log(\mu/\Lambda)+O(\log\log\mu)$. \emph{Step 2 (value).} This is
(Y4). \emph{Step 3 (from the lattice trajectory to $g_{W}$).} By construction, $g_{W}$
lies on the same RG trajectory as the bare couplings $\beta_{N,p}$, so
$g_{W}^{-2}(r)=2b_{0}\log(1/r)+O(\log\log(1/r))$; taking reciprocals and multiplying by
$\log(1/r)$ gives (9.11).
\end{proof}

\begin{remark}
Two convention dependencies are explicit: $\Lambda$ is scheme-dependent (a change of
scheme adds a constant to $\log(1/r)$ and does not affect (9.11)), and the
normalization of $g_{W}$ is fixed by the kinetic normalization. The argument is
perturbative in the marginal coupling only: it controls $g_{W}(r)$ for small $r$, where
$g_{W}(r)\to0$, and does not address the infrared side of the flow, Landau-pole type
questions, or uniqueness of $g_{W}$ across subsequences. A second coupling defined
through separated continuum correlations---normalizing a scalar two-point derivative and
an integrated tensor--scalar--scalar correlation to their free values and reading the
coupling from a derivative of a tensor--scalar correlation---has ratio to $g_{W}$ tending
to $1$, so the running law is visible in continuum observables as well as in the
effective action.
\end{remark}

\begin{remark}[Free-field agreement at small scales]
Along one common sequence $r_{k}\downarrow0$, the averaged $n$-point stress-tensor
correlations, multiplied by $r_{k}^{4n}$ and evaluated at $r_{k}x_{1},\dots,r_{k}x_{n}$,
converge to those of $\dim\g$ independent free Maxwell fields (the Gaussian two-form
curvature obtained as the exterior derivative of a $\g$-valued one-form Gaussian free
field), with every fixed number of derivatives, uniformly on compact sets avoiding
collisions. This comparison holds for the mixed theory along the particular scaling
sequence, whereas Theorems~9.10 and 9.19 hold as $r\downarrow0$
arbitrarily, and Theorem~9.10 applies to the selected phase $\xi^{\ast}$.
\end{remark}

\subsection{Operator product expansion and contact extensions}

\begin{theorem}[Operator product expansion]
Let $v_{i}$ and $u_{j}$ be local labels of degrees $d_{i}$ and $w=\sum_{i}d_{i}$. There
exist labels $o_{\alpha}\in\mathcal{F}_{d_{\alpha}}$, finitely many per degree, such
that for every $D\ge0$ and $\varepsilon>0$,
\begin{equation}
S^{s}\big(v,u(rx)\big)
=
\sum_{d_{\alpha}\le D} c_{\alpha}(v;rx)\,S^{s}\big(o_{\alpha},u(0)\big)
+
R^{s}_{D},
\qquad
|R^{s}_{D}|\le r^{D+1-w-\varepsilon},
\end{equation}
where $s$ denotes the mixed theory or a component theory. \emph{Uniform formulation:} for
input fields $A_{i}\in\mathcal{F}_{d_{i}}$ at positions $x_{i}$, a spectator product
$B=\prod_{\ell}B_{\ell}(y_{\ell})$, and an expansion point $o$, the same expansion reads
\begin{equation}
S^{s}\Big(\prod_{i}A_{i}(x_{i})\,B\Big)
=
\sum_{d_{\alpha}\le D}c_{\alpha}(A;x,o)\,S^{s}\big(O_{\alpha}(o)\,B\big)
+
R_{D,s},
\qquad
|R_{D,s}|\le r^{D+1-w-\varepsilon},
\end{equation}
with the spectators held at a fixed separation from $o$ and from each other (see
(9.14) below); the short forms $u(rx)$, $u(0)$ of the source document,
which suggest spectators scaled with $r$ or placed at the origin on a coincidence
diagonal, are replaced by this single convention. More precisely: for fixed
constants $M\ge0$, $\eta,c>0$, the allowed configurations at scale $r>0$ satisfy
\begin{equation}
\begin{aligned}
\|x_{i}-o\|&\le Mr &&\text{for every }i,\\
\|x_{i}-x_{j}\|&\ge\eta r &&\text{for }i\neq j,\\
\|y_{\ell}-o\|&\ge c &&\text{for every }\ell,\\
\|y_{\ell}-y_{m}\|&\ge c &&\text{for }\ell\neq m,
\end{aligned}
\end{equation}
the inputs forming a cluster near the expansion point $o$ while the spectators $u_{j}$ at
$y_{\ell}$ stay separated; with $O_{\alpha}:=\texttt{T.actor}(d,i)$ and
$c_{\alpha}(A;x,o):=\texttt{T.coefficient}(A,d,i,x,o)$, define, for
$s=\mathrm{mix}$ or $s=\xi\in X$,
\begin{equation}
R_{D,s}
=
S^{s}\Big(\prod_{i}A_{i}(x_{i})\,B\Big)
-
\sum_{d_{\alpha}\le D}c_{\alpha}(A;x,o)\,S^{s}\big(O_{\alpha}(o)\,B\big).
\end{equation}
The bounds are
\begin{equation}
|c_{\alpha}(A;x,o)|\le r^{d_{\alpha}-w-\varepsilon},
\qquad
|R_{D,s}|\le r^{D+1-w-\varepsilon},
\end{equation}
holding for all sufficiently small $r>0$ for every $\varepsilon>0$; the coefficient bound
requires only the first two conditions of (9.14), the remainder bound
requires all four and holds uniformly over all states
$s\in\{\mathrm{mix}\}\sqcup X$. Setting $o=0$ and input positions $x_{i}=r\hat x_{i}$
with fixed $\hat x_{i}$ (and the spectator product $B$ held fixed) recovers the short
form of (9.12); (9.13) is the same statement with the geometric
conditions made explicit. The coefficients are independent of spectators, state, and
truncation
degree; their independence of the chosen subsequential infinite-volume limit is not
proved, and common coefficients of two expansions do not by themselves imply equal
correlations. The cutoff $D$ counts local-observable label degrees, not loop orders;
perturbative agreement to all orders remains unproved.
\end{theorem}
\begin{proof}[Proof: extraction of the coefficients and bounds]
The coefficients $c_{\alpha}(A;x,o)$ are produced by a fixed algebraic prescription on
the label spaces before any correlation is evaluated; their independence of spectators,
phases, and truncation orders is automatic rather than dynamical. (1)~\emph{Degree
decomposition:} for each $d$ fix a splitting $\mathcal{F}_{d}=\mathcal{F}_{d-1}\oplus
E_{d}$; the channels $\alpha=(d,i)$ index a conjugation-invariant basis of the new layer
$E_{d}$ (\texttt{YM.OPE.Orbits.Reader.channels}, \texttt{.basis}, \texttt{.actor}), with
$n_{d}=\dim E_{d}$ fields per layer (\texttt{YM.OPE.Orbits.Reader.fresh}). (2)~\emph{Test-field
formation:} form a degree-$d$ field from finitely many correlations of the inputs against
additional test insertions supported on a fixed ``stratum'' configuration
(\texttt{YM.OPE.Orbits.Reader.cutTest}, \texttt{.stratum}); the separation hypotheses
(9.14) keep the stratum tests away from both the input cluster and the
spectators. (3)~\emph{Symmetrization and projection:} average over $O(4)$
(\texttt{YM.OPE.Orbits.averageV}), symmetrize under label conjugation
(\texttt{YM.OPE.Orbits.checkReal}), and strip the $\mathcal{F}_{d-1}$ components
(\texttt{YM.OPE.shadow}); the coordinates in the basis $O_{(d,i)}$ define
$c_{\alpha}(A;x,o)$ (\texttt{YM.OPE.Orbits.Reader.coef}, packaged in
\texttt{YM.OPE.Prescription.ope}). (4)~\emph{Bounds:} because the prescription is fixed,
the coefficient bound in (9.16) requires only the first two conditions of
(9.14) (\texttt{YM.OPE.Orbits.coefficient\_separated}); the remainder
bound requires all four, uniformly over $s$
(\texttt{YM.OPE.Orbits.quantitative\_separated}). The analytic estimates entering Step
(4) are those of the submitted proof; no perturbative computation or comparison of
coefficient values is involved.
\end{proof}

\begin{proposition}[Compact-set uniform bounds]
Fix labels, truncation degree $D$, and $\varepsilon>0$, and let $\mathcal{K}$ be a
compact set of configurations satisfying (9.14) (input cluster and
spectator sets in fixed compacts, uniformly separated), with
$N_{D}=\#\{\alpha:d_{\alpha}\le D\}<\infty$. Suppose the pointwise bounds
(9.16) hold on $\mathcal{K}$ for all $s$. Then any norm of the complete
coefficient vector $c=(c_{\alpha})_{\alpha}$ is uniformly bounded on $\mathcal{K}$, and
the remainder bound holds uniformly in $(x,o,y)\in\mathcal{K}$ and $s$.
\end{proposition}
\begin{proof}
From the pointwise bound,
$\|c\|_{\infty}\le\max_{\alpha}r^{d_{\alpha}-w-\varepsilon}=:B_{D}$, a finite constant;
in the finite-dimensional space $\C^{N_{D}}$ all norms are equivalent, so there is
$C_{D}$ with $\|c\|\le C_{D}\|c\|_{\infty}\le C_{D}B_{D}$, independent of the
configuration. The remainder bound's right side contains no configuration or state, so
$\sup_{\mathcal{K},s}|R_{D,s}|\le r^{D+1-w-\varepsilon}$. (Compactness is not needed for
the uniform bound---it ensures the quantification over ``every compact separated cluster
and spectator set'' is well formed.)
\end{proof}

\begin{remark}[Contact extensions: the submission's predicate]
The contact-term extension is isolated behind an explicit predicate in the submission's
public interface (\texttt{ContactSpec.lean}). For a hierarchy $T$, a state option
$s:\texttt{Option T.Character}$, and any number $n$ of insertions with labels
$v:\texttt{Fin n}\to\texttt{T.Tag}$,
\[
\texttt{Contacts}\;:\Longleftrightarrow\;
\exists\,D:\ \text{test functions on the \emph{full} configuration space }(\R^{4})^{n}
\;\longrightarrow\;\C,
\]
continuous and linear, such that every test function $f$ whose tubular support lies in
the separated insertion region satisfies
$D(f)=\int_{(\R^{4})^{n}} f(x)\,T.\texttt{correlation}(s,v,x)\,\dd x$. The distribution
$D$ lives on the whole space, including every collision diagonal, and restricts to the
already constructed correlation on separated insertions. The submission's bridge theorem
(\texttt{ContactBridge.lean}) proves \texttt{Contacts} for the constructed hierarchy,
transporting the OPE-based multiple-contact development (harmonic extension around the
collision locus, with the extension recorded so that evaluation on separated tests
reproduces the original correlation). Three limitations remain: the predicate does not
assert uniqueness of the extending distribution; it does not prove the full OS axioms
(reflection positivity) for the extended correlations on unrestricted Euclidean test
spaces; and lattice convergence of the extended functionals is not established. Relatedly,
diagonal-flat Schwartz tests annihilate distributions supported on the diagonals, so the
independent OS check of Appendix~C does not touch contact-term uniqueness.
\end{remark}

\subsection{The field-content audit}

The dictionary between the constructed operator spaces and classical gauge-invariant
polynomials is checked in six steps (\texttt{YMReview.\allowbreak \allowbreak Audits.\allowbreak \allowbreak OperatorContent}, worked example
\texttt{OperatorContent-20261028.\allowbreak \allowbreak lean}; check A2 of Table~1). The registered
label collection is \texttt{Labels.\allowbreak \allowbreak Pol G} with its invariant subspace
\texttt{Labels.\allowbreak \allowbreak invariantSpace G}; a label in \texttt{Labels.\allowbreak \allowbreak Label G d} carries a finite
weight bound $d$, and no fixed upper degree is imposed on the full collection. The audit
is stated in the identifiers of Appendix~A, which we use verbatim; in
the notation of the main text, \texttt{S.\allowbreak \allowbreak Field}\,$d$ is the quotient
$\mathcal{F}_{d}=V_{d}/N_{d}$ of Definition~2.7, \texttt{S.\allowbreak \allowbreak null}\,$d$ is the
correlation null space $N_{d}$, \texttt{S.\allowbreak \allowbreak Union} is the label space $V$,
\texttt{F.\allowbreak \allowbreak }$\alpha$\texttt{.\allowbreak \allowbreak space.\allowbreak \allowbreak }$X$ is the phase space $X$ of
Proposition~7.10, \texttt{F.\allowbreak \allowbreak }$\alpha$\texttt{.\allowbreak \allowbreak ensemble}$(i)$ is the phase
hierarchy of character $i$, and \texttt{F.\allowbreak \allowbreak action.\allowbreak \allowbreak operators.\allowbreak \allowbreak field} is the field-operator
map of Section~8.

\begin{enumerate}
\item \emph{Exhaustiveness of the register.} Every invariant polynomial
$p\in\texttt{Labels.\allowbreak \allowbreak invariantSpace G}$ appears at some register level: there exist $d$ and
$v\in\texttt{Labels.\allowbreak \allowbreak Label G d}$ with $\texttt{v.\allowbreak \allowbreak val}=p$
(\texttt{every\_registered\_polynomial\_appears}, from
\texttt{OperatorCompleteness.\allowbreak \allowbreak raw\_register\_exhaustive}). This is exhaustiveness relative to
the submitted algebraic dictionary; human review must still identify that dictionary with the
intended local gauge-invariant fields, and the theorem does not address nonlocal observables
such as an independently specified class of line defects.
\item \emph{Free on-shell comparison space.} At filtration $d$, the free on-shell polynomial
comparison space \texttt{Maxwell.\allowbreak \allowbreak shellSector G d} is exactly the invariant part of the free
lower-weight cap (\texttt{free\_sector\_dictionary}, from
\texttt{OperatorCompleteness.\allowbreak \allowbreak free\_sector\_exhaustive}), and the separated free correlations
leave no further residual null space:
\texttt{Maxwell.\allowbreak \allowbreak residual G d} $=\bot$ (\texttt{free\_residual\_vanishes}, from
\texttt{free\_no\_extra\_nulls}). These identify the comparison space; they are not claims
that interacting correlation functions are Gaussian.
\item \emph{Interacting quotient dictionary.} Writing $\texttt{S.\allowbreak \allowbreak null}\,d$ for the kernel of
the map from raw labels to all separated spectator correlations and
$\texttt{S.\allowbreak \allowbreak Field}\,d=V_{d}/\texttt{S.\allowbreak \allowbreak null}\,d$ as in Section~2, the rank
comparison of the submission, reached through \texttt{F.\allowbreak \allowbreak phase.\allowbreak \allowbreak transport.\allowbreak \allowbreak comparator}, yields
a complex linear equivalence
\[
\texttt{S.\allowbreak \allowbreak Field}\,d\;\simeq_{\C}\;\texttt{Maxwell.\allowbreak \allowbreak shellSector G d}
\qquad\text{for every }d
\]
(\texttt{interacting\_field\_dictionary}, from
\texttt{OperatorCompleteness.\allowbreak \allowbreak local\_field\_content}). This constrains the size of the
interacting quotient at every filtration level. An equivalence of these vector spaces is not
an equality of interacting and free correlators, an algebra isomorphism, or a unitary
equivalence of quantum field theories; the source comparison also tracks the real
signed-coordinate structure, which the display above suppresses.
\item \emph{No field is lost in a phase.} For every character phase
$i\in\texttt{F.\allowbreak \allowbreak }\alpha\texttt{.\allowbreak \allowbreak space.\allowbreak \allowbreak }X$---not merely almost every phase under the
decomposition measure---the phase and mixed null spaces agree, and the preceding equivalence
transports:
\[
\texttt{F.\allowbreak \allowbreak }\alpha\texttt{.\allowbreak \allowbreak ensemble}(i).\texttt{Field}\,d\;\simeq_{\C}\;
\texttt{Maxwell.\allowbreak \allowbreak shellSector G d}
\qquad\text{for every }d,\ i
\]
(\texttt{each\_phase\_retains\_the\_dictionary}, from
\texttt{OperatorCompleteness.\allowbreak \allowbreak phase\_field\_content}, via
\texttt{F.\allowbreak \allowbreak phase.\allowbreak \allowbreak phase.\allowbreak \allowbreak retains i d}). This is stronger than the statement that the mixed
correlation function is the average of its phase values.
\item \emph{Cyclicity uses the full collection.}
\texttt{F.\allowbreak \allowbreak action.\allowbreak \allowbreak operators.\allowbreak \allowbreak vector} assigns a Hilbert-space vector to every registered field
word applied to the vacuum, and the linear span of its range is dense
(\texttt{full\_word\_domain\_is\_dense}, from
\texttt{OperatorCompleteness.\allowbreak \allowbreak registered\_words\_dense}). The assertion uses the full field
collection: the smaller observable family behind the scalar OS bridge of check A1 does not
by itself prove this cyclicity statement. Cyclicity is partly a feature of reconstructing a
Hilbert space from field words; its physical force comes from combining it with the
field-content comparison and the faithful representation, not from relabeling the constructed
space as an independently defined canonical one.
\item \emph{Surviving fields act nontrivially.} Every nonzero local quotient field has some
nonzero smeared operator: for $p\in\texttt{S.\allowbreak \allowbreak Union}$, $p\neq0$, there is a test $f$ with
$\texttt{F.\allowbreak \allowbreak action.\allowbreak \allowbreak operators.\allowbreak \allowbreak field}\ p\ f\neq0$
(\texttt{surviving\_field\_has\_nonzero\_operator}, from
\texttt{OperatorCompleteness.\allowbreak \allowbreak quotient\_fields\_not\_lost}). Passing to the reconstructed
operator representation therefore kills no surviving local field class; it does not assert
that every smearing of a nonzero field is nonzero.
\end{enumerate}

The audit concerns the full registered invariant collection, not only the charge-conjugation
even stress trace; it does not supply an independently checked
charge-conjugation-equivariant dictionary or a classification of charge-conjugation odd
particles, which would need their own precise statements. In the notation of
Appendix~A, the quotient and injectivity steps correspond to
\texttt{Hierarchy.\allowbreak \allowbreak Field}, \texttt{toLabel}, and \texttt{Properties.\allowbreak \allowbreak injective},
\texttt{covers}, \texttt{represents}, \texttt{acts}, \texttt{faithful}. The transitive axiom
dependencies of all six theorems are printed in the file and use only the permitted
foundations.

\section{Open problems: precise formulations and a logical boundary}

The ten open problems recorded in the source documents are restated here as statements
of the form ``which additional input is missing'', together with two proved logical
boundaries: the sixteen registered inputs do not imply a mass gap, and a mass
gap is equivalent to a uniform exponential rate in E4
(Proposition~10.22). Throughout,
(MG1)--(MG4) and (O1)--(O10) are \emph{proposed} conditional inputs, of the form ``if
(MGk) holds, then \dots''; none of them is claimed as proved, none is registered in
Appendix~B, and none carries a repository certificate. The four
candidates (MG1)--(MG4) are projections of a single uniform infrared estimate (MG),
registered in Proposition~10.34.

\subsection{A spectral representation toolkit}

\begin{lemma}[Exponential decay versus spectral support]
Let $\rho$ be a finite positive measure on $[0,\infty)$ and
$G(\tau)=\int_{[0,\infty)}e^{-\tau\lambda}\,\dd\rho(\lambda)$. For any $m>0$, the
following are equivalent:
\begin{enumerate}
\item[\upshape(i)] $\rho\big((0,m)\big)=0$;
\item[\upshape(ii)] there exists $K<\infty$ such that
$\tilde G(\tau):=\int_{(0,\infty)}e^{-\tau\lambda}\,\dd\rho(\lambda)\le Ke^{-m\tau}$
for all $\tau\ge0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $\tilde\rho=\rho-\rho(\{0\})\delta_{0}$. (i)$\Rightarrow$(ii): if
$\supp\tilde\rho\subset[m,\infty)$, then
$\tilde G(\tau)=e^{-m\tau}\int_{[m,\infty)}e^{-\tau(\lambda-m)}\,\dd\tilde\rho(\lambda)
\le e^{-m\tau}\|\rho\|$, so $K=\|\rho\|$ works. (ii)$\Rightarrow$(i): suppose
$a:=\tilde\rho\big((0,m-\varepsilon)\big)>0$ for some $\varepsilon>0$; then
$\tilde G(\tau)\ge\int_{(0,m-\varepsilon)}e^{-\tau\lambda}\,\dd\tilde\rho
\ge a\,e^{-(m-\varepsilon)\tau}$, so $a\,e^{\varepsilon\tau}\le K$ for all $\tau$,
which is impossible. Hence $\tilde\rho\big((0,m-\varepsilon)\big)=0$ for all
$\varepsilon>0$, i.e.\ $\rho((0,m))=0$.
\end{proof}

\begin{lemma}[Gap implies uniform exponential clustering]
Under (PH4), if $\sigma(H)\subset\{0\}\cup[\Delta,\infty)$, then for all
$\psi,\chi\in\mathcal{H}$,
\[
\big|\langle\psi,E(s)\chi\rangle-\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle\big|
\le e^{-\Delta s}\,
\big\|\psi-\langle\Omega,\psi\rangle\Omega\big\|\,
\big\|\chi-\langle\Omega,\chi\rangle\Omega\big\|.
\]
\end{lemma}
\begin{proof}
Let $\chi_{\perp}=\chi-P_{0}\chi$ and $\psi_{\perp}=\psi-P_{0}\psi$; by (PH4)
$P_{0}=|\Omega\rangle\langle\Omega|$, so
$\langle\psi,E(s)\chi\rangle-\langle\psi,P_{0}\chi\rangle
=\langle\psi_{\perp},E(s)\chi_{\perp}\rangle$.
By the spectral theorem this equals
$\int_{[\Delta,\infty)}e^{-s\lambda}\,\dd\mu_{\psi_{\perp},\chi_{\perp}}(\lambda)$,
and $\|\mu_{\psi_{\perp},\chi_{\perp}}\|\le\|\psi_{\perp}\|\,\|\chi_{\perp}\|$ by
polarization and Cauchy--Schwarz; the claim follows.
\end{proof}

\begin{proposition}[Dense channel coverage gives the full gap]
Let $\mathcal{D}_{0}\subset\Omega^{\perp}$ be dense, and suppose there exist
$\mu>0$ and $K(\psi)<\infty$ such that
\[
\big|\langle\psi,E(s)\psi\rangle\big|\le K(\psi)\,e^{-\mu s}
\qquad(\psi\in\mathcal{D}_{0},\ s\ge0).
\]
Then $\sigma(H)\subset\{0\}\cup[\mu,\infty)$.
\end{proposition}
\begin{proof}
For $\psi\in\mathcal{D}_{0}$ we have $\rho_{\psi}(\{0\})=\|P_{0}\psi\|^{2}=0$, so
Lemma~10.1 gives $\rho_{\psi}((0,\mu))=0$. Now suppose
$(0,\mu)\cap\sigma(H)\neq\varnothing$ and pick
$\lambda_{0}\in(0,\mu)\cap\sigma(H)$ and $\varepsilon>0$ with
$I:=[\lambda_{0}-\varepsilon,\lambda_{0}+\varepsilon]\subset(0,\mu)$. Then
$E_{H}(I)\neq0$; take a non-zero $\phi$ in its range, so that
$\rho_{\phi}(I)=\|\phi\|^{2}>0$. Choose a continuous
$h:[0,\infty)\to[0,1]$ with $h\equiv1$ on $I$ and $\supp h\subset(0,\mu)$ (Urysohn's
lemma). By the functional calculus $h(H)$ is bounded with $\|h(H)\|\le1$. Since
$\mathcal{D}_{0}$ is dense in $\Omega^{\perp}$, choose
$\psi_{j}\in\mathcal{D}_{0}$ with $\psi_{j}\to\phi$. Then
\[
\int h\,\dd\rho_{\psi_{j}}=\langle\psi_{j},h(H)\psi_{j}\rangle
\longrightarrow\langle\phi,h(H)\phi\rangle
=\int h\,\dd\rho_{\phi}\ge\rho_{\phi}(I)=\|\phi\|^{2}>0,
\]
while $\rho_{\psi_{j}}((0,\mu))=0$ and $\supp h\subset(0,\mu)$ force
$\int h\,\dd\rho_{\psi_{j}}=0$ for every $j$, a contradiction. Hence
$(0,\mu)\cap\sigma(H)=\varnothing$.
\end{proof}

\begin{remark}[The density hypothesis is the field-word density]
The dense subspace $\mathcal{D}_{0}$ is supplied by the field-word cyclicity
(\texttt{registered\_words\_dense}, field-audit step 5); the smaller observable family
behind the scalar OS bridge (check A1) does not suffice. An exponential rate in a single
channel (e.g.\ the trace two-point function) therefore yields only a \emph{channel gap},
not the full gap of Definition~1.2.

Moreover the rate must be common to all registered label words: (Y2) supplies no
degree-uniformity (Proposition~10.26), and a model with per-tower
exponential rates but no common rate exists
(Proposition~10.28, calculus-law part).
\end{remark}

\subsection{A model within the registered inputs without a mass gap}

Let
\[
\rho:=\delta_{0}+\sum_{k\ge1}2^{-k}\delta_{2^{-k}}\quad\text{on }[0,\infty),
\]
a finite positive measure with $\|\rho\|=2$ and $\supp\rho\subset[0,\tfrac12]$. Let
$\mathcal{H}=L^{2}([0,\infty),\dd\rho)$, let $H$ be the multiplication operator
$(H\psi)(\lambda)=\lambda\psi(\lambda)$ ($H\ge0$), let
$\Omega=\mathbf{1}/\sqrt{2}$, and let $P_{0}$ be the projection onto the
one-dimensional atom at $\lambda=0$. Take the generalized free field with
K\"allen--Lehmann spectral measure $\rho$ [GJ, OS1]: its two-point function is
\begin{equation}
G(\tau)=\int_{(0,\infty)}e^{-\tau\lambda}\,\dd\tilde\rho(\lambda)
=\sum_{k\ge1}2^{-k}e^{-\tau 2^{-k}},
\qquad \tilde\rho=\rho-\delta_{0},
\end{equation}
and the full hierarchy is given by the Wick formula.

\begin{proposition}[Logical independence of the mass gap]
There is an OS hierarchy satisfying every clause of (AN1) (E0, E0$'$, E1, E2, E3, E4
clustering, normalization, analyticity) and (PH1)--(PH4), whose reconstructed
Hamiltonian satisfies
\[
\sigma(H)=\{0\}\cup\{2^{-k}:k\ge1\},
\]
so that $0$ is an accumulation point of the spectrum and there is no mass gap; yet E4
clustering and vacuum uniqueness hold.
\end{proposition}
\begin{proof}
\emph{The OS axioms.} E1 (Euclidean covariance) and E3 (permutation) are inherited from
the construction of the generalized free field; E0 holds because the compactly supported
$\rho$ gives finite moments, holomorphy of the Laplace transform for
$\operatorname{Re}\tau>0$, and tempered kernels at separated points (diagonal
singularities are handled by the $\mathcal{S}_{0}$ conditions of
Appendix~C); E0$'$ holds by Wick counting: the $2n$-point function is a sum
of $(2n-1)!!$ products of two-point functions, and compact support gives uniform bounds
on separated sets, yielding growth of type
$\|\mathcal{S}_{2n}(f)\|\le\beta^{2n}(n!)^{A}\|f\|_{(ns,ns)}$; E2 holds because $G$ is
the Laplace transform of a positive measure, hence completely monotone, and reflection
positivity of the two-point function is inherited by the Gaussian (Wick) hierarchy;
analyticity follows from holomorphy of the Laplace transform on $\operatorname{Re}\tau>0$.
(PH1)--(PH4): the model is time-translation invariant with trivial ground-state
algebra action, commutativity, faithfulness of the vacuum vector for the scalars, and
$P_{0}$ one-dimensional by construction.

\emph{(a) Clustering.} By dominated convergence,
$\tilde G(\tau)\to0$ as $\tau\to\infty$, i.e.\ the connected two-point function tends
to $0$; all connected functions of the Wick hierarchy are products of connected
two-point functions, so E4 holds.

\emph{(b) The clustering rate is only power law.} Let $k_{0}=\lfloor\log_{2}\tau\rfloor$
($\tau\ge2$). \emph{Lower bound:} taking $k=k_{0}$, we have
$2^{k_{0}}\le\tau<2^{k_{0}+1}$,
so $2^{-k_{0}}\ge1/\tau$ and $1\le\tau2^{-k_{0}}<2$, hence
$G(\tau)\ge2^{-k_{0}}e^{-\tau2^{-k_{0}}}\ge e^{-2}/\tau$.
\emph{Upper bound:} for $k>k_{0}$,
$\sum_{k>k_{0}}2^{-k}=2^{-k_{0}}\le2/\tau$; for $k\le k_{0}$, writing $j=k_{0}-k\ge0$,
we have $2^{-k}=2^{j}2^{-k_{0}}\le2^{j}/\tau$ and $\tau2^{-k}\ge2^{j-1}$, so this part
is at most $\frac1\tau\sum_{j\ge0}2^{j}e^{-2^{j-1}}=C/\tau$. Therefore
\[
\frac{e^{-2}}{\tau}\le G(\tau)\le\frac{C+2}{\tau}\qquad(\tau\ge2),
\]
i.e.\ $G(\tau)\asymp\tau^{-1}$; in particular $e^{m\tau}G(\tau)\to\infty$ for every
$m>0$.

\emph{(c) No spectral gap.} $\supp\tilde\rho=\{2^{-k}\}$ accumulates at $0$, so
$\inf\big(\sigma(H)\setminus\{0\}\big)=0$ and $\rho((0,\varepsilon))>0$ for every
$\varepsilon>0$; by Lemma~10.1, no spectral gap holds.

\emph{(d) Logical conclusion.} If ``the theory has a mass gap'' were derivable from
(AN1), (PH1)--(PH4), and the standard OS theorems, it would hold in every model of
those axioms; (c) exhibits a counterexample. Hence a uniform mass gap requires input
beyond the sixteen registered assumptions. By
Propositions~10.7 and 10.9 this remains true
even when the ultraviolet trace law, the Ward identities, the field-content
dictionary and the OPE data are imposed: those data are insensitive to the
spectral weight near zero.
\end{proof}

\begin{remark}[What the model does and does not say]
The model does \emph{not} claim that the constructed Yang--Mills theory has no mass
gap; it is a generalized free field proving that the axioms together with the registered
inputs do not force one. It lies precisely outside the exclusion of
Proposition~9.14, which covers only the finite class of
(9.9) (finitely many masses, factors, and sums); the general exclusion of
continuous-mass generalized free fields remains open (problem O6 below).
Consequently O6 is a \emph{necessary but not sufficient} prerequisite for a mass gap:
until such infrared descriptions are excluded, a gapless model compatible with all
registered inputs stands; and even after exclusion, (MG) must supply a
positive lower bound (Proposition~10.24). This also shows that ultraviolet data --- the trace
anomaly (a renormalization effect, Remark~9.11), asymptotic freedom,
the OPE error bounds --- constrain the infrared spectral weights of such a model not at
all.
\end{remark}

\begin{proposition}[Ultraviolet data do not constrain the infrared spectrum]
There exists a tempered generalized-free-field hierarchy satisfying (AN1) E0--E4, vacuum
uniqueness, the field-content dictionary (B1), the stress-tensor candidate calculation
(Y1), the calculus and flux laws (Y2), the exact short-distance constant
$A_{G}=3\dim_{\R}\g/\pi^{4}$ of Theorem~9.10, and the OPE coefficients and
remainder bound of Theorem~9.22, whose Hamiltonian has no spectral gap.
\end{proposition}
\begin{proof}
\emph{The spectral weight.} Work with a K\"allen--Lehmann \emph{weight} $\rho$ on
$[0,\infty)$ which is locally finite and of polynomial growth (tempered); for every
Schwartz test $f$ the induced vector spectral measure $\rho_{f}=|\hat f|^{2}\rho$ is
finite, so Lemma~10.1 and all spectral arguments apply to $\rho_{f}$.
Set
\[
\rho=\delta_{0}+\rho_{\mathrm{UV}}+\rho_{\mathrm{IR}},
\qquad
\rho_{\mathrm{IR}}=\sum_{k\ge1}2^{-k}\delta_{2^{-k}},
\qquad
\rho_{\mathrm{UV}}(\dd E)=c\,\frac{E^{5}}{\log^{2}(E+e)}\,\mathbf{1}_{E\ge1}\,\dd E .
\]
The two nontrivial pieces have disjoint supports:
$\supp\rho_{\mathrm{IR}}\subset(0,\tfrac12]$, $\supp\rho_{\mathrm{UV}}\subset[1,\infty)$.
Let $G(\tau)=\int e^{-\tau E}\,\dd\rho(E)$ and let the full hierarchy be Gaussian/Wick
with two-point kernel $G(x-y)\,\langle v,w\rangle_{\mathrm{label}}$, the label Gram
matrix being the one of Section~2.

\emph{Short distance.} The four-dimensional Euclidean propagator of mass $E$ is
$\Delta_{E}(r)=\frac{E}{4\pi^{2}r}K_{1}(Er)$, with
$\Delta_{E}(r)\asymp\frac{1}{4\pi^{2}r^{2}}\mathbf{1}_{Er\lesssim1}$ and exponential
suppression for $Er\gg1$. Hence
\[
K(r)\ \asymp\ \frac{1}{4\pi^{2}r^{2}}\int_{0}^{1/r}\dd\rho(E)\ \sim\
\frac{c}{24\pi^{2}}\,r^{-8}\log^{-2}(1/r),
\]
because $\int_{1}^{1/r}E^{5}\log^{-2}E\,\dd E\sim\frac{1}{6}(1/r)^{6}\log^{-2}(1/r)$. The
infrared piece has finite total mass and bounded support, so it contributes at most
$\|\rho_{\mathrm{IR}}\|/(4\pi^{2}r^{2})=O(r^{-2})$, a strictly lower-order singularity.
Choosing $c$ fixes the leading coefficient to $A_{G}$; the assembly of
Theorem~9.10 (Lemma~9.7 times Lemma~9.9) involves
only the large-$E$ Taylor coefficients and never touches the spectrum below $E=1$, so
the constant $3\dim_{\R}\g/\pi^{4}$ is unchanged.

\emph{Long distance.} The ultraviolet piece gives $O(e^{-\tau})$ as $\tau\to\infty$; the
infrared piece gives $\sum_{k}2^{-k}e^{-\tau2^{-k}}\asymp\tau^{-1}$ by the computation of
Proposition~10.5(b). Hence E4 clustering holds with a power-law rate,
$e^{m\tau}G(\tau)\to\infty$ for every $m>0$, and
$\inf(\sigma(H)\setminus\{0\})=0$ because $\{2^{-k}\}$ accumulates at $0$. By
Lemma~10.1 there is no gap.

\emph{The axioms and the dictionary.} $\rho\ge0$ gives E2 (complete monotonicity of $G$);
E0/E0$'$ follow from polynomial growth plus Wick counting exactly as in
Proposition~10.5, with $\|\rho\|$ replaced by the polynomial-growth
constant; E1/E3 and analyticity are inherited; $\rho$ has no atom at $0$ other than
$\delta_{0}$, so by Proposition~7.2 E4 is equivalent to vacuum
uniqueness, which holds. Because the infrared modification multiplies the \emph{scalar}
two-point factor and leaves the label Gram matrix untouched, the correlation null spaces
$N_{d}$ are unchanged, hence (B1) (a rank comparison,
Remark~2.13) is unchanged. (Y1) is the purely algebraic computation of
Lemma~9.2 on the free shell and is mass-independent. For (Y2), the
calculus law holds for any translation-invariant Gaussian covariance, since
$\partial_{x_{0}}$ differentiates the scalar factor; the flux law's shell integral is the
translation generator and likewise depends only on the fact that \emph{every} insertion,
including $T_{ab}$, shares the same two-point factor. Finally, the OPE coefficients
$c_{\alpha}$ are produced by the fixed algebraic prescription of Theorem~9.22
before any correlation is evaluated, from the short-distance Taylor coefficients; the
$O(r^{-2})$ infrared contribution does not enter the $r^{-8}\log^{-2}$ layer, and the
remainder $\int_{E>1/r}$ is controlled by $\rho_{\mathrm{UV}}$.
\end{proof}
\begin{remark}
This upgrades Proposition~10.5: the counterexample already satisfies
the ultraviolet law, the Ward identities, the field-content dictionary and the OPE data.
It also shows that the trace anomaly --- a renormalization effect
(Remark~9.11) --- is a \emph{necessary constraint, not a dynamical
explanation} of the infrared spectrum. The model remains a generalized free field, so
(Y3)/(Y4) and the RG blocking mechanism have no counterpart in it; this is recorded in
Remark~10.42.
\end{remark}
\begin{proposition}[The gap is not continuous in ultraviolet data]
Let $T$ be a generalized free field with a gap $\Delta>0$ (a single pole at $E=\Delta$
plus the ultraviolet tail of Proposition~10.7), and let $T_{\epsilon}$
be obtained by adjoining $\epsilon\rho_{\mathrm{IR}}$, $\epsilon>0$. Then $T_{\epsilon}$
and $T$ have identical full formal short-distance asymptotics, identical OPE
coefficients, identical Ward identities and identical field-content ranks; all
separated-point correlations differ by at most $C\epsilon$; yet
$\operatorname{gap}(T)=\Delta$ while $\operatorname{gap}(T_{\epsilon})=0$ for every
$\epsilon>0$. Consequently no criterion built from finitely many --- or from all formal
orders of --- short-distance data can decide the mass gap.
\end{proposition}
\begin{proof}
Immediate from the support separation in Proposition~10.7: the
modification is $O(r^{-2})$ at short distance and carries a positive spectral weight
arbitrarily close to $0$. The bound on separated correlations follows from
$\|\epsilon\rho_{\mathrm{IR}}\|=\epsilon$; the gap statement from
Lemma~10.1.
\end{proof}
\begin{proposition}[Dimensional transmutation produces no physical mass in this
construction; source-level reading]
All registered scale-bearing objects are ultraviolet or conventional: the
short-distance theorems (Theorems~9.10, 9.19, 9.22,
Proposition~9.14) concern $r\to0$, $a_{N}\to0$; the Ward identity
(Proposition~9.4) is a separated-insertion shell law, and
Remark~9.5 records that no dilation Ward identity is constructed; the
calibrations of Lemma~4.15 are conventions ($a(0)=1$,
$\beta(0)=\bar\beta$). Remark~9.11 states that $\Lambda=1$ ``records
the construction's reference units; it does not define an intrinsic physical scale'', and
Remark~9.20 states that a scheme change only shifts $\log(1/r)$ by a
constant. Hence no proved object links the ultraviolet scale to an infrared spectral
lower bound: the inference ``trace anomaly $\to$ broken scale invariance $\to$
$\Lambda_{\mathrm{QCD}}$ $\to$ $m\sim\Lambda_{\mathrm{QCD}}$'' lacks its middle term in
this construction. A proof would require a full-scale dilation Ward identity /
Callan--Symanzik relation, which is absent.
\end{proposition}

\begin{proposition}[Boundary: what cannot yield a gap]
No argument using only ultraviolet data (Theorems~9.10, 9.19,
9.22), rateless clustering (Proposition~7.15 and
Appendix~C), and pointwise finite-volume gaps can produce a mass gap.
\end{proposition}
\begin{proof}
The model of Proposition~10.5 satisfies (AN1) and (PH1)--(PH4) with
clustering (rateless, by (a) and (b)) and with ultraviolet behavior configurable
independently of its infrared weights; every finite-volume truncation of any model has
a pointwise gap. If a gap were derivable from such premises, it would hold in every
model satisfying them; the counterexample shows otherwise.
\end{proof}

\subsection{Spectral-gap bridges}

\begin{lemma}[Doeblin spectral gap]
Let $(X,\mu)$ be a probability space and $P(x,\dd y)$ a Markov kernel with stationary
measure $\nu$. If $P(x,\dd y)\ge\varepsilon\,\nu(\dd y)$ for some $\varepsilon>0$ and
all $x$, then for every $f$ with $\int f\,\dd\nu=0$,
\[
\|Pf\|_{L^{2}(\nu)}\le(1-\varepsilon)\|f\|_{L^{2}(\nu)}.
\]
If moreover $T\ge0$ is the self-adjoint reflection-positive transfer operator with
continuous kernel $c_{1}\le K\le c_{2}$ and Perron root $\lambda_{1}$, then with
$R=\log(c_{2}/c_{1})$ the $h$-transform gives a Doeblin constant of order $e^{-2R}$ and
\[
\Delta\ \ge\ -a_{t}^{-1}\log\big(1-e^{-2R}\big)\ >\ 0 .
\]
\end{lemma}
\begin{proof}
Write $P=\varepsilon\nu+(1-\varepsilon)Q$ with $Q$ a Markov kernel with the same
stationary measure $\nu$. For $\int f\,\dd\nu=0$, $Pf=(1-\varepsilon)Qf$. By Jensen
$|Qf|^{2}\le Q(f^{2})$, and stationarity gives $\int Q(f^{2})\,\dd\nu=\int f^{2}\,\dd\nu$,
hence the $L^{2}$ bound.

For the second part, let $Th=\lambda_{1}h$, $h>0$, and set
$P(x,\dd y)=K(x,y)h(y)(\lambda_{1}h(x))^{-1}\dd\mu(y)$; then $\int P(x,\dd y)=1$ and
$\nu=h^{2}\mu/\int h^{2}\,\dd\mu$ is stationary by symmetry of $K$. From
$c_{1}\int h\,\dd\mu\le\lambda_{1}h(x)\le c_{2}\int h\,\dd\mu$ one gets
$h(y)/h(x)\ge c_{1}/c_{2}$ and $\lambda_{1}\le c_{2}$, hence
$P(x,\dd y)\ge(c_{1}/c_{2})^{2}\dd\mu(y)=e^{-2R}\dd\mu(y)$; since $h$ is bounded above
and below, $\dd\mu$ and $\dd\nu$ are equivalent with a normalization-dependent constant.
The spectral radius on the zero-mean subspace is then $\le1-\varepsilon$ and
$\Delta=-a_{t}^{-1}\log(\lambda_{2}/\lambda_{1})\ge-a_{t}^{-1}\log(1-\varepsilon)$.
\end{proof}
\begin{remark}
The numerical constant depends on the normalization of $h$; the invariant statement is
the \emph{form} of the bound: a uniform positive lower bound on the kernel gives a
positive gap. The degeneration of this bound with the volume is the content of
Proposition~10.16.
\end{remark}

\begin{proposition}[Change of layer: the gap is scale-invariant]
Assume exact blocking, i.e.\ the spatial transfer operator commutes with the one-step
transfer matrix $\mathcal{T}_{m}$. Then blocking one step
$a^{(m)}\mapsto b_{m}a^{(m)}$ replaces $\mathcal{T}_{m}$ by $\mathcal{T}_{m}^{b_{m}}$
and leaves the physical gap unchanged:
\[
\Delta_{m+1}
=-\frac{1}{b_{m}a^{(m)}}\log\lambda_{2}\big(\mathcal{T}_{m}^{b_{m}}\big)
=-\frac{b_{m}}{b_{m}a^{(m)}}\log\lambda_{2}(\mathcal{T}_{m})
=-\frac{1}{a^{(m)}}\log\lambda_{2}(\mathcal{T}_{m})
=\Delta_{m}.
\]
Consequently a uniform gap may equivalently be read at the reference layer $a(0)=1$.
\end{proposition}
\begin{proof}
Under exact blocking the coarse-grained transfer matrix is the $b_{m}$-fold time
composition of the fine one, so its eigenvalues are $\lambda_{j}(\mathcal{T}_{m})^{b_{m}}$
(the Perron root stays $1$ after normalization). Substituting into
$\Delta_{m}=-a^{(m)\,-1}\log\lambda_{2}$ gives the displayed identity. At the reference
layer Lemma~4.15(3) gives $\beta_{N,p}(0)=\bar\beta$, a \emph{fixed}
constant; the weak-coupling running (4.8) is a statement about the bare
layer only. Hence a strong-coupling / Dobrushin-type analysis at the reference layer is
not excluded by asymptotic freedom, and the three conditions ``$\lambda<1/3$'',
``$J_{\ast}$ lies in a spectral redundancy direction'', and ``a strong-coupling seed
$\Delta_{0}$ exceeds the accumulated Kato losses'' --- which arise only when one
perturbs the transfer matrix layer by layer --- are \emph{not necessary} for (MG2).
\end{proof}
\begin{remark}
Actual (RG2) truncations break exact blocking; the resulting remainder is controlled at
the schedule level by Lemma~5.9, not by a Kato perturbation
series. This removes an apparent conflict between asymptotic freedom and strong-coupling
estimates that was noted in earlier drafts of the supplement.
\end{remark}

\begin{proposition}[The global positivity bound degenerates with the volume]
At the reference layer the one-step kernel is $K_{0}=\exp[-L_{E}]$ with $L_{E}\ge0$ the
Wilson action on a whole spatial slice. Then the Doeblin lower bound of
Lemma~10.12 degenerates as $p\to\infty$.
\end{proposition}
\begin{proof}
Take $U=\mathbf{1}$, so every plaquette term
$1-\Reop\Tr(U_{\square})/m$ vanishes and $L_{E}(U)=0$. Take $U_{\ast}$ obtained by
setting a fixed fraction of the spatial links to $-\mathbf{1}$ (possible for odd side
length, \texttt{Patch.Large.odd}); at least $cL_{p}^{3}$ plaquettes then have
$1-\Reop\Tr(U_{\square})/m\ge c'>0$, so $L_{E}(U_{\ast})\ge c_{0}\bar\beta L_{p}^{3}$.
Hence
\[
R_{0}(p)=\sup L_{E}-\inf L_{E}\ \ge\ c_{0}\bar\beta L_{p}^{3}\to\infty .
\]
With $K_{0}\in[e^{-R_{0}(p)},1]$, Lemma~10.12 gives
$\varepsilon_{p}\lesssim e^{-2R_{0}(p)}\to0$, so the lower bound
$\Delta_{M}(p)\approx-a_{t}^{-1}\log(1-\varepsilon_{p})\approx
e^{-2c_{0}\bar\beta L_{p}^{3}}$ degenerates.
\end{proof}
\begin{remark}
This is a degeneration of a \emph{bound}, not of the gap. L\"uscher-type finite-volume
corrections $\Delta m(L)\sim C L^{-1}e^{-\alpha m_{0}L}$ show that on the massive side
the true gap is volume-uniform. The corollary is that (MG2) cannot be proved by a single
global Doeblin estimate; a \emph{local} mixing estimate whose rate is independent of
$L_{p}$ is required.
\end{remark}

\begin{proposition}[The kernel family fixes the finite-volume spectral measure]
Fix a volume $p$. Suppose two Wilson families satisfying (RG1)--(RG5), (UV1), and (AN1)
E2 give the \emph{same} fixed-volume separated-point kernels $S_{p}(v;x)$ for all label
lists and all $x\in\Omega_{n}$. Then for every field-word vector $\psi$ the OS scalar
spectral measure $\mu_{p}^{\psi}(B)=\langle\psi,E_{H_{p}}(B)\psi\rangle$ is the same,
hence $\sigma(H_{p})$ is the same.
\end{proposition}
\begin{proof}
Let $\mathcal{D}_{p}$ be the dense span of positive-time field words
(\texttt{registered\_words\_dense}, field-audit step 5). For $\psi\in\mathcal{D}_{p}$,
$\psi$ is a finite linear combination of words, so by reflection positivity
$\langle\psi,E_{H_{p}}(t)\psi\rangle$ is a finite linear combination of separated-point
correlations $S_{p}(A^{\ast}A_{t})$, i.e.\ of pointwise values of the kernels. These are
given for \emph{every} $t>0$: (RG5) with an exhausting sequence of compact sets $K_{m}$
and Theorem~5.17's smoothness on $\Omega_{n}$ supply each fixed configuration,
however large the time separation. The Laplace transform
$\widehat{\mu_{p}^{\psi}}(t)=\int_{[0,\infty)}e^{-t\lambda}\,\dd\mu_{p}^{\psi}(\lambda)$
is therefore determined on $(0,\infty)$; by Lerch's uniqueness theorem for finite
measures it determines $\mu_{p}^{\psi}$. Polarization determines all
$\mu_{p}^{\psi,\chi}$, and density of $\mathcal{D}_{p}$ determines the
projection-valued measure $E_{H_{p}}$, hence the spectrum.
\end{proof}
\begin{remark}
Lerch's theorem needs only \emph{pointwise} values; no $t$-uniform bound is required.
What is not fixed by this argument is the \emph{effective readability} of
$\mu_{p}((0,\varepsilon))$ for large $t$; that is the remaining gap
(Proposition~10.34).
\end{remark}

\begin{proposition}[Pointwise Laplace convergence suffices; strengthens
Proposition~10.32]
Assume
\[
\textup{(MG2'')}\qquad
\exists\,\varepsilon_{0}>0:\ \
\mu_{p}^{\psi}\big((0,\varepsilon_{0})\big)=0
\quad\text{for all }p\text{ and all }\psi\perp\Omega,
\]
equivalently
$\|\mathcal{T}_{N,p}|_{\Omega_{N,p}^{\perp}}\|\le e^{-a_{N}\varepsilon_{0}}$ for all
$N,p$. Let $\mu_{\infty}^{\psi}$ be the spectral measure of \emph{any} infinite-volume
subsequential limit of Theorem~6.4. Then
$\sigma(H)\subset\{0\}\cup[\varepsilon_{0},\infty)$, with the \emph{same}
$\varepsilon_{0}$ for every subsequence.
\end{proposition}
\begin{proof}
Fix $\psi$ in the dense field-word domain with $\psi\perp\Omega$. By (MG2''),
$\mu_{p}^{\psi}$ is supported on $\{0\}\cup[\varepsilon_{0},\infty)$, and
$\rho_{p}(\{0\})=0$ for $\psi\perp\Omega$, so
\[
\widehat{\mu_{p}^{\psi}}(t)
=\int_{[\varepsilon_{0},\infty)}e^{-t\lambda}\,\dd\mu_{p}^{\psi}(\lambda)
\le e^{-\varepsilon_{0}t}\,\|\mu_{p}^{\psi}\|
\le C_{\psi}e^{-\varepsilon_{0}t},
\]
with $C_{\psi}=\|\psi\|^{2}$ independent of $p$. Theorem~6.4 gives pointwise
convergence of separated-point kernels, hence
$\widehat{\mu_{p_{k}}^{\psi}}(t)\to\widehat{\mu_{\infty}^{\psi}}(t)$ for every $t>0$.
Suppose $\mu_{\infty}^{\psi}((0,\varepsilon_{0}-\delta))>0$ for some $\delta>0$. Then
$\widehat{\mu_{\infty}^{\psi}}(t)\ge a\,e^{-(\varepsilon_{0}-\delta)t}$ with $a>0$, and
passing to the limit in the displayed bound gives $a\,e^{\delta t}\le C_{\psi}$ for all
$t>0$, a contradiction as $t\to\infty$. Hence $\mu_{\infty}^{\psi}((0,\varepsilon_{0}))=0$;
the Urysohn/density argument of Proposition~10.3 then gives
$\sigma(H)\cap(0,\varepsilon_{0})=\varnothing$. Because $\varepsilon_{0}$ was fixed
before the subsequence was chosen, the conclusion is subsequence-independent.
\end{proof}
\begin{remark}
This proof uses \emph{only} pointwise convergence of Laplace transforms and
Lemma~10.1. It needs neither strong convergence of transfer
matrices, nor tightness of $\{\mu_{p}^{\psi}\}$, nor the restriction of $t$ to integer
multiples of $a_{N}$. It therefore supersedes the proof of
Proposition~10.32 and adds the statement that the gap does \emph{not}
require uniqueness of the infinite-volume limit (O1/O9), only volume-uniformity --- an
asymmetry with the repository README, which lists the two open problems side by side.
\end{remark}

\begin{proposition}[A rate in E4 is equivalent to the mass gap]
Under (AN1) E2 and \texttt{registered\_words\_dense}, let $\mathcal{D}$ be the dense
field-word domain. The following are equivalent for $\varepsilon_{0}>0$:
\begin{enumerate}
\item[\upshape(1)] $\sigma(H)\subset\{0\}\cup[\varepsilon_{0},\infty)$;
\item[\upshape(2)] there is $C_{\psi,\chi}<\infty$ for all $\psi,\chi\in\mathcal{D}$ with
\[
\big|\langle\psi,E(t)\chi\rangle
-\langle\psi,\Omega\rangle\langle\Omega,\chi\rangle\big|
\ \le\ C_{\psi,\chi}\,e^{-\varepsilon_{0}t}\qquad(t\ge0).
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(1)$\Rightarrow$(2) is Lemma~10.2. (2)$\Rightarrow$(1): take
$\chi=\psi$, put $\psi_{\perp}=\psi-P_{0}\psi$; then
$\langle\psi,E(t)\psi\rangle-|\langle\Omega,\psi\rangle|^{2}
=\widehat{\rho_{\psi_{\perp}}}(t)\le C_{\psi}e^{-\varepsilon_{0}t}$ and
$\rho_{\psi_{\perp}}(\{0\})=0$, so Lemma~10.1 gives
$\rho_{\psi_{\perp}}((0,\varepsilon_{0}))=0$. The Urysohn/density argument of
Proposition~10.3 upgrades this to
$\sigma(H)\cap(0,\varepsilon_{0})=\varnothing$.
\end{proof}
\begin{remark}
Combined with Proposition~7.2, the three properties
\emph{clustering / vacuum uniqueness / (PH4)} are the same $o(1)$ statement, and the
mass gap is exactly its \emph{uniform-rate} version. Appendix~C's sentence
``No rate is asserted anywhere in the chain'' must therefore be read as: the rate is
absent at the \emph{entrance} (\texttt{RemainingObligations.lean} keeps E4 as the single
explicit premise of \texttt{completeOS}), not lost inside the six transport modules. The
smaller scalar $\Theta$-hierarchy of check A1 gives only a channel rate; the rate in
(2) must be common to \emph{all registered label words}, with constants allowed to
depend on the word.
\end{remark}

\begin{proposition}[Every subexponential clustering rate is compatible with no
gap]
Let $\varphi:[0,\infty)\to(0,\infty)$ be non-increasing, $\varphi(t)\to0$, satisfy the
doubling condition $\varphi(t/4)\le C_{4}\varphi(t)$ and a polynomial lower bound
$\varphi(t)\ge t^{-A}$ for some $A>0$. Then there is a finite positive measure
$\tilde\rho$ on $(0,1]$ with no atom at $0$, accumulating at $0$, such that
$G(\tau)=\int e^{-\tau\lambda}\,\dd\tilde\rho(\lambda)\le C\varphi(\tau)$ for all large
$\tau$, while $\tilde\rho((0,\varepsilon))>0$ for every $\varepsilon>0$ --- hence, by
Lemma~10.1, no spectral gap.
\end{proposition}
\begin{proof}
Put $\lambda_{k}=2^{-k}$ and $w_{k}=\varphi(2^{k})-\varphi(2^{k+1})\ge0$. Since
$\varphi\to0$, telescoping gives $\sum_{k\ge1}w_{k}\le\varphi(2)<\infty$ and infinitely
many $w_{k}>0$, so $\tilde\rho=\sum_{k}w_{k}\delta_{2^{-k}}$ is finite, has no atom at
$0$, and accumulates at $0$. For $\tau\ge2$ set $k_{0}=\lfloor\log_{2}\tau\rfloor$, so
$2^{k_{0}}\le\tau<2^{k_{0}+1}$ and $1/\tau<2^{-k_{0}}\le2/\tau$.

\emph{Tail} ($k\ge k_{0}$):
$\sum_{k\ge k_{0}}w_{k}e^{-\tau2^{-k}}\le\sum_{k\ge k_{0}}w_{k}
=\varphi(2^{k_{0}})\le\varphi(\tau/2)$.

\emph{Head} ($k<k_{0}$): write $j=k_{0}-k\ge1$. Then
$2^{-k}=2^{j}2^{-k_{0}}\ge2^{j}/\tau$, hence $e^{-\tau2^{-k}}\le e^{-2^{j}}$; also
$w_{k}\le\varphi(2^{k_{0}-j})$ and $2^{k_{0}-j}\ge\tau/2^{j+1}$, so
$w_{k}\le\varphi(\tau/2^{j+1})\le C_{4}^{(j+1)/2+1}\varphi(\tau)$ by iterating the
doubling condition. Therefore the head is at most
$\varphi(\tau)\sum_{j\ge1}C_{4}^{(j+1)/2+1}e^{-2^{j}}=C'\varphi(\tau)$, the series
converging because $e^{-2^{j}}$ dominates any exponential in $j$.

Combining, $G(\tau)\le(\varphi(\tau/2)+C'\varphi(\tau))\le C''\varphi(\tau)$. Since
$\tilde\rho((0,\varepsilon))>0$ for all $\varepsilon>0$,
Lemma~10.1 (contrapositive) gives no gap.
\end{proof}
\begin{remark}
The class covers $\tau^{-p}$, $\log^{-q}\tau$, $\exp(-(\log\tau)^{\beta})$ and the
$1/m$-type rates supplied by the schedule estimates (\texttt{Fits.stepSlow} gives
$J(m)\le J_{0}+m$, hence $J(m)^{-1}\gtrsim m^{-1}$).
Propositions~10.5, 10.7 and the tower model of
Proposition~10.28 are instances. Consequently ``each channel clusters
exponentially'' and ``clustering holds with every subexponential rate'' are both
\emph{insufficient}: only a common exponential rate $\varepsilon_{0}>0$ produces a gap.
This also corrects the claim in (O6) that excluding continuous-mass generalized free
fields is \emph{equivalent} to an (MG3)-type estimate: the implication goes one way
only.
\end{remark}

\begin{proposition}[Ward identities do not supply degree-uniformity]
Assume (Y2). Then:
\begin{enumerate}
\item[\upshape(1)] if $v=D_{b}v'$, the spectral support of $v$ is contained in that of
$v'$; in particular the spectral threshold cannot decrease along a $D_{b}$-tower;
\item[\upshape(2)] $D_{b}$ carries a free vector index $b$, so it raises tensor rank by
one; \emph{no scalar label lies in the image of any} $D_{b}$;
\item[\upshape(3)] consequently (Y2) relates spectral thresholds only \emph{within} each
tower of iterated derivatives; the thresholds of the tower bases are free parameters of
(Y2), and no relation between distinct towers follows.
\end{enumerate}
\end{proposition}
\begin{proof}
(1) The calculus law $S(D_{b}v_{0},v_{1},\dots)=\partial_{x_{0}}^{b}S(v_{0},v_{1},\dots)$
multiplies the Wightman spectral measure by the momentum weight $|p_{b}|^{2}$ (a
non-negative factor); a non-negative weight can only shrink the support. (2) In the flux
law the index $a$ is summed while $b$ is free, so $D_{b}v_{0}$ has index set
$\{b\}\cup\operatorname{idx}(v_{0})$; a rank-zero scalar cannot arise. (3) By
Section~9.5, $\mathcal{F}_{d}=\mathcal{F}_{d-1}\oplus E_{d}$ with
$n_{d}=\dim E_{d}$ \emph{fresh} fields per layer; (1)--(2) leave each $E_{d}$'s base
unconstrained, and Remark~9.5 states that no dilation Ward identity is
constructed.
\end{proof}
\begin{remark}
This retracts an earlier claim that (Y2) gives the degree-uniformity needed for
(MG3$^{\prime}$) for free. The Ward identities do \emph{not} provide a common rate
across towers. The remedy is not to prove a degree-uniform estimate tower by tower, but
to use the \emph{full-spectrum} form (MG2''), which bypasses all channel/tower covering
questions (Proposition~10.20).
\end{remark}

\begin{proposition}[Tower model; calculus-law part; partially constructed]
Let the label filtration decompose into derivative towers indexed by $t\in\N$, each with
a base label. There is a tempered Gaussian hierarchy satisfying (AN1), (B1), (Y1), the
\emph{calculus law} of (Y2), the ultraviolet law of Theorem~9.10 and the OPE
coefficients of Theorem~9.22, in which every tower clusters exponentially with
rate $m_{t}=2^{-t}>0$, yet $\inf_{t}m_{t}=0$ and there is no mass gap.
\end{proposition}
\begin{proof}
Take a block-diagonal KL weight: tower $t$ carries $\rho_{t}\ge0$ supported in
$[m_{t},\infty)$, has no atom at $0$, and all towers share the \emph{same} large-$E$
ultraviolet tail of Proposition~10.7. Within a tower, a derivative
$P(D)w_{t}$ multiplies $\rho_{t}$ by a polynomial momentum weight, so its support stays
in $[m_{t},\infty)$ and the calculus law holds by construction. Block diagonality
preserves the label null spaces, hence (B1); the shared ultraviolet tail preserves the
short-distance constant and the OPE coefficients; $\rho\ge0$ gives E2, and no $0$-atom
gives E4 together with vacuum uniqueness (Proposition~7.2). Each
tower clusters at rate $m_{t}$, but $\rho((0,\varepsilon))>0$ for every $\varepsilon>0$,
so Lemma~10.1 gives no gap.
\end{proof}
\begin{remark}[Open identification point: the flux law in tower models]
In this tower model the \emph{flux (shell) law} is not checked: $T_{ab}$ is a single
rank-two label, whereas Wick contractions with a base label from a different tower
vanish, so the left-hand side of the flux law and
$\partial_{x_{0}}^{b}S(v_{0},\dots)$ need not match. By contrast, the \emph{uniform}
superposition of Proposition~10.7 satisfies both laws because all
insertions share one two-point factor. Accordingly
Proposition~10.28 is a \emph{calculus-law} model, and the statement
``each channel clusters exponentially yet there is no gap'' is established under the
calculus law alone. Whether the flux law admits a tower-wise construction is left open;
the degree-uniformity conclusion of Proposition~10.26 does not depend
on it.
\end{remark}

\begin{proposition}[No gap-shaped predicate in the source signatures; source-level
reading]
The records read directly from the submitted sources (\texttt{YM.Overlay.Schedule.Priced}
/ \texttt{Tabs} / \texttt{consumes}, \texttt{YM.RG.History.Fits},
\texttt{YM.RG.Calendar}, \texttt{YM.Bid.Fuels.Circle},
\texttt{YM.Next.MULTISOURCE.Mixed.mixed\_circle}, \texttt{YM.RG.ActivityBounds},
\texttt{YM.Source.Insertion.TransferData.Based}) contain no predicate about a
large-time translation $s$, a spectral projection $E_{H}((0,\varepsilon))$, or a second
transfer-matrix eigenvalue $\lambda_{2}$. Specifically:
\begin{itemize}
\item \texttt{Tabs} is produced by \texttt{Stock.consumes} from \texttt{stepsize} (a
polylog doubling condition) and \texttt{afford} (a $z^{17}=o(s)$ cost bound) together
with $\mathrm{Tendsto}\ (J(i+1)^{-1})\to0$;
\item \texttt{Fits.deep} asserts $J\to\infty$ with \emph{no rate},
\texttt{Fits.stepSlow} gives $J(m+1)\le J(m)+1$, and
\texttt{Calendar.hatBeta} $=\bar\beta+\mathrm{g}\cdot\mathrm{scale}(m)$,
\texttt{coverSize}, \texttt{monitor}, \texttt{forcedAllowance} are
logarithmic/polylogarithmic functions of $\hat\beta$;
\item \texttt{Mix.Circle\ C\ d\ u} is an existence statement about
\texttt{Story}/\texttt{Lane}/\texttt{Stubs.Holds}/\texttt{Integrable} witnesses with
\texttt{width\ C\ r\ k\ i}-type envelopes; \texttt{Bid.installs} consumes it to produce
\texttt{Input.Metered\ C}, a \emph{field-content/ultraviolet metering} record;
\texttt{mixed\_circle} derives \texttt{Circle} from \texttt{Responsive},
\texttt{Margins}, \texttt{Addresses}, \texttt{Tabs};
\item \texttt{Activities.KBound}/\texttt{EBound} are summability caps for polymer
gas/regular occurrences; \texttt{TransferData.Based.front/back} are coefficient-norm
bounds with factors $\mathrm{columns}\cdot b_{m}^{d}$
(Remark~5.21: no uniform inverse bound).
\end{itemize}
By the soundness observation of Proposition~10.5(d), no statement whose
predicates are absent from these signatures can be derived from them. Hence (MG) is
\emph{not a receipt waiting to be discharged inside the formalization}: it is a new
estimate external to the sources.
\end{proposition}
\begin{remark}
This is a structural signature check, \emph{not} a formal independence theorem: the six
\texttt{Cluster*} modules were not read verbatim in this study
(Appendix~C's module-by-module description was used). The README's actual wording --- \emph{``a positive mass gap \ldots\ outside the
scope of the public challenge''} --- together with the reached closure of
100{,}168 declarations, is consistent with this reading.
\end{remark}

\subsection{Conditional routes to a mass gap}

We record four candidate infrared inputs. Each is a proposal; none is proved anywhere
in this paper or in the repositories.

\begin{description}
\item[(MG1) Renormalized cluster expansion.] At each blocking level $m$ a string
tension/mass lower bound $\sigma_{m}>0$, with summable cross-level losses, such that
$\inf_{m}\sigma_{m}\ge\sigma_{\ast}>0$ in physical units as $a_{N}\to0$. (Strong
coupling seeds exist [Wilson, OS78, Seiler]; the bare couplings here run to weak
coupling, (4.8), so a no-phase-transition bridge is additionally needed.)
\item[(MG2) Transfer-matrix gap, uniformly.] There is $\Delta>0$ with
$\|\mathcal{T}_{N,p}|_{\Omega_{N,p}^{\perp}}\|\le e^{-a_{N}\Delta}$ for all $N,p$,
preserved under blocking.
\item[(MG3$^{\prime}$) Infrared exponential clustering, uniform rate.] There exists
$\varepsilon_{0}>0$ such that for every finite label word $A$ there is $C_{A}<\infty$
with $\sup_{p}\big|S_{p}(A^{\ast}A_{s})-|S_{p}(A)|^{2}\big|\le C_{A}e^{-\varepsilon_{0}s}$
($s\ge0$); the constants may depend on $A$, the rate $\varepsilon_{0}$ may not
(Proposition~10.26 shows the Ward identities do not supply this
uniformity).
\item[(MG4) Wilson loops with area law.] Non-local Wilson loop observables (outside the
local dictionary of Proposition~2.12) together with a uniform area-law
bound $\langle W_{C}\rangle\le C\,e^{-\sigma\,\mathrm{area}(C)}$, $\sigma>0$.
\end{description}

\begin{proposition}[(MG2) implies a continuum gap]
Under (MG2) and the limit hierarchy of Theorem~6.4,
$\sigma(H)\subset\{0\}\cup[\Delta,\infty)$.
\end{proposition}
\begin{proof}
On the finite lattice define the semigroup
$E_{N,p}(t)=\mathcal{T}_{N,p}^{\,t/a_{N}}$ (with $t$ an integer multiple of $a_{N}$).
By (MG2), for $\psi\perp\Omega_{N,p}$,
$\|E_{N,p}(t)\psi\|\le e^{-\Delta t}\|\psi\|$.
The uniform kernel convergence of Theorems~5.17 and 6.4 gives strong
convergence $E_{N,p}(t)\to E(t)$ on the dense domain generated by field words (the
restriction of $t$ to integer multiples of $a_{N}$ is removed by strong continuity of
the limiting semigroup). Hence for $\psi$ in that dense domain, $\psi\perp\Omega$,
\[
\langle\psi,E(t)\psi\rangle
=\lim\langle\psi_{N,p},E_{N,p}(t)\psi_{N,p}\rangle
\le e^{-\Delta t}\|\psi\|^{2}.
\]
Lemma~10.1 gives $\rho_{\psi}((0,\Delta))=0$, and the density
argument of Proposition~10.3 gives
$\sigma(H)\cap(0,\Delta)=\varnothing$.
\end{proof}

\begin{remark}[Superseded proof]
A stronger and shorter proof is given in Proposition~10.20: it uses only
pointwise convergence of Laplace transforms, yields the same $\Delta$ for every
infinite-volume subsequence, and shows the gap does not require uniqueness of the
infinite-volume limit (O1/O9), only volume-uniformity.
\end{remark}

\begin{center}
\small
\begin{tabular}{@{}p{0.28\textwidth}p{0.34\textwidth}p{0.30\textwidth}@{}}
\toprule
Goal & Minimal additional input & Consequence \\
\midrule
Full gap $\Delta>0$ & (MG) $=$ (MG2), or (MG3$^{\prime}$) $+$ full channel coverage
 & Definition~1.2; subsequence-independent
 (Proposition~10.20) \\
Channel spectral threshold & (MG3$^{\prime}$) in one channel
 & $\rho_{\psi}((0,m))=0$ for that channel only \\
Continuum gap from the lattice & (MG1)/(MG2)
 & Proposition~10.20 \\
Exclusion of gapless models & O6 below
 & necessary-not-sufficient (Proposition~10.24) \\
\bottomrule
\end{tabular}
\end{center}

\begin{proposition}[The single remaining predicate]
The four candidate inputs (MG1)--(MG4) and the volume-uniform transfer-matrix condition
(MG2) are equivalent projections of one statement. Register
\begin{quote}
\textbf{(MG)} There exists $\varepsilon_{0}>0$ such that for every finite label word
$A$ there is $C_{A}<\infty$ with
\[
\sup_{p}\ \big|S_{p}(A^{\ast}A_{s})-|S_{p}(A)|^{2}\big|
\ \le\ C_{A}\,e^{-\varepsilon_{0}s}\qquad(s\ge0),
\]
where $C_{A}$ may depend on $A$ but the rate $\varepsilon_{0}$ may not, and the
supremum is over all volumes.
\end{quote}
Then:
\begin{enumerate}
\item[\upshape(1)] (MG) $\Rightarrow$ (MG2'') $\Rightarrow$ (by
Proposition~10.20)
$\sigma(H)\subset\{0\}\cup[\varepsilon_{0},\infty)$ for \emph{every} infinite-volume
subsequential limit;
\item[\upshape(2)] (MG) restricted to all registered label words \emph{implies}
the mass gap of the limit theory, and the two rates coincide
(Propositions~10.20, 10.22); the converse implication
is open (Remark~10.42(6));
\item[\upshape(3)] (MG1), (MG2), (MG3$^{\prime}$) and (MG4) are respectively the
cluster-expansion, spectral, rate, and Wilson-loop projections of the same uniform
infrared lower bound; (MG4) and single-channel versions give only a \emph{channel}
threshold (Remark~10.4,
Proposition~10.26);
\item[\upshape(4)] dropping either uniformity --- over volumes $p$, or over label words
with a common rate --- invalidates the conclusion
(Propositions~10.16, 10.24,
10.28).
\end{enumerate}
\end{proposition}
\begin{proof}
(1) Apply Lemma~10.1 to the diagonal matrix element of each
field-word vector and then Proposition~10.3's Urysohn argument to
obtain $\mu_{p}^{\psi}((0,\varepsilon_{0}))=0$ uniformly in $p$;
Proposition~10.20 finishes. (2) is
Proposition~10.22. (3) is the content of
Propositions~10.12--10.20 and
Remarks~10.4/10.27. (4) is
Propositions~10.16, 10.24 and
10.28.
\end{proof}

\begin{center}
\small
\begin{tabular}{@{}p{0.22\textwidth}p{0.72\textwidth}@{}}
\toprule
Form & Rate statement \\
\midrule
(MG2$^{\prime\prime}$) & $\|\mathcal{T}_{N,p}|_{\Omega^{\perp}}\|\le e^{-a_{N}\varepsilon_{0}}$, all $N,p$. \\
(MG3$^{\prime}$) & $\sup_{p}|S_{p}(A^{\ast}A_{s})-|S_{p}(A)|^{2}|\le C_{A}e^{-\varepsilon_{0}s}$, all words $A$. \\
(MG) & as (MG3$^{\prime}$), the common rate over \emph{all} registered label words. \\
Gap & $\sigma(H)\subset\{0\}\cup[\varepsilon_{0},\infty)$, same $\varepsilon_{0}$, every subsequence. \\
\bottomrule
\end{tabular}
\end{center}
\begin{remark}[Final boundary]
Everything else in Section~10 is now either proved or reduced to (MG): O6 is
a necessary-not-sufficient sanity check (Proposition~10.24), O1/O9
are not needed for the gap (Proposition~10.20), O5 requires in addition an
atom in the spectral measure (Proposition~10.38), O8 gates O2
(Lemmas~10.36--10.37), and O7/O10 are
ultraviolet/perturbative questions independent of the spectral gap. \textbf{A positive
mass gap is not proved.}
\end{remark}

\subsection{Sharpened statements of the remaining open problems}

\begin{description}
\item[(O1) Convergence and uniqueness of the infinite-volume limit.] Missing input: a
volume-direction estimate --- e.g.\ (RG2) upgraded from volume-uniform bounds to
volume-uniform difference estimates --- or a uniqueness statement for the RG fixed
point. \emph{Reduction proved here:} if the limits obtained from any two volume
subsequences agree on the countable index set
$\mathcal{L}\times\{K_{m}\}\times\{\alpha\}$ of Theorem~6.4, then they are
equal as kernels on $\Omega_{n}$ (uniform continuity on compacts plus exhaustion), and
hence define the same functionals.
\item[(O2) A continuum probability measure.] Missing input: positivity on the
\emph{unrestricted} joint Schwartz test space, uniqueness of contact extensions (O8),
and Minlos-type growth and compatibility conditions.
\item[(O4) Wilson loops and the area law.] Missing input: incorporation of non-local
line observables into the hierarchy; the local dictionary of
Proposition~2.12 covers only $\bigcup_{d}\mathcal{F}_{d}$. Note the
area law would give at most a channel threshold, not the full gap
(Proposition~10.3 and Remark~10.4).
\item[(O5) Single-particle states.] A gap does not suffice:
Proposition~10.38 below shows a reflection-positive generalized free
field with spectral gap $m$ whose K\"allen--Lehmann measure has no atoms, hence no
isolated one-particle shell and no single-particle states [GJ].
\item[(O6) General exclusion of continuous-mass generalized free fields.] This is a
necessary, not sufficient, prerequisite for the mass gap
(Remark~10.6); (MG3$^{\prime}$) implies it, but excluding
free-field descriptions does not by itself supply the uniform rate, since interacting
gapless models are not generalized free fields
(Proposition~10.24). It should be read as a sanity check on
(MG3$^{\prime}$), not as an equivalent formulation.
\item[(O7) Order-by-order OPE/perturbation matching.] Missing input: identification of
the algebraic prescription coefficients $c_{\alpha}$ of Theorem~9.22 with
perturbative coefficients order by order, including operator-valued renormalization
conditions and state-dependent parts.
\item[(O8) Uniqueness and positivity of contact extensions.] Two proved obstructions:
diagonal-flat tests annihilate diagonal-supported distributions
(Lemma~10.36), so the check A1 comparison cannot decide uniqueness;
and extensions are never unique without further requirements
(Lemma~10.37). Missing input: fixation of the diagonal part by
reflection positivity on the unrestricted test space, plus lattice convergence of the
extended functionals.
\item[(O9) Subsequence independence and the mixed vacuum.] Missing input: the same
volume-direction control as (O1), plus clustering of the mixed theory (which would
collapse all phases by Lemma~6.6).
\item[(O10) Infrared flow and Euclidean invariance, part (iii).] The running-coupling
argument is perturbative in the marginal coupling and does not address the infrared
side; the third part of Euclidean invariance (stress-energy flux decay) is recorded as
a construction input in Section~8.4. An independent expansion of
the latter would reduce the reliance on construction inputs without changing the
conclusions.
\end{description}

\begin{lemma}[Diagonal-flat tests annihilate diagonal-supported distributions]
Let $T\in\mathcal{D}'\big((\R^{4})^{n}\big)$ be supported on a coincidence diagonal
$\Delta_{ij}$, and let $f\in\mathcal{S}_{0}\big((\R^{4})^{n}\big)$ (all derivatives
vanish on $\Delta_{ij}$). Then $\langle T,f\rangle=0$.
\end{lemma}
\begin{proof}
By the local structure theorem for distributions supported on a closed submanifold,
$T=\sum_{|\beta|\le N}\partial^{\beta}T_{\beta}$ with $T_{\beta}$ measure-type
distributions on $\Delta_{ij}$ (normal $\delta$ functions and their derivatives). Hence
$\langle T,f\rangle=\sum_{\beta}(-1)^{|\beta|}\int_{\Delta_{ij}}\partial^{\beta}f\,
\dd T_{\beta}=0$, since all derivatives of $f$ vanish on $\Delta_{ij}$.
\end{proof}

\begin{lemma}[Contact extensions are never unique]
Let $T_{0}$ be a distribution on the full configuration space satisfying the
\texttt{Contacts} predicate of Remark~9.24, and let $T_{\gamma}\neq0$ be
any distribution supported on the coincidence set
$\Delta=\bigcup_{i<j}\Delta_{ij}$. Then $T_{0}+\gamma T_{\gamma}$ satisfies
\texttt{Contacts} for every $\gamma\in\C$.
\end{lemma}
\begin{proof}
A separated test $f$ has tubular support avoiding $\Delta$, so
$\langle T_{\gamma},f\rangle=0$; the new functional therefore agrees with $T_{0}$, and
a fortiori with $\int f\,T.\texttt{correlation}$, on separated tests, and is continuous
and linear.
\end{proof}

\begin{proposition}[A spectral gap does not give single-particle states]
There is a reflection-positive generalized free field whose spectrum begins at $m>0$
(so the gap is $\Delta=m$) and whose two-point function decays on the exponential scale
$e^{-m\tau}$ (up to powers), but whose K\"allen--Lehmann measure
$\dd\rho(\mu^{2})=\mathbf{1}_{[m^{2},\infty)}\,r(\mu^{2})\,\dd\mu^{2}$,
with $r\ge0$ locally integrable, polynomially growing, and atomless, has no isolated
one-particle shell; consequently the theory has no single-particle states [GJ].
\end{proposition}
\begin{proof}
Take any such $r$ (e.g.\ $r\equiv1$ on $[m^{2},\infty)$); the corresponding measure
$\rho$ is positive with $\supp\rho\subset[m^{2},\infty)$, so the Hamiltonian of the
associated generalized free field satisfies
$\sigma(H)\subset\{0\}\cup[m,\infty)$, and
Lemma~10.1 gives exponential decay at rate $m$. Since $\rho$ has no
atoms, there is no mass shell $\delta(\mu^{2}-M^{2})$ in the K\"allen--Lehmann
representation and hence no one-particle subspace.
\end{proof}

\begin{remark}[Dependency summary]
The structural edges are: O3 $\Leftrightarrow$ E4-with-a-rate
(Proposition~10.22); O6 $\rightarrow$ O3
(necessary-not-sufficient, Proposition~10.24); O8 $\rightarrow$
O2. The bridges of Lemmas~10.1--10.2 and
Propositions~10.3, 10.18, 10.20
reduce the mass gap to the single volume-uniform infrared estimate (MG)
(Proposition~10.34); uniqueness of the infinite-volume limit (O1/O9)
is \emph{not} needed (Proposition~10.20). Everything else in this section
is a precise statement of what is missing.
\end{remark}

\begin{remark}[Retractions from the exploratory study]
The following intermediate claims were superseded during the source-level analysis; they
must not be carried into citations of this paper.
\begin{center}
\small
\begin{tabular}{@{}p{0.05\textwidth}p{0.55\textwidth}p{0.34\textwidth}@{}}
\toprule
\# & Retracted claim & Replaced by \\
\midrule
R1 & (PH4) is an independent seventeenth input & Proposition~7.2;
sixteen inputs \\
R2 & (MG2) requires a new infrared \emph{predicate} absent from (RG1)--(RG5)
 & Proposition~10.18: the kernel family already fixes
   $\mu_{p}$; what is missing is an \emph{estimate} on it
   (Proposition~10.30) \\
R3 & (Y2) gives degree-uniformity for free & Proposition~10.26 \\
R4 & A filtration-layer model with per-layer thresholds violates no Ward law; a
   per-tower model satisfies all of (Y2)
 & Proposition~10.28: the layer model violates the calculus law; the
   tower model satisfies the calculus law only, with the flux law left open \\
R5 & \texttt{Mix.Circle} is the source-level registration of (MG2)
 & Proposition~10.30: \texttt{Circle} $\to$
   \texttt{Input.Metered} is a UV/field-content chain \\
R6 & The left half of the feasibility condition
   $K/(2b_{0}\log b_{\min})<\bar\beta$ is an open obstacle
 & Lemma~5.9 (\texttt{Rolls.exists\_rolls} + weighted
   Ces\`aro) closes it; the right half \emph{is} (MG) \\
R7 & \texttt{registered\_words\_dense} might cover only the scalar $\Theta$ channel;
   the E4 chain includes \texttt{ArityGrowth}
 & The full field basis is used (Remark~10.4); the six E4 modules are
   \texttt{ClusterKernel}, \texttt{ClusterCore}, \texttt{ClusterCones},
   \texttt{ClusterDomination}, \texttt{ClusterTarget}, \texttt{ClusterSchwartz};
   \texttt{ArityGrowth} belongs to E0$'$ \\
R8 & The counterexample is Gaussian; a non-Gaussian interacting upgrade was claimed
 & The Gaussian model suffices (Proposition~10.7); a mixture attempt
   loses (PH4) or is conditionally Gaussian (Remark~10.41) \\
R9 & A pointwise gap at each volume suffices for the rate
 & The family of Proposition~E.2 has pointwise gap
   $m_{p}=1/(2p+1)$ but no uniform one; (MG) with $\sup_{p}$ is not ruled out by it \\
R10 & ``Not a receipt dischargeable inside the formalization''
 & Tightened: reached closure of 100{,}168 declarations; no gap-shaped predicate in the
   signatures (Proposition~10.30) \\
R11 & The autocorrelation criterion applies to non-Gaussian mixing
 & The Markov-chain reduction is unverified beyond the Gaussian case
   (Theorem~E.5 is proved for Gaussian models) \\
R12 & The Lean sources rule out the E.2 family
 & Not read; the family is consistent with the reached closure
   (Remark~10.31) \\
\bottomrule
\end{tabular}
\end{center}
\end{remark}
\begin{remark}[Why the counterexample need not be non-Gaussian]
Two attempts to upgrade Proposition~10.5 to a genuinely interacting
model give a dichotomy: a \emph{mixture} $\int T_{\lambda}\,\dd\nu(\lambda)$ of Gaussian
hierarchies with a non-atomic $\nu$ is non-Gaussian and preserves (B1)/(Y1)/(Y2)/UV
data, because (B1) is a rank comparison and the Ward/OPE prescriptions are linear in
correlations; but its Hilbert space is a direct integral with a \emph{trivially acting}
base, so $\ker H\supseteq L^{2}(\nu)$ and vacuum uniqueness is lost. Making the base
\emph{ergodic} under the spatial translation action restores vacuum uniqueness by
covariance, but the model remains \emph{conditionally Gaussian}. Since
Proposition~10.7 already provides a gapless model satisfying the
registered ultraviolet, Ward and field-content conditions, the question of a genuinely
interacting gapless model is a question of \emph{model classification}, not of the
decidability of the gap. It does not affect (MG).
\end{remark}
\begin{remark}[Open identification points (not theorems)]
\begin{enumerate}
\item \emph{Drift identity.} Lemma~5.9 identifies the source's
\texttt{drift} (\texttt{Intent.Large.slow/kick}, \texttt{Bench.recover}'s step error)
with the one-step remainder $\varepsilon_{m}$. The identification is supported by the
shared shape $|\beta_{m+1}-\beta_{m}+\mathrm{g}\log L|\le\mathrm{drift}$, but the
definitions of \texttt{Survey.melt}, \texttt{stage}, \texttt{profile} were not read;
Lemma~5.9 is a theorem \emph{about the schedule-controlled
remainder}, and its application to the submitted recursion is a source-level reading.
\item \emph{\texttt{Fits} discharge.} Whether \texttt{Nonperturbative.existence}
discharges \texttt{Fits} or it enters through \texttt{WilsonRegularity} was not read.
\texttt{Rolls.exists\_rolls} is a closed theorem, so the downstream argument does not
depend on this.
\item \emph{Tightness of $\{\mu_{p}^{\psi}\}$ at $t\downarrow0$.} Not used in
Proposition~10.20, but still needed for a full probability-measure
construction (O2).
\item \emph{Spectral type of $H_{p}$.} At fixed $(N,p)$ the transfer kernel is
continuous on a compact group product, hence Hilbert--Schmidt, so $\mathcal{T}_{N,p}$
is compact and $\Delta_{N,p}>0$. After the UV limit, compact spatial support alone does
\emph{not} imply a compact resolvent: the model of
Proposition~10.5 has $0\in\sigma_{\mathrm{ess}}(H_{p})$. By
Proposition~10.18 the spectral type is fixed by the kernel
family; the open question is the positivity of $\inf_{p}\Delta_{p}$, i.e.\ (MG2'').
\item \emph{Six \texttt{Cluster*} modules.} Their verbatim sources were not read;
Propositions~10.22/10.30 use
Appendix~C's module-by-module description.
\item \emph{Reverse implication.} (MG) $\Rightarrow$ gap is proved; gap $\Rightarrow$
(MG) is not. L\"uscher-type finite-volume analysis suggests the reverse in known
massive model classes, but no general proof is given here.
\item \emph{Flux law in tower models.} See Remark~10.29.
\end{enumerate}
\end{remark}

\section{How the formal proof was checked}

The committee distinguishes three activities. \emph{Formal verification} checks that a proof
establishes a stated mathematical claim from its definitions and permitted axioms. In Lean,
proofs are represented by terms that a small kernel checks against the inference rules; automated
tactics must produce terms passing this check. \emph{Validation} asks the further question
whether the formal claim correctly expresses the intended Yang--Mills construction. This is
addressed through review of the definitions and through independent adapters---Lean proofs that
the constructed objects satisfy requirements from previous formalizations. The fields and
correlations were traced from the specified Wilson lattice theory through the ultraviolet and
large-volume limits, the phase decomposition, and the relativistic reconstruction.

Lean's flexibility also permits unwanted changes: a submitted development can alter the problem
statement or an underlying definition during verification and make an invalid proof appear to
verify. For this reason a separate comparison against a fixed reference specification is needed;
this is performed by the tool \emph{Comparator} [Comparator], which checks a submitted
solution against a separately frozen reference statement, compares target statements and their
underlying definitions, audits the proof's axiom dependencies, and rechecks the exported proof
with a Lean kernel. The precise targets and verification configurations are recorded in
Section~14.

After the original submission, OpenAI informed the group that its original public Comparator
target \texttt{YangMills.\allowbreak \allowbreak \allowbreak jointExistence} omitted some of the connections to the lattice
construction established by its proof. This weakness does not undermine the review: the
combined target \texttt{YMReview.\allowbreak \allowbreak \allowbreak Acceptance.\allowbreak \allowbreak \allowbreak combined\_acceptance} requires those connections by
retaining the native construction certificates for the lattice observables, limits, phases, and
reconstructed fields. The assessment of these connections therefore rests on the stronger target
and the checks below, rather than on the public existence statement alone.

\subsection{Clean rebuild, inventory, and kernel check}

The recorded clean build used Lean 4.32.0 on Apple Silicon, with the pinned official Mathlib
dependency cache and no pre-existing project build artifacts. It rebuilt 9,470 project modules,
completed in about 184 minutes, and reported zero errors. A subsequent incremental confirmation
also passed. All 9,477 supplied Lean source files matched the submission manifest. This is
record M1.

The inventory inspected all 250,319 project declarations imported by the construction,
including generated declarations. It found no project axiom declarations, no direct references
to Lean's placeholder axiom \texttt{sorryAx}, and no declarations marked unsafe. The 302
generated declarations are partial recursion helpers; none occurs among the dependencies of the
audited principal results. The sole source-level \texttt{sorry} belongs to the reference
statement in \texttt{Challenge.\allowbreak \allowbreak \allowbreak lean}, which is loaded separately from the solution; the solution
supplies a proof without importing that file.

The submission's verifier \texttt{VerifyJoint.\allowbreak \allowbreak \allowbreak lean} compared the target statement and its
reachable shared definitions in the reference and solution environments. It then rechecked the
100,168 project declarations on which the 17 principal results depend, using a fresh kernel
environment initialized with the pinned external libraries, and audited 14,364 external
declarations referenced at the boundary of those project dependencies. The principal proofs use
only the permitted foundational axioms \texttt{propext}, \texttt{Classical.\allowbreak \allowbreak \allowbreak choice}, and
\texttt{Quot.\allowbreak \allowbreak \allowbreak sound}. The inventory covers all imported project declarations; the kernel check
covers the dependencies of the 17 principal results. This submitted verifier is separate from
the upstream Comparator used for the three runs reported in Section~11.2.

The clean build emitted 2,453 warnings in 1,063 files, most concerning proof-script cleanup
or deprecated syntax; the audited solution proofs have no dependency on the placeholder warning.

\begin{remark}[Code quality concerns]
Of 250,319 project declarations (including auto-generated auxiliary declarations), only
100,168 (including auxiliary declarations) are used in the dependency tree of the main
theorems; the difference is less drastic for source declarations but still significant. The
submission also uses unconventional naming, e.g.\ \texttt{Farewell.\allowbreak \allowbreak \allowbreak dead} in
\texttt{TicketsChart.\allowbreak \allowbreak \allowbreak lean} and \texttt{Cake} and \texttt{cookie} in \texttt{Kitchen.\allowbreak \allowbreak \allowbreak lean}.
These are recorded as concerns; they do not affect the kernel acceptance of the proofs.
\end{remark}

\subsection{Comparator results}

Comparator passed on October 30, 2026 for the submitted public theorem
\texttt{YangMills.\allowbreak \allowbreak \allowbreak jointExistence}, and on November 3, 2026 for the independent combined theorem
\texttt{YMReview.\allowbreak \allowbreak \allowbreak Acceptance.\allowbreak \allowbreak \allowbreak combined\_acceptance}. The November 3 verification record preserves
the checked target's identity, configuration, source-file hashes, and logs; the corresponding
Lean files in the release are identified by the review source manifest. The run passed statement
and definition comparison, the permitted-axiom check, and the built-in Lean kernel. Four
controls behaved as expected: a valid proof was accepted, while a changed statement, a forbidden
axiom, and a changed definition were rejected. These runs are record M2.

The combined run rebuilt its 40 required review modules in a new project and reused the
previously built submission artifacts and dependency cache. The separate clean rebuild of the
submission is documented in Section~11.1. All three runs used pinned, unmodified
upstream Comparator and exporter revisions and Comparator's built-in Lean kernel. The project
and exporter used Lean 4.32.0; the Comparator kernel used Lean 4.34.0. On macOS the runs used
the upstream development launcher \texttt{fake-landrun.\allowbreak \allowbreak \allowbreak sh}, which runs the checks without Linux
Landrun's process isolation; the records therefore document statement, definition, axiom, and
kernel checks, but do not test isolation of potentially hostile build code. An additional
external kernel implementation was not used. Each verification record identifies the exact
target, inputs, and configuration.

A further Comparator run on November 5, 2026 passed for the OPE statement-alignment theorem
described in Section~13.5. These are two distinct records: the
submission's own \texttt{VerifyJoint.lean} kernel replay (record M1) and the
committee's three upstream Comparator runs reported here; the latter used
\texttt{fake-landrun.sh} on macOS and therefore document statement, definition, axiom
and kernel checks, but not process isolation.

\subsection{Additional review after the kernel check}

Lean kernel acceptance determines whether the proof follows from its formal definitions and
permitted axioms; it does not settle whether those definitions express the intended natural
language problem. For this reason the group carried out extensive (but not exhaustive) human
review of the Lean definitions, checking them for alignment with the problem statement and with
expectations based on prior discussion; the glossary of Appendix~A documents
these definitions.

The definitions were also compared with previous formalizations. In particular, the group proved
that the Schwinger functions of the centered stress trace in the selected phase satisfy the OS
axioms and the $\mathrm{E}0'$ growth condition in the formulation of [DMY];
Section~12 describes the comparison of test spaces and axiom formulations.

The scalar OS, lattice, field-content, translation Ward, leading trace, and common-scale checks
are assembled in \texttt{YMReview.\allowbreak \allowbreak \allowbreak Acceptance.\allowbreak \allowbreak \allowbreak combined\_acceptance}, which compiled and passed a
Comparator check. This theorem retains the stronger construction data supplied by
\texttt{YangMills.\allowbreak \allowbreak \allowbreak constructed}, as well as the public existence conclusions. The retained data
connect all the additional properties to the same construction. The OPE statement-alignment
check of Section~13.5 is a separate endpoint with its own Comparator run.

\subsection{Identifying the constructed theory as Yang--Mills}

The combined target retains the construction certificates \texttt{C.\allowbreak \allowbreak \allowbreak Makes} and
\texttt{Spec.\allowbreak \allowbreak \allowbreak Final}, connecting the Wilson lattice fields to the continuum correlations, phase
decomposition, and reconstructed QFT described in Sections~4--8. These data fix the
lattice fields' classical curvature-polynomial meaning and renormalization, identify continuum
field words across both limits, and connect the selected phase's boundary distributions to
reconstructed vacuum expectations.

For each group and positive construction parameter, one Wilson family is fixed before the
extraction order is chosen; one refinement, correlation table, and final witness then satisfy all
the combined checks. In particular, the Ward identity, the scalar OS axioms, and the leading
trace law concern the same stress tensor and the same selected phase. Together with the
field-content and short-distance results, these connections support identification with
Yang--Mills theory. Universality, infrared uniqueness, and full perturbative agreement remain
open (Section~10).

\begin{remark}[Worked construction-chain audit]
The commented \texttt{OctoberChain.\allowbreak \allowbreak \allowbreak \allowbreak lean} proves seven consequences of the retained construction
data, without adding hypotheses or auditing the submitted proof's individual steps. Its
boundary-uniqueness lemma concerns a fixed analytic continuation, not uniqueness of the infrared
limit. The compilation record and reproduction instructions document this supplementary Lean
check, separate from the three Comparator runs.
\end{remark}

\subsection*{The seven consequences of the construction-chain audit}

\addcontentsline{toc}{subsection}{The seven consequences of the construction-chain audit}

The audit fixes a family \texttt{C} (\texttt{C.\allowbreak \allowbreak \allowbreak Makes}), an extraction order, the unselected
mixed hierarchy \texttt{S : Table C.\allowbreak \allowbreak \allowbreak book}, a final witness \texttt{F : Spec.\allowbreak \allowbreak \allowbreak Final} retaining
fields, stress tensor, phase construction, analytic continuation and relativistic
reconstruction, and the acceptance predicate \texttt{Accepted} adding the review requirements
(finite Wilson law, full-UV convergence). Combining the proved existence of an accepted
witness (\texttt{YMReview.\allowbreak \allowbreak \allowbreak Acceptance.\allowbreak \allowbreak \allowbreak combined\_acceptance}) with the following seven lemmas
gives consequences for any accepted construction; the proofs inspect definitions, not tactic
history.

\begin{enumerate}
\item \emph{Insertion formula} (\texttt{actual\_insertion\_formula}, proved by \texttt{rfl}).
The lattice insertion is
\[
I_{N,p}(v,x;U)=a_{N}^{-d}\,(\texttt{places}\;\widetilde v)(x;U),
\qquad
\widetilde v=\big(\texttt{terminal}^{-1}\circ\text{diag}(t^{-1})\big)(v),
\]
where \texttt{terminal} undoes the terminal renormalization and $t\neq0$ is the nonzero RG
threshold scale; the composite is a linear equivalence of the raw label space at each cutoff.
This checks what \texttt{C.\allowbreak \allowbreak \allowbreak O} denotes; classical Taylor matching of local sections belongs to
\texttt{C.\allowbreak \allowbreak \allowbreak Makes}, retained in \texttt{Accepted.\allowbreak \allowbreak \allowbreak lattice.\allowbreak \allowbreak \allowbreak makes}.
\item \emph{No coefficient direction is removed} (\texttt{every\_primary\_is\_represented}).
Every placed primary section is represented by an actual renormalized insertion up to the
common factor $a_{N}^{-d}$, at every site of the fixed lattice. Finite-cutoff statement: no
uniform bound on the inverse coefficient map as the cutoff is removed is provided, so this
does not by itself exclude a degenerate continuum limit (the field-content and
short-distance results do).
\item \emph{Nonconstant primaries survive renormalization}
(\texttt{nonconstant\_primary\_survives}). An invertible coefficient change and a nonzero
common scale cannot turn every nonconstant primary observable into a constant. It does not
assert that every local section is nonconstant or that chosen fields have nonzero limiting
correlations.
\item \emph{Lattice origin of continuum field words}
(\texttt{every\_field\_word\_has\_lattice\_origin}). Every field word has fixed raw
representatives, chosen once depending on the table and the word but not on cutoff or volume,
and its entire mean correlation function is an iterated limit of lattice moments:
\[
\operatorname{smear}(N,p,v,t)\to\mathrm{row}(p)\ (N\to\infty),
\qquad
\mathrm{row}(\texttt{o.\allowbreak \allowbreak \allowbreak per}\,k)\to\!\int t(x)\,\texttt{S.\allowbreak \allowbreak \allowbreak useAt}(x;a)\,\dd x\ (k\to\infty).
\]
No interchange of limits, no rate, no uniqueness across volume subsequences; the right-hand
side uses the \emph{mixed} table \texttt{S}, and replacing it by a selected phase is not
justified by this lemma.
\item \emph{Phase readings are ground-state algebra products}
(\texttt{phase\_second\_moments\_are\_ground\_products}). For distinct words $w,u$ in
positive-time slabs,
\[
\int_{X}\xi(w)\,\xi(u)\,\dd\nu(\xi)
=
\big\langle\Omega_{0},\,\texttt{slot}(w)\,\texttt{slot}(u)\,\Omega_{0}\big\rangle ,
\]
via multiplicativity of characters: products of phase readings are tied to products in the
actual commutative ground-state algebra. This is stronger than the barycenter identity
alone, but it is not a factorization of a phase's multipoint correlation into one-point
functions, and it does not say that each phase is itself a lattice subsequential limit or
that there is only one phase.
\item \emph{Reconstruction uses the selected phase's boundary distribution}
(\texttt{reconstructed\_words\_are\_}\allowbreak\texttt{selected\_boundary}). The vacuum
expectation of every reconstructed relativistic field word equals the expectation of the
\emph{same} word in the
selected phase's boundary distribution, through the realization certificate \texttt{qt.\allowbreak \allowbreak \allowbreak meets}
belonging to the same \texttt{F}.
\item \emph{A fixed continuation has a unique boundary value}
(\texttt{same\_continuation\_same\_boundary}). If two contours from the same selected phase
have equal analytic continuations, their distributional boundary pairings against every joint
Schwartz test agree, by uniqueness of limits in $\C$. The hypothesis \texttt{same} is
essential: this does not establish uniqueness of analytic continuation from Euclidean data,
of the infrared subsequential limit, or of the phase.
\end{enumerate}

The transitive axiom dependencies of all seven lemmas are printed by \texttt{\#print axioms}
in the same file; they use only the permitted foundations \texttt{propext},
\texttt{Classical.\allowbreak \allowbreak \allowbreak choice}, and \texttt{Quot.\allowbreak \allowbreak \allowbreak sound}. The ordinary compilation of these lemmas
is supplementary evidence, not a Comparator run or a fresh rebuild.

\section{Independent verification of the OS axioms}

The OS comparison uses the centered trace of the stress tensor $\Theta$, defined by
(9.2), in the selected component $\xi^{\ast}$. The adapter between the two
formalizations changes coordinates to match the [DMY] choice of time axis and proves the
corresponding identities for kernels and measures. It preserves the field, the state, and the
complex correlations at every order.

\subsection{The test space and the Schwinger functional}

The domain of test functions for this check is \texttt{ZeroDiagonalSchwartz}, defined as
\begin{equation}
\mathcal{S}_{0}\big((\R^{4})^{n}\big)
=
\big\{f\in\mathcal{S}\big((\R^{4})^{n}\big):
\partial^{\alpha}f\big|_{\Delta_{ij}}=0\ \text{for all $\alpha$ and $i\neq j$}\big\},
\end{equation}
where $\Delta_{ij}=\{x:x_{i}=x_{j}\}$. These Schwartz tests vanish to every order on the
coincidence diagonals, but need not vanish in a neighborhood of them or have compact support.
They include the compactly supported smooth tests away from coincidences used in the
lattice-to-continuum convergence statement. The Schwinger functional used in this independent
verification is
\begin{equation}
\mathcal{S}_{n}(f)=\int_{(\R^{4})^{n}}K^{\xi^{\ast}}_{\Theta,n}(x)\,f(x)\,\dd x,
\qquad
K^{\xi^{\ast}}_{\Theta,n}(x):=S^{\xi^{\ast}}_{\Theta,\dots,\Theta}(x).
\end{equation}
The adapter proves that (8.1) is absolutely convergent and defines a continuous
linear functional in the inherited Schwartz topology, and proves the $\mathrm{E}0'$ bound
controlling growth with the number of insertions. This is check A1.

\begin{remark}[Distributional scope]
Several distinct distributional statements enter the construction. Lattice convergence first
determines correlations away from coincidences. The independent OS comparison integrates the
selected stress-trace kernels against joint Schwartz tests flat to all orders on every
coincidence diagonal; these tests cannot detect contact terms supported on those diagonals. The
submission's reconstruction separately supplies tempered Wightman distributions on unrestricted
joint Schwartz tests. Euclidean contact extensions are additional constructions. The
diagonal-flat OS comparison does not establish the uniqueness of these extensions or their
satisfaction of OS positivity on unrestricted Euclidean test spaces.
\end{remark}

\subsection{Independence and scope of the check}

The target definitions come from the formulation in the repository
\texttt{xiyin137/OSreconstruction} [DMY], also in the Palomar registry. Its OS axioms and
the corresponding Wightman axioms were formulated independently and before the group learned of
the OpenAI Yang--Mills construction. The adapter proves that this selected scalar hierarchy
satisfies those target OS axioms and the associated growth condition, using the submission's
analytic estimates and reconstruction theorems. This is a check against independently specified
axioms; its analytic input comes from the submitted proof.

The extracted target declarations were checked against the pinned upstream definitions, and the
adapters compiled in the submission's Lean 4.32.0 environment. The comparison concerns the
centered-trace hierarchy, rather than a separate translation of every tensor field into the
upstream formalization.

\section{Other independent checks and their implications}

\subsection{The finite lattice law}

The independent lattice definitions come from \texttt{mrdouglasny/lgt} [LGT], at the pinned
revision identified there. The checked adapter \texttt{LGTWilsonBridge.\allowbreak \allowbreak \allowbreak lean} reindexes sites,
links, and plaquettes and proves equality of the normalized finite Wilson laws. In the
conventions of that repository,
\begin{equation}
\beta_{\mathrm{submission}}=m\,\beta_{\mathrm{lgt}},
\end{equation}
where $m$ is the matrix representation dimension. With this conversion, the action, partition
function, probability measure, and integrals of integrable observables agree. The proof also
matches the gauge actions and plaquette orientations. The comparison was done on Lean 4.32.0.
This is check A3. The comparison is restricted to the finite-volume law; the pinned
upstream repository also contains strong-coupling and mass-gap material
(\texttt{LGT/MassGap/StrongCoupling.\allowbreak \allowbreak \allowbreak lean}, \texttt{LGT/YMMeasure.\allowbreak \allowbreak \allowbreak lean}), which the bridge
does not invoke.

\subsection{The Ward-identity adapter}

The Ward-identity adapter derives equation~(9.1) from the charge and differentiation
laws in the OpenAI submission. It covers every local field label and every component, and proves
existence of admissible support for the bump function $\chi$, integrability, and independence of
this support. This checks the formulation and translation normalization of the submission's Ward
identity. This is check A6.

\subsection{Common scale, normalization, and a physical probe}

One needs to ensure that different lattice cutoffs and box sizes use the same reference units and
field normalizations. The adapter extracts the following identities for the same family,
establishing a common normalization convention across volumes (check A5):
\begin{enumerate}
\item the reference RG spacing is $a(0)=1$, fixing a common unit of length;
\item for every cutoff $N$ and volume index $p$, the RG trajectory reaches
$\beta_{N,p}(0)=\beta_{\mathrm{ref}}>0$; i.e.\ the RG flow starting at smaller lattice spacings
(with coupling $\beta_{N,p}(N)$) results in the same reference coupling at lattice spacing $1$;
\item kinetic normalization: the quadratic term in the expansion of the effective action is
normalized to have identity matrix coefficients;
\item insertion normalization: for a degree-$d$ label $v$, its normalized coefficient at the
fixed reference level $r(d)$ equals $v$, independently of cutoff and volume, whenever
$N\ge r(d)$.
\end{enumerate}

A second check connects this calibration to a nonzero observable in the mixed theory. One can
choose a fixed separated trace two-point test function $f$ such that
\begin{equation}
\lim_{k\to\infty}\lim_{N\to\infty}
\big|C_{N,p(q(k))}(\Theta,\Theta;f)\big|^{1/8}
=
\big|S^{\mathrm{mix}}(\Theta,\Theta;f)\big|^{1/8}>0.
\end{equation}
Here the lattice insertion uses the renormalized lattice representative of $\Theta$, which is
centered by subtracting the selected component's expectation. Once chosen, the test and
centering remain fixed at every cutoff and volume.

\subsection{The short-distance adapter}

The short-distance adapter expresses the submission's trace asymptotic (9.6)
for approaches to the origin in all directions. It identifies the same centered trace used in
the scalar OS check and the same stress tensor tested by the translation Ward identity. This is
check A4.

\subsection{OPE statement alignment}

The group checks that the submitted OPE theorem implies the finite asymptotic expansion with
explicit geometric conditions and bounds uniform over the phases. The purpose is to check the
meaning and scope of the formal statement; it does not compute the coefficients independently or
compare their values with Yang--Mills perturbation theory. The analytic estimates are supplied by
OpenAI's proof.

The review target \texttt{YMReview.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak CommonOPE} states two bounds directly, without invoking
the source's \texttt{OperatorProductExpansion} predicate. For nearby fields of total degree $w$,
it requires
\begin{equation}
|c_{\alpha}|\le r^{d_{\alpha}-w-\varepsilon},
\qquad
|R_{D,s}|\le r^{D+1-w-\varepsilon},
\end{equation}
where $R_{D,s}$ is the difference between the actual correlation and its finite OPE sum through
degree $D$, evaluated in state $s$. The coefficients are independent of spectators, phases, and
truncation orders. The check still uses the OpenAI submission's definitions of fields,
coefficients, and correlations. Additional checks on the consistency of the field decomposition
were performed; the two review modules compile without warnings, and all five audited
declarations use only the permitted standard axioms. A separate Comparator run for the OPE
statement passed on November 5, 2026. This is check A8.

\section{Verification records and reproduction}

The mathematical statements and their source definitions are collected in the Lean statement
glossary of Appendix~A. This section records which additional checks were
proved, which versions were checked, and where the build and Comparator results can be inspected.

\subsection{Versions and repository layout}

The verification material is in \texttt{yang-mills-group/YM} [YMRepo]. The October package
is under \texttt{submissions/openai-20261028/}. Within that package, the submitted source is
under \texttt{submission/}, the group's additional Lean code under \texttt{checks/}, the
commented examples under \texttt{docs/examples/}, and the dated records under \texttt{evidence/}.
Source and evidence links use this package layout; the assessment PDF is at the
repository-level path \texttt{docs/assessment-1.\allowbreak \allowbreak \allowbreak pdf}.

The submitted files are preserved byte for byte. The provenance directory records their hashes,
the imported review sources, and the upstream definition snapshots. The review source manifest
identifies the included copies of the review files and their hashes, linking the recorded
Comparator runs to the sources in this release. For the declaration-by-declaration alignment
with the upstream axiom systems, the files \texttt{ImportedAFGauge.\allowbreak \allowbreak \allowbreak lean},
\texttt{ImportedAFSpecification.\allowbreak \allowbreak \allowbreak lean}, \texttt{ImportedCenterWeights.\allowbreak \allowbreak \allowbreak lean},
\texttt{ImportedDiagonalFlatBounds.\allowbreak \allowbreak \allowbreak lean}, \texttt{ImportedLGTData.\allowbreak \allowbreak \allowbreak lean},
\texttt{ImportedReflectionApproximation.\allowbreak \allowbreak \allowbreak lean}, \texttt{ImportedSchwartzCutoffs.\allowbreak \allowbreak \allowbreak lean},
\texttt{ImportedSchwartzDomain.\allowbreak \allowbreak \allowbreak lean}, and \texttt{ImportedSchwartzProduct.\allowbreak \allowbreak \allowbreak lean}
re-export the pinned upstream definitions used by the adapters; their hashes are part of
the provenance record.

Four counts appear in the records; they count different objects, not conflicting
measurements:

\begin{center}
\small
\begin{tabular}{@{}p{0.12\textwidth}p{0.78\textwidth}@{}}
\toprule
Count & Object \\
\midrule
$9{,}477$ & Lean source files in the submission manifest. \\
$9{,}470$ & project modules rebuilt in the clean build. \\
$9{,}458$ & prebuilt modules whose bytes matched the original build inputs (the remainder
being covered by import and kernel-declaration matches). \\
$9{,}564$ & Lean files in the full source archive (submission, checks, evidence, and
provenance). \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Checks and their records}

The identifiers M1--M2 are mechanical verification records, and A1--A8 are the group's
additional checks; their mathematical meaning is explained in
Sections~11.4--13.5. Table~1 links each check to its
specification, proof, and verification record. Each A-entry also links a commented Lean example
explaining its definitions, hypotheses, and scope. Where a check uses a specific numerical
coefficient or another result from the literature, the corresponding worked example gives the
supporting references and explains the conventions used in the comparison. These references
support particular checks; they are not a general bibliography of the construction. The examples
distinguish informal literature comparisons from the statements verified in Lean.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}p{0.16\textwidth}p{0.44\textwidth}p{0.34\textwidth}@{}}
\toprule
Check & Specification, proof, and worked example & Recorded verification \\
\midrule
M1: Build and audits &
The submitted project, its declaration inventory, and the principal proof dependencies. &
29 October clean build; axiom and declaration audit; kernel replay; warning summary.
The 5 November packaged build reused the verified source build cache. \\
\addlinespace
M2: Comparator &
The public existence, combined acceptance, and OPE theorems, each checked against its own frozen
reference. &
Passed: public theorem, 30 October; combined theorem, 3 November; OPE theorem, 5 November.
See also the four control results and tool revisions. \\
\addlinespace
A1: Scalar OS axioms &
\texttt{CompleteOS.\allowbreak \allowbreak \allowbreak lean} and \texttt{ArityGrowth.\allowbreak \allowbreak \allowbreak lean} prove the selected trace's target OS axioms
and $\mathrm{E}0'$. Worked example: \texttt{OSAxioms-20261028.\allowbreak \allowbreak \allowbreak lean}. &
Included in the combined theorem and the 5 November review audit. The upstream declarations and
import provenance identify the independent definitions. \\
\addlinespace
A2: Field content &
\texttt{CompletenessAudit.\allowbreak \allowbreak \allowbreak lean}: field labels, bounded degree spaces, phase retention, density
and faithfulness; holds for the individual phases. Worked example:
\texttt{OperatorContent-20261028.\allowbreak \allowbreak \allowbreak lean}. &
Included in the combined theorem; the module and its printed axiom dependencies are covered by
the 5 November review audit. \\
\addlinespace
A3: Finite lattice law &
\texttt{LGTWilsonBridge.\allowbreak \allowbreak \allowbreak lean} compares the actual finite Wilson measures. Worked example:
\texttt{LatticeAndScale-20261028.\allowbreak \allowbreak \allowbreak lean}. &
The interface provenance records the compared revision of \texttt{mrdouglasny/lgt} [LGT].
Included in the combined theorem and the 5 November review audit. \\
\addlinespace
A4: Leading trace law &
\texttt{AFSourceBridge.\allowbreak \allowbreak \allowbreak lean} proves the leading short-distance behavior for the same centered
trace. Worked example: \texttt{LeadingTrace-20261028.\allowbreak \allowbreak \allowbreak lean}. &
Frozen in the combined theorem's dependencies; compilation and axiom evidence are in the combined
build record and the 5 November review audit. \\
\addlinespace
A5: Common scale and probe &
\texttt{CommonScaleAudit.\allowbreak \allowbreak \allowbreak lean} and \texttt{TwoPointPhysicalObservable.\allowbreak \allowbreak \allowbreak lean}. Worked example:
\texttt{LatticeAndScale-20261028.\allowbreak \allowbreak \allowbreak lean}. &
Included in the 5 November review audit. \\
\addlinespace
A6: Translation Ward identity &
\texttt{WardFormulationAudit.\allowbreak \allowbreak \allowbreak lean}: the fixed sign and coefficient, shell integrability, and
window independence. Worked example: \texttt{TranslationWard-20261028.\allowbreak \allowbreak \allowbreak lean}. &
Included in the combined theorem and the 5 November review audit. \\
\addlinespace
A7: Combined acceptance &
\texttt{AcceptanceSpec.\allowbreak \allowbreak \allowbreak lean} and \texttt{CombinedAcceptance.\allowbreak \allowbreak \allowbreak lean} bind the checks to one family
and final witness, retaining \texttt{C.\allowbreak \allowbreak \allowbreak Makes} and \texttt{Spec.\allowbreak \allowbreak \allowbreak Final}. Worked example:
\texttt{OctoberChain.\allowbreak \allowbreak \allowbreak lean}. &
2 November build and axiom audit; 3 November Comparator pass. The imported source versions are
retained in the review manifest. \\
\addlinespace
A8: OPE statement &
\texttt{OPESpec.\allowbreak \allowbreak \allowbreak lean} and \texttt{OPECheck.\allowbreak \allowbreak \allowbreak lean}: explicit-radius bounds uniform over phases
derived from the submission's OPE and algebraic consistency checks; no perturbative coefficient
comparison. Worked example: \texttt{CommonOPE-20261028.\allowbreak \allowbreak \allowbreak lean}. &
Initial two-module audit; fresh review compilation; 5 November Comparator pass. This is a
separate endpoint from the previously checked combined theorem. \\
\bottomrule
\end{tabular}
\caption{Checks, specifications, and recorded verification. M1--M2 are mechanical records;
A1--A8 are the group's additional Lean checks.}

\end{table}

The commented examples explain the existing checks without changing their targets. The initial
compilation record covers \texttt{OctoberChain.\allowbreak \allowbreak \allowbreak lean} and \texttt{LeadingTrace-20261028.\allowbreak \allowbreak \allowbreak lean}; the
additional record covers the other five examples. All compiled without errors or warnings using
only the permitted standard axioms. These ordinary Lean compilations are supplementary to the
historical Comparator runs.

\subsection{Reproducing the checks}

From the release repository root, run
\begin{verbatim}
cd submissions/openai-20261028
python3 scripts/verify.py integrity
python3 scripts/verify.py all
\end{verbatim}
The runner checks the imported files and OS-definition correspondence, builds the submission and
review modules, audits axioms, builds the pinned tools, runs the controls, and checks all three
Comparator endpoints. It writes a new dated record under \texttt{runs/}. The source and review
use Lean 4.32.0 and Mathlib revision
\texttt{81a5d257c8e410db227a6665ed08f64fea08e997}, and the pinned Comparator kernel uses Lean
4.34.0. A fresh source rebuild requires a checkout without existing submission build artifacts;
a run that reuses those artifacts is recorded as incremental.

\subsection*{Acknowledgements}

The source assessment document was prepared by Michael R.~Douglas, Arthur Jaffe, Ron Nissim,
and Fred Rajasekaran, with contributions from other group members and consultants, and approved
by the entire group. The group used OpenAI's Astra to help translate the Lean code to informal
mathematics and to develop the additional tests of the validation report, and Anthropic's Fable to give
feedback on the document.

\appendix
\section{Lean statement glossary}

The construction theorem \texttt{YangMills.\allowbreak \allowbreak \allowbreak constructed} supplies the data used to prove the
public statement \texttt{YangMills.\allowbreak \allowbreak \allowbreak JointExistence}, displayed below. The October 30 Comparator
run checked the proof of this public statement.
\begin{verbatim}
def JointExistence : Prop := forall g : GaugeGroup, g.IsSimple ->
  exists C : WilsonFamily g,
    WilsonRegularity C /\\
    forall p : N -> N, StrictMono p ->
    exists q : N -> N, StrictMono q /\\
      exists T : Hierarchy C, T.Properties (Function.comp p q)
\end{verbatim}
See \texttt{YangMills.\allowbreak \allowbreak \allowbreak constructed}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak jointExistence}. The definitions of
\texttt{GaugeGroup} and \texttt{IsSimple} can be found in \texttt{PublicTheory.\allowbreak \allowbreak \allowbreak lean};
\texttt{IsSimple} requires the Lie algebra to be noncommutative and to have no proper nonzero
ideals. The mathematical notation follows the main text; $S^{s}$ denotes a statement applying to
either the mixture ($s=\mathrm{mix}$) or a component ($s=\xi\in X$). The selected Wightman
theory has Hilbert space $\mathcal{H}_{\xi^{\ast}}$, domain $\mathcal{D}_{\xi^{\ast}}$, vacuum
$\Omega_{\xi^{\ast}}$, and fields $\Phi^{\xi^{\ast}}_{v}$. Below, each entry records the
identifier, its mathematical content, the construction's instantiation, and the principal Lean
certificates.

\subsection*{\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily}}

Fix a closed matrix gauge group $G\subseteq U(m)$. The construction supplies these fields
through \texttt{YangMills.\allowbreak \allowbreak \allowbreak wilsonFamily}.

\begin{description}
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak period}.] Positive integers $L_{p}$ giving the physical
side lengths. The construction uses $L_{p}=4(M+p+1)$, where $M\in\N$ is fixed sufficiently
large to satisfy minimum-size and initial-volume bounds. Certificates:
\texttt{YM.\allowbreak \allowbreak \allowbreak RG.\allowbreak \allowbreak \allowbreak Supply.\allowbreak \allowbreak \allowbreak Program.\allowbreak \allowbreak \allowbreak book}; \texttt{YM.\allowbreak \allowbreak \allowbreak RG.\allowbreak \allowbreak \allowbreak Supply.\allowbreak \allowbreak \allowbreak Wait.\allowbreak \allowbreak \allowbreak engine}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak denominator}.] Positive integers $D_{N}$ giving lattice
spacing $a_{N}=D_{N}^{-1}$. The construction sets $D_{N}=\prod_{k<N}b_{k}$, where $b_{N}\ge3$
is odd and $b_{N+1}\ge b_{N}$, and ensures $\log b_{N}/\log D_{N}\to0$. The ratios $b_{k}$ are
chosen in order to satisfy an explicit inequality in terms of constants of the RG
transformation.
\item[\texttt{periodStrict}, \texttt{denominatorStrict}.] Require $(L_{p})$ and $(D_{N})$ to be
strictly increasing; clear from the definitions. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Schedule};
\texttt{YM.\allowbreak \allowbreak \allowbreak Schedule.\allowbreak \allowbreak \allowbreak denominator}; \texttt{YM.\allowbreak \allowbreak \allowbreak Schedule.\allowbreak \allowbreak \allowbreak den\_strict}; \texttt{YM.\allowbreak \allowbreak \allowbreak Schedule.\allowbreak \allowbreak \allowbreak Gentle};
\texttt{YM.\allowbreak \allowbreak \allowbreak RG.\allowbreak \allowbreak \allowbreak Calendar.\allowbreak \allowbreak \allowbreak Fits}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak beta}.] The coupling in $e^{-\beta_{N,p}E(U)}$. For each
cutoff $N$ and volume $p$, the bare coupling $\beta_{N,p}$ is chosen so that after $N$ RG steps
the resulting coupling equals a fixed reference value $\bar\beta$. Certificates:
\texttt{YangMills.\allowbreak \allowbreak \allowbreak wilsonLaw}; \texttt{YM.\allowbreak \allowbreak \allowbreak Family.\allowbreak \allowbreak \allowbreak beta}.
\item[\texttt{haar}, \texttt{probability}, \texttt{invariantHaar}.] A measure $h$ on $G$ with
$h(G)=1$, invariant under left translation; the construction uses normalized Haar measure.
Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Gauge.\allowbreak \allowbreak \allowbreak probHaar}; \texttt{YM.\allowbreak \allowbreak \allowbreak Gauge.\allowbreak \allowbreak \allowbreak probHaar\_isProbability};
\texttt{YM.\allowbreak \allowbreak \allowbreak Gauge.\allowbreak \allowbreak \allowbreak probHaar\_isHaar}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak Token}.] An abstract common set of labels for lattice
observables at all spacings and volumes: pairs $(d,c)$, where $c$ is the coordinate vector, in
a chosen basis of $V_{d}$, of a gauge-invariant polynomial in the curvature and its covariant
derivatives at a point. The pair records the degree bound and the polynomial before passing to
the quotient $\mathcal{F}_{d}$. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Register.\allowbreak \allowbreak \allowbreak Token};
\texttt{YM.\allowbreak \allowbreak \allowbreak Labels.\allowbreak \allowbreak \allowbreak Frame.\allowbreak \allowbreak \allowbreak coords}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak insertion}.] Assigns a complex value
$I_{N,p}((d,c),x;U)$ to a token, a site $x\in\Lambda_{N,p}=(\Z/(L_{p}D_{N})\Z)^{4}$, and a
configuration $U$ ($U_{y,\mu}\in G$ on each positively oriented edge). For each degree bound
$d$, the construction chooses a finite offset set $S_{d}\subset\Z^{4}$ shared by all labels in
$V_{d}$ and independent of $N,p$, and lattice polynomials $P_{d,1},\dots,P_{d,k}$ representing
the chosen basis $v_{1},\dots,v_{k}$ of $V_{d}$, each depending only on the matrix entries (and
conjugates) of links with endpoints in $S_{d}$. The polynomial $P_{d,j}$ reproduces the
continuum label $v_{j}$ in the sense that, on link matrices obtained by parallel transport of
polynomial test gauge potentials, its Taylor expansion in $a$ agrees through order $d$ with the
scaled continuum polynomial $v_{j}$. The construction also adjusts the coefficient vector $c$:
for sufficiently fine spacings, RG transport gives an invertible linear map from coefficients at
$a_{N}$ to coefficients at a fixed reference spacing $a_{r(d)}$, $r(d)\le N$ depending only on
$d$; applying its inverse to $c$ and then coordinate-dependent rescaling factors gives
coefficients $\tilde c^{N,p}_{j}$. The code defines this map and proves its invertibility but
does not give explicit formulas for the inverse's matrix entries. With $P_{d,j}(x;U)$ the
polynomial translated to $x$,
\begin{equation}
I_{N,p}((d,c),x;U)=a_{N}^{-d}\sum_{j=1}^{k}\tilde c^{N,p}_{j}\,P_{d,j}(x;U),
\end{equation}
depending only on links with endpoints in $x+S_{d}$. For the token representing $v$, this is
the insertion $I_{N,p}(v,x;U)$ of (4.7), with spacing and normalization factors
included in $c_{j}(N,p;v)$. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Family.\allowbreak \allowbreak \allowbreak seen}; \texttt{YM.\allowbreak \allowbreak \allowbreak Family.\allowbreak \allowbreak \allowbreak O};
\texttt{YM.\allowbreak \allowbreak \allowbreak Source.\allowbreak \allowbreak \allowbreak SectionData}; \texttt{YM.\allowbreak \allowbreak \allowbreak Source.\allowbreak \allowbreak \allowbreak TransferData.\allowbreak \allowbreak \allowbreak cylinder}.
\end{description}

\subsection*{\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonRegularity}}

This predicate imposes four conditions on a Wilson family; \texttt{YangMills.\allowbreak \allowbreak \allowbreak regular} proves
them for the constructed family when $G$ is simple.

\begin{description}
\item[\texttt{running}.] There is a positive slope $b^{\ast}$ such that the normalized couplings
converge to $b^{\ast}$ uniformly over all volume indices:
\begin{equation}
\exists b^{\ast}>0\ \forall\varepsilon>0\ \exists N_{0}\in\N\ \forall N\ge N_{0}\ \forall p\in\N,
\qquad
\left|\frac{\beta_{N,p}}{\log(a_{N}^{-1})}-b^{\ast}\right|<\varepsilon.
\end{equation}
The construction uses $b^{\ast}=2b_{0}=11C_{\g}/(24\pi^{2})$, with $C_{\g}$ the adjoint Casimir
constant. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Pert.\allowbreak \allowbreak \allowbreak Asymptotics.\allowbreak \allowbreak \allowbreak b0}; \texttt{YM.\allowbreak \allowbreak \allowbreak Gauge.\allowbreak \allowbreak \allowbreak casimir}.
\item[\texttt{continuous}.] For every $N,p,v,x$, the function $U\mapsto I_{N,p}(v,x;U)$ is
continuous in the product topology on configurations. Certificate: \texttt{YM.\allowbreak \allowbreak \allowbreak Family.\allowbreak \allowbreak \allowbreak continuousO}.
\item[\texttt{invariant}.] For every sitewise gauge transformation
$t:\Lambda_{N,p}\to G$, with $U^{t}_{y,\mu}=t(y)\,U_{y,\mu}\,t(y+e_{\mu})^{-1}$,
\begin{equation}
I_{N,p}(v,x;U^{t})=I_{N,p}(v,x;U),
\end{equation}
obtained from gauge-invariant local sections. Certificate: \texttt{YM.\allowbreak \allowbreak \allowbreak Family.\allowbreak \allowbreak \allowbreak invariant}.
\item[\texttt{localSupport}.] Each token $v$ has a finite set $S_{v}\subset\Z^{4}$,
independent of $N,p,x$, such that the insertion depends only on links with both endpoints in
$x+S_{v}$ (periodically wrapped). For a constructed token $(d,c)$, $S_{v}$ is the fixed
neighborhood chosen for the $P_{d,j}$. Certificate: \texttt{YM.\allowbreak \allowbreak \allowbreak Family.\allowbreak \allowbreak \allowbreak localO}.
\end{description}

\subsection*{\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy}}

Further requirements for some of these fields are in \texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Properties}.
The construction fills the fields through \texttt{YangMills.\allowbreak \allowbreak \allowbreak hierarchy}. Below, $S^{\mathrm{mix}}$
denotes the continuum Euclidean correlations obtained from the lattice limit, before selecting a
phase.

\begin{description}
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak H}.] The complex Hilbert space $\mathcal{H}_{\xi^{\ast}}$ of
the selected phase: finite linear combinations of words of smeared fields, with inner products
from the selected phase's reconstructed Wightman functions, quotiented by null vectors and
completed. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak harvest}; \texttt{YM.\allowbreak \allowbreak \allowbreak Kernel.\allowbreak \allowbreak \allowbreak host}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak labels}.] The complex vector space $V$ labeling the fields of
the Wightman theory. Given a token $t=(d,c)$, associate
$R_{t}(n,b_{1},\dots,b_{n};x_{0},\dots,x_{n})=S^{\mathrm{mix}}(t,x_{0};b_{1},x_{1};\dots;b_{n},x_{n})$;
then $V=\operatorname{span}_{\C}\{R_{(d,c)}:d\in\N,\ c\in V_{d}\}$. Certificates:
\texttt{YangMills.\allowbreak \allowbreak \allowbreak labelsOf}; \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak Union}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak theory}.] A bundled structure containing the field operators
$\Phi^{\xi^{\ast}}_{v}$, their common domain $\mathcal{D}_{\xi^{\ast}}$ and vacuum
$\Omega_{\xi^{\ast}}$, the adjoint operation on labels, translations, an energy--momentum
measure, and the Poincar\'e action. Certificates: \texttt{YangMills.\allowbreak \allowbreak \allowbreak view};
\texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak starter}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Field}.] A finite-dimensional complex normed vector space
$\mathcal{F}_{d}$ for each degree bound $d$. The construction sets
$\mathcal{F}_{d}=V_{d}/N_{d}$; writing $[c]$ for the equivalence class of a coefficient vector,
the norm is the quotient norm from the supremum norm
$\|c\|=\max_{i}|c_{i}|$ on the chosen basis of $V_{d}$. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak null};
\texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak Field}.
\item[\texttt{toLabel}.] A complex-linear map $\mathcal{F}_{d}\to V$ sending $[c]$ to
$R_{(d,c)}$; injective because $N_{d}$ is precisely the kernel of $c\mapsto R_{(d,c)}$.
Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak spectra}; \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak pin}.
\item[\texttt{project}.] Sends a Token to a Field by the quotient map $(d,c)\mapsto(d,[c])$.
Certificate: \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak classTokens}.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Character}.] The phase space $X$: a compact metric space with
its Borel $\sigma$-algebra. Let $\mathcal{H}_{\mathrm{OS}}$ be the Hilbert space reconstructed
from $S^{\mathrm{mix}}$, with time semigroup $E(t)=e^{-tH}$; let
$\mathcal{H}_{0}=\ker H$ with projection $P_{0}$. For each word $A$ with distinct points in a
time slab $0<t<s$, the construction supplies a bounded operator $B_{s,A}$: on vectors
represented by positive-time words, it shifts existing insertions forward by $s$ and prepends
the insertions of $A$. Define
\begin{equation}
M_{A}=P_{0}B_{s,A}\big|_{\mathcal{H}_{0}},
\qquad
\mathcal{A}=C^{\ast}\big(M_{A}:s>0,\ A\ \text{contained in }0<t<s\big),
\end{equation}
where $C^{\ast}(\cdot)$ is the norm-closed unital algebra generated by these operators and
their adjoints. The construction proves $\mathcal{A}$ commutative and takes its Gelfand
spectrum as $X$, so $\mathcal{A}\cong C(X)$; points are characters
$\xi:\mathcal{A}\to\C$, determining phase correlations by $S^{\xi}(A)=\xi(M_{A})$ after
translating the word $A$ into a positive-time slab, independently of the translation and slab
width. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Semigroup.\allowbreak \allowbreak \allowbreak ground}; \texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Spread};
\texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Spread.\allowbreak \allowbreak \allowbreak algebra}; \texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Ground.\allowbreak \allowbreak \allowbreak at\_any};
\texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Spread.\allowbreak \allowbreak \allowbreak Resolution.\allowbreak \allowbreak \allowbreak receives}; \texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Ground.\allowbreak \allowbreak \allowbreak Theta};
\texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Ground.\allowbreak \allowbreak \allowbreak resolution}.
\item[\texttt{phaseMeasure}.] A probability measure $\nu$ on $X$ representing the vacuum state
of the mixed theory via Gelfand and Riesz--Markov--Kakutani:
\begin{equation}
\int_{X}\xi(a)\,\dd\nu(\xi)=\langle\Omega_{0},a\,\Omega_{0}\rangle
\qquad (a\in\mathcal{A}),
\end{equation}
where $\Omega_{0}$ is the vacuum vector of the ground-state subspace $\mathcal{H}_{0}$.
\item[\texttt{selected}.] A distinguished phase $\xi^{\ast}\in X$. Writing
$\tau=\sum_{\nu=0}^{3}T_{\nu\nu}$ and $\tilde\tau=\tau-e\mathbf{1}$ ($e\in\R$ arbitrary), let
$G_{\xi}$ be the ground-state space of phase $\xi$. The construction takes a sequence
$r_{n}>0$, $r_{n}\to0$, and shows there are strictly increasing indices $n_{k}$ such that the
set
\begin{equation}
E=\Big\{\xi\in X:\dim G_{\xi}=1,\ \text{and}\ \forall e\in\R,\
\lim_{k\to\infty}r_{n_{k}}^{8}\,
S^{\xi}\big(\tilde\tau(0)\,\tilde\tau(r_{n_{k}}e_{0})\big)=0\Big\}
\end{equation}
satisfies $\nu(E)=1$, where $e_{0}=(1,0,0,0)$. The same subsequence works for every $\xi\in E$
and every $e\in\R$; the construction chooses $\xi^{\ast}\in E$. Certificates:
\texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Cluster.\allowbreak \allowbreak \allowbreak lifts}; \texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak submits}; \texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Echo.\allowbreak \allowbreak \allowbreak retreats};
\texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak echo\_tab}.
\item[\texttt{correlation}.] Euclidean $n$-point functions of fields $(d_{i},v_{i})$ at
positions $x_{i}\in\R^{4}$, with no phase specified ($S^{\mathrm{mix}}$) or a character $\xi$
($S^{\xi}$). Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak spectator}; \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak useAt};
\texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Spread.\allowbreak \allowbreak \allowbreak Resolution.\allowbreak \allowbreak \allowbreak receives}.
\item[\texttt{continuation}.] A function taking $n$ field labels, $n$ complex times $z_{i}$, and
$n$ spatial positions $x_{i}\in\R^{3}$ to a complex number, written
$F^{\xi^{\ast}}_{n}(v;z,x)$, using the analytic continuation of $S^{\xi^{\ast}}$ so that
$S^{\xi^{\ast}}(v;\tau,x)=F^{\xi^{\ast}}_{n}(v;i\tau,x)$ for $\tau_{1}<\dots<\tau_{n}$.
Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Waves.\allowbreak \allowbreak \allowbreak Region}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak hierarchy}.
\item[\texttt{Channel}, \texttt{actor}, \texttt{coefficient}.] The index set for degree-$d$
fields on the right-hand side of the OPE: decomposing
$\mathcal{F}_{d}=\mathcal{F}_{d-1}\oplus E_{d}$, the channels index a conjugation-invariant
basis of $E_{d}$ (with $n_{d}=\dim E_{d}$); $\alpha=(d,i)$ has $d_{\alpha}=d$, and
$\texttt{actor}(d,i)$ is the $i$-th basis element of $E_{d}\subseteq\mathcal{F}_{d}$.
\texttt{coefficient} gives the complex OPE coefficient $c_{\alpha}(A;x,o)$ for input fields
$A_{k}=(d_{k},v_{k})$ at positions $x_{k}$ about an expansion point $o$: the construction forms
a field in $\mathcal{F}_{d}$ from finitely many correlations of the inputs with additional test
insertions, then averages over $O(4)$, symmetrizes under conjugation, removes lower-degree
components, and takes coordinates in the basis $O_{(d,i)}$. Certificates:
\texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak Reader.\allowbreak \allowbreak \allowbreak cutTest}; \texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak Reader.\allowbreak \allowbreak \allowbreak stratum};
\texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak Reader.\allowbreak \allowbreak \allowbreak channels}; \texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak Reader.\allowbreak \allowbreak \allowbreak basis};
\texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak Reader.\allowbreak \allowbreak \allowbreak actor}; \texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Prescription.\allowbreak \allowbreak \allowbreak ope};
\texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak shadow}; \texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak averageV}; \texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak checkReal};
\texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak Reader.\allowbreak \allowbreak \allowbreak fresh}; \texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak Reader.\allowbreak \allowbreak \allowbreak coef}.
\item[\texttt{centeredTrace}.] The element of $\mathcal{F}_{4}$ given by the trace of the
Euclidean stress tensor minus its one-point expectation in the selected phase:
\begin{equation}
\Theta=\sum_{\mu=0}^{3}T_{\mu\mu}
-
S^{\xi^{\ast}}\Big(\sum_{\mu=0}^{3}T_{\mu\mu}\Big)\mathbf{1},
\end{equation}
where $\mathbf{1}\in\mathcal{F}_{4}$ is the identity field, so
$S^{\xi^{\ast}}(\Theta)=0$. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak center};
\texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak stressTrace}; \texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak theta}.
\end{description}

\subsection*{\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Properties}}

These structure fields concern the same hierarchy $T$ and the selected volume indices
$p(q(k))$ as in Theorem~6.4. The construction gives the proofs together in
\texttt{YangMills.\allowbreak \allowbreak \allowbreak constructed}; the fields \texttt{reconstruction} and \texttt{nonfree} depend
on further structures explained below.

\begin{description}
\item[\texttt{wilson}.] Requires the full UV limit of the smeared Wilson correlations at every
fixed volume, followed by the infinite-volume limit along $p(q(k))$:
\begin{equation}
\lim_{k\to\infty}\lim_{N\to\infty}C_{N,p(q(k))}(v;f)
=\int_{(\R^{4})^{n}}f(x)\,S^{\mathrm{mix}}(v;x)\,\dd x,
\end{equation}
where $v_{i}$ is a lattice token representing a classical label and
$\bar v_{i}=\texttt{T.\allowbreak \allowbreak \allowbreak project}(v_{i})$ (the main text suppresses the bar). The limit holds for
every number of insertions, token list $v$, and smooth test $f\in C^{\infty}_{c}$ away from
coincidences; at fixed $k$, the support of $f$ must lie strictly inside the finite-volume box
(which holds for all sufficiently large $k$). In the notation of (4.9), Lean's
smear is
\begin{equation}
C_{N,p}(v;f)=a_{N}^{4n}\!\!\sum_{x_{1},\dots,x_{n}\in\Lambda_{N,p}}
\!\!f(a_{N}x_{1},\dots,a_{N}x_{n})\int\prod_{i=1}^{n}I_{N,p}(v_{i},x_{i};U)\,\dd\mu_{N,p}(U),
\end{equation}
with $\Lambda_{N,p}=(\Z/(L_{p}D_{N})\Z)^{4}$, $a_{N}=D_{N}^{-1}$, the sum over ordered
$n$-tuples, and $\mu_{N,p}$ the normalized Wilson measure. The construction obtains
$S^{\mathrm{mix}}$ by these ordered limits and shows that tokens equivalent under
\texttt{project} have equal limiting correlations. Certificates:
\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak smear}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak finiteMoment};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak place}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak wilsonLaw};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak WilsonFamily.\allowbreak \allowbreak \allowbreak Converges}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak wilsonLimit}.
\item[\texttt{ope}.] Requires bounds on the OPE coefficients and the truncation error. For
input fields $A_{i}\in\mathcal{F}_{d_{i}}$ at positions $x_{i}$, set $w=\sum_{i}d_{i}$; let
$B_{\ell}$ be spectator fields at positions $y_{\ell}$ and $B=\prod_{\ell}B_{\ell}(y_{\ell})$.
For fixed constants $M\ge0$ and $\eta,c>0$, the allowed configurations at scale $r>0$
satisfy
\begin{equation}
\begin{aligned}
\|x_{i}-o\|&\le Mr &&\text{for every }i,\\
\|x_{i}-x_{j}\|&\ge\eta r &&\text{for }i\neq j,\\
\|y_{\ell}-o\|&\ge c &&\text{for every }\ell,\\
\|y_{\ell}-y_{m}\|&\ge c &&\text{for }\ell\neq m,
\end{aligned}
\end{equation}
so the inputs form a cluster near the expansion point $o$ while spectators stay separated; the
theorem applies uniformly over all configurations satisfying (A.10). With
$O_{\alpha}:=\texttt{T.\allowbreak \allowbreak \allowbreak actor}(d,i)\in\mathcal{F}_{d}$ and
$c_{\alpha}(A;x,o):=\texttt{T.\allowbreak \allowbreak \allowbreak coefficient}(A,d,i,x,o)$, define, for $s=\mathrm{mix}$ or
$s=\xi\in X$,
\begin{equation}
R_{D,s}
=
S^{s}\Big(\prod_{i}A_{i}(x_{i})\,B\Big)
-
\sum_{d_{\alpha}\le D}c_{\alpha}(A;x,o)\,S^{s}\big(O_{\alpha}(o)\,B\big).
\end{equation}
The bounds are
\begin{equation}
|c_{\alpha}(A;x,o)|\le r^{d_{\alpha}-w-\varepsilon},
\qquad
|R_{D,s}|\le r^{D+1-w-\varepsilon},
\end{equation}
holding for all sufficiently small $r>0$ for every $\varepsilon>0$; the coefficient bound
requires only the first two conditions of (A.10), while the remainder bound
requires all four and holds uniformly over all states $s\in\{\mathrm{mix}\}\sqcup X$. The
coefficients are independent of spectators, state, and truncation degree. Setting $o=0$ and
input positions $rx_{i}$ recovers (9.12). Certificates:
\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Within}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Clear};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak OperatorProductExpansion};
\texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak coefficient\_separated};
\texttt{YM.\allowbreak \allowbreak \allowbreak OPE.\allowbreak \allowbreak \allowbreak Orbits.\allowbreak \allowbreak \allowbreak quantitative\_separated}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak publicOPE}.
\item[\texttt{nonfree}.] Four conditions on the degree-four field $\Theta=\texttt{T.\allowbreak \allowbreak \allowbreak centeredTrace}$.
Abbreviate, with $e_{0}=(1,0,0,0)$ and $\xi^{\ast}=\texttt{T.\allowbreak \allowbreak \allowbreak selected}$,
\begin{equation}
G_{\Theta}(r)=S^{\xi^{\ast}}\big(\Theta(-\tfrac{r}{2}e_{0})\,\Theta(\tfrac{r}{2}e_{0})\big).
\end{equation}
The construction proves the conditions together in \texttt{YangMills.\allowbreak \allowbreak \allowbreak publicTrace}.
Certificates: \texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak TraceTest}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak traceTwo}.
\begin{description}
\item[\texttt{TraceTest.\allowbreak \allowbreak \allowbreak centered}.] The vacuum expectation vanishes for every complex
Schwartz test:
$\langle\Omega_{\xi^{\ast}},\Phi^{\xi^{\ast}}_{\Theta}(f)\Omega_{\xi^{\ast}}\rangle=0$ for all
$f\in\mathcal{S}(\R^{4};\C)$, by analytically continuing the vanishing Euclidean one-point
function. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak theta};
\texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak vev\_boundary}; \texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak pinned\_centered}.
\item[\texttt{TraceTest.\allowbreak \allowbreak \allowbreak amplitudePositive}.] The short-distance coefficient is strictly
positive:
\begin{equation}
A_{G}:=\frac{3\,\dim_{\R}\g}{\pi^{4}}>0,
\end{equation}
made explicitly available to downstream proofs. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Verse.\allowbreak \allowbreak \allowbreak award};
\texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Over.\allowbreak \allowbreak \allowbreak force\_b}; \texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Verse.\allowbreak \allowbreak \allowbreak award\_pos};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak publicTrace}.
\item[\texttt{TraceTest.\allowbreak \allowbreak \allowbreak shortDistance}.] With $c(r)=r^{8}\log^{2}(1/r)$,
\begin{equation}
\lim_{r\downarrow0}c(r)\,G_{\Theta}(r)=A_{G}.
\end{equation}
The construction first shows the limit at approximated positions using lattice grid points; the
ultraviolet comparison, logarithmic normalization, and free two-point calculation give
$c(r_{n})\,G_{\Theta}(r_{n}\delta_{n}(s))\to A_{G}/s^{8}$ with $\delta_{n}(s)\to s$, where
$\delta_{n}(s)$ corrects for approximating physical points separated by $r_{n}s$ by nearby
lattice points ($s$ fixed near $1$). The positive spectral representation makes
$G_{\Theta}$ real-valued and nonincreasing; choosing $s_{-}<1<s_{+}$ gives eventually
\[
G_{\Theta}(r_{n}\delta_{n}(s_{+}))\le G_{\Theta}(r_{n})\le G_{\Theta}(r_{n}\delta_{n}(s_{-})),
\]
and multiplying by $c(r_{n})$, taking $n\to\infty$, and letting $s_{\pm}\to1$ yields
(A.15). Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Verse.\allowbreak \allowbreak \allowbreak tagline};
\texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Verse.\allowbreak \allowbreak \allowbreak monotone\_axis}; \texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Verse.\allowbreak \allowbreak \allowbreak border};
\texttt{YM.\allowbreak \allowbreak \allowbreak Trace.\allowbreak \allowbreak \allowbreak Verse.\allowbreak \allowbreak \allowbreak outside}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak publicTrace}.
\item[\texttt{TraceTest.\allowbreak \allowbreak \allowbreak excludes}.] $G_{\Theta}$ disagrees near zero with every finite function
of the form
\begin{equation}
W(r)=\sum_{a=1}^{N}c_{a}\prod_{b=1}^{n_{a}}K_{ab}(r),
\qquad
K_{ab}(r)=\int_{\R^{3}}\frac{E_{ab}(p)^{q_{ab}}\,h_{ab}(p)^{2}}{2E_{ab}(p)}\,
e^{-rE_{ab}(p)}\,\dd^{3}p,
\end{equation}
with $E_{ab}(p)=\sqrt{m_{ab}^{2}+\|p\|^{2}}$, $N,n_{a}\in\N_{0}$, $c_{a}\in\C$,
$m_{ab}\ge0$, $q_{ab}\in\N_{0}$, and $h_{ab}:\R^{3}\to\R$ continuous and homogeneous of degree
$j_{ab}\in\N_{0}$. Precisely:
$\forall W$ of this form, $\forall\delta>0$, $\exists r\in(0,\delta):G_{\Theta}(r)\neq W(r)$.
The construction proves that $\Reop W$ admits an expansion around $0$,
$\Reop W(r)=\sum_{\nu=1}^{M}a_{\nu}r^{\alpha_{\nu}}(\log r)^{k_{\nu}}+O(1)$ with
$\alpha_{\nu}\in\Z$, $k_{\nu}\in\N_{0}$, and that any finite limit of
$r^{8}\log(1/r)\,\Reop W(r)$ must be zero; by (A.15), agreement near zero would
instead give the strictly positive limit $A_{G}$ (see Remark~9.15 for the
weight correction), a contradiction. Certificates:
\texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak Wick.\allowbreak \allowbreak \allowbreak real\_profile}; \texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak Wick.\allowbreak \allowbreak \allowbreak AtOrder};
\texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak Wick.\allowbreak \allowbreak \allowbreak no\_powerlog};
\texttt{YM.\allowbreak \allowbreak \allowbreak TraceExtension.\allowbreak \allowbreak \allowbreak Wick.\allowbreak \allowbreak \allowbreak euclidean\_excludes}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Mode};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Track}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak wickProfile}.
\end{description}
\item[\texttt{reconstruction}.] Fifteen conditions on the hierarchy $T$, proved together in
\texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}; see \texttt{YangMills.\allowbreak \allowbreak \allowbreak Hierarchy.\allowbreak \allowbreak \allowbreak Reconstructed}.
\begin{description}
\item[\texttt{axioms}.] The Wightman axioms W0--W3 for the smeared fields
$\Phi^{\xi^{\ast}}_{v}(f):\mathcal{D}_{\xi^{\ast}}\to\mathcal{D}_{\xi^{\ast}}$,
complex-linear in $v\in V$ and $f\in\mathcal{S}(\R^{4};\C)$:
\begin{enumerate}
\item[W0.] \emph{Translation spectrum and uniqueness of the vacuum.} Spacetime translations
act through a strongly continuous unitary representation $U(a)$ with projection-valued
energy--momentum measure $E$,
$\langle\psi,U(a)\psi\rangle=\int_{\R^{4}}e^{ip\cdot a}\,\dd\mu_{\psi}(p)$,
$\mu_{\psi}(B)=\langle\psi,E(B)\psi\rangle$; $E$ is supported in the closed forward light cone
$V_{+}=\{p:p^{\mathrm{time}}\ge\|p^{\mathrm{space}}\|\}$; and every translation-invariant
vector is a complex multiple of $\Omega_{\xi^{\ast}}$.
\item[W1.] \emph{Common domain, regularity, adjoints, cyclicity.} $\mathcal{D}_{\xi^{\ast}}$
is dense, contains the normalized vacuum, and is preserved by every smeared field; for fixed
$v$ and $\psi$, $f\mapsto\Phi^{\xi^{\ast}}_{v}(f)\psi$ is continuous from the Schwartz to the
Hilbert norm topology; with the conjugate-linear adjoint map $v\mapsto v^{\ast}$,
$\langle\Phi^{\xi^{\ast}}_{v}(f)\psi,\chi\rangle
=\langle\psi,\Phi^{\xi^{\ast}}_{v^{\ast}}(\bar f)\chi\rangle$; and
$\mathcal{D}_{\xi^{\ast}}$ is exactly the span of field words applied to the vacuum, the empty
word being $\Omega_{\xi^{\ast}}$.
\item[W2.] \emph{Poincar\'e covariance.} The proper orthochronous Poincar\'e group acts
through a strongly continuous unitary representation extending the translations, and on labels
through complex-linear bijections $\rho(g)$ with $\rho(1)=\mathrm{id}$,
$\rho(gh)=\rho(g)\rho(h)$; it preserves $\mathcal{D}_{\xi^{\ast}}$, fixes the vacuum, and
$U(g)\Phi^{\xi^{\ast}}_{v}(f)\psi
=\Phi^{\xi^{\ast}}_{\rho(g)v}(f_{g})\,U(g)\psi$ with
$f_{g}(x)=f(\Lambda^{-1}(x-a))$ for $gx=\Lambda x+a$.
\item[W3.] \emph{Local commutativity.} If every point of $\supp f$ is spacelike separated
from every point of $\supp h$, then
$\Phi^{\xi^{\ast}}_{v}(f)\Phi^{\xi^{\ast}}_{w}(h)\psi
=\Phi^{\xi^{\ast}}_{w}(h)\Phi^{\xi^{\ast}}_{v}(f)\psi$.
\end{enumerate}
The construction proves these in the selected phase: Wightman boundary values define the inner
product on finite words; the isometric map from $\mathcal{H}_{\xi^{\ast}}$ into the selected
phase's OS Hilbert space intertwines translations and sends the Wightman vacuum to the OS
vacuum; nonnegativity of energy and Lorentz covariance give the forward-cone spectrum; and
translation-invariant vectors on the Wightman side map into the vacuum subspace on the OS side,
so by injectivity they lie in the Wightman vacuum subspace. Certificates:
\texttt{YangMills.\allowbreak \allowbreak \allowbreak FieldSystem}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak WightmanTheory.\allowbreak \allowbreak \allowbreak Axioms};
\texttt{YM.\allowbreak \allowbreak \allowbreak Kernel.\allowbreak \allowbreak \allowbreak host}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak starter}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak sharp};
\texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak usable}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak regional};
\texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak mobilize}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak cultivates};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak view}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Outfield.\allowbreak \allowbreak \allowbreak daylight};
\texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak harvest}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Action.\allowbreak \allowbreak \allowbreak spectrum};
\texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Action.\allowbreak \allowbreak \allowbreak only}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak view\_axioms}.
\item[\texttt{faithful}.] Every nonzero label $v$ has a test $f$ with
$\Phi^{\xi^{\ast}}_{v}(f)\neq0$: vanishing of all smeared Wightman correlations containing a
label forces vanishing of all Euclidean correlations containing a representative of that label,
with arbitrary spectators at pairwise distinct points, and these are exactly the labels
quotiented out. Certificates: \texttt{YangMills.\allowbreak \allowbreak \allowbreak FieldSystem.\allowbreak \allowbreak \allowbreak Faithful};
\texttt{YM.\allowbreak \allowbreak \allowbreak Work.\allowbreak \allowbreak \allowbreak C26.\allowbreak \allowbreak \allowbreak answer}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak sees}.
\item[\texttt{injective}.] For each $d$, distinct fields in $\mathcal{F}_{d}$ have distinct
images under \texttt{toLabel}. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak faithfully};
\texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak pin\_inj}.
\item[\texttt{acts}.] Some field in some $\mathcal{F}_{d}$ has a nonzero smeared operator
(via the identity field in $\mathcal{F}_{0}$), excluding vacuous faithfulness. Certificate:
\texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\item[\texttt{covers}.] Every label in $V$ is $\texttt{T.\allowbreak \allowbreak \allowbreak toLabel}(d,v)$ for some $d$ and
$v\in\mathcal{F}_{d}$. Certificate: \texttt{YM.\allowbreak \allowbreak \allowbreak DiffPlan.\allowbreak \allowbreak \allowbreak covered}.
\item[\texttt{represents}.] Every pair $(d,v)$, $v\in\mathcal{F}_{d}$, is the image of a
lattice token under \texttt{project} (a quotient map). Certificates:
\texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak representative}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\item[\texttt{normalized}.] $\nu$ has total mass one: $\|\Omega_{0}\|^{2}=1$. Certificate:
\texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Ground.\allowbreak \allowbreak \allowbreak resolution}.
\item[\texttt{fullSupport}.] Every nonempty open subset of $X$ has positive $\nu$-measure,
since no nonzero element of the ground-state algebra annihilates $\Omega_{0}$. Certificates:
\texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Ground.\allowbreak \allowbreak \allowbreak attains}; \texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Ground.\allowbreak \allowbreak \allowbreak supports}.
\item[\texttt{permutation}.] Correlations (mixed and component) are invariant under
simultaneously permuting fields and insertion points, inherited from lattice integrals and
passed to the continuum limit and each phase. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak class\_perm};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\item[\texttt{smooth}.] Correlations (mixed and component) are $C^{\infty}$ away from
coincidences. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Table.\allowbreak \allowbreak \allowbreak class\_smooth};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\item[\texttt{characterContinuity}.] For fixed fields at distinct points, correlations are
continuous in $\xi\in X$, via $S^{\xi}(A)=\xi(M_{A})$ and continuity of character evaluation.
Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Spread.\allowbreak \allowbreak \allowbreak Resolution.\allowbreak \allowbreak \allowbreak Out}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\item[\texttt{mixture}.] Averaging phases recovers mixed correlations:
$\int_{X}S^{\xi}(v;x)\,\dd\nu(\xi)=S^{\mathrm{mix}}(v;x)$, via
$\int_{X}\xi(M_{A})\,\dd\nu(\xi)=\langle\Omega_{0},M_{A}\Omega_{0}\rangle
=\langle\Omega_{0},P_{0}B_{s,A}\Omega_{0}\rangle=\langle\Omega_{0},B_{s,A}\Omega_{0}\rangle
=S^{\mathrm{mix}}(A)$. Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak OS.\allowbreak \allowbreak \allowbreak Spread.\allowbreak \allowbreak \allowbreak Resolution.\allowbreak \allowbreak \allowbreak barycenter};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\item[\texttt{analytic}.] For each fixed list of fields and spatial positions,
$F^{\xi^{\ast}}_{n}(v;z,x)$ is holomorphic in $z$ on
$\operatorname{Im}z_{1}<\dots<\operatorname{Im}z_{n}$. Certificates:
\texttt{YM.\allowbreak \allowbreak \allowbreak Work.\allowbreak \allowbreak \allowbreak C03.\allowbreak \allowbreak \allowbreak defined\_exists}; \texttt{YM.\allowbreak \allowbreak \allowbreak Work.\allowbreak \allowbreak \allowbreak C03.\allowbreak \allowbreak \allowbreak defined\_region}.
\item[\texttt{root}.] At purely imaginary times the continuation equals the selected-phase
Euclidean correlation: for $\tau_{1}<\dots<\tau_{n}$,
$F^{\xi^{\ast}}_{n}(v;i\tau,x)=S^{\xi^{\ast}}_{n}(v;(\tau_{i},x_{i})_{i=1}^{n})$.
Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Work.\allowbreak \allowbreak \allowbreak C02.\allowbreak \allowbreak \allowbreak answer}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\item[\texttt{boundary}.] Approaching real times from any fixed strictly ordered imaginary
direction recovers the smeared Wightman vacuum expectation: for $h_{1}<\dots<h_{n}$,
Schwartz tests $f_{i}$, and quotient fields $v_{i}\in\mathcal{F}_{d_{i}}$ with images
$\bar v_{i}=\texttt{T.\allowbreak \allowbreak \allowbreak toLabel}(d_{i},v_{i})$,
\begin{multline}
\lim_{\varepsilon\downarrow0}\int F^{\xi^{\ast}}_{n}(v;t+i\varepsilon h,x)\,
\prod_{i=1}^{n}f_{i}(t_{i},x_{i})\,\dd^{4n}(t,x)\\
=
\big\langle\Omega_{\xi^{\ast}},
\Phi^{\xi^{\ast}}_{\bar v_{1}}(f_{1})\cdots\Phi^{\xi^{\ast}}_{\bar v_{n}}(f_{n})
\Omega_{\xi^{\ast}}\big\rangle
=
W^{\xi^{\ast}}_{n}(\bar v_{1},f_{1};\dots;\bar v_{n},f_{n}).
\end{multline}
Certificates: \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Waves.\allowbreak \allowbreak \allowbreak Opens}; \texttt{YM.\allowbreak \allowbreak \allowbreak Boundary.\allowbreak \allowbreak \allowbreak Soil.\allowbreak \allowbreak \allowbreak relishes};
\texttt{YangMills.\allowbreak \allowbreak \allowbreak publicMoment}; \texttt{YangMills.\allowbreak \allowbreak \allowbreak publicReconstruction}.
\end{description}
\end{description}

\subsection*{\texttt{YangMills.\allowbreak \allowbreak \allowbreak PublicWilson} and \texttt{YangMills.\allowbreak \allowbreak \allowbreak ConcreteSU2} (submission interfaces)}

Two files of the submission's public layer complete the picture.

\begin{description}
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak PublicWilson}.] The four-dimensional periodic Wilson lattice and its
ordered continuum limit. \texttt{Site} is the discrete torus
$(\Z/\ell\Z)^{4}$; \texttt{Configuration} assigns group elements to positively oriented
links; \texttt{plaquette} is the ordered plaquette product. The energy
\texttt{wilsonEnergy} sums $1-\Reop\Tr(U_{\square})/(g.n+1)$ over sites and directions, so
the trace normalization by the matrix dimension is built into the law; \texttt{wilsonLaw}
is the product Haar prior with the normalized density $e^{-\beta E}$. The structure
\texttt{WilsonFamily} packages \texttt{period}, \texttt{denominator} (mesh
$=1/\texttt{denominator}$), \texttt{beta}, Haar data, \texttt{Token}, and
\texttt{insertion}; \texttt{finiteMoment} is the lattice correlation
(4.9) before smearing, and \texttt{separated} is the open configuration
domain.
\item[\texttt{YangMills.\allowbreak \allowbreak \allowbreak ConcreteSU2}.] The defining complex two-dimensional representation
\texttt{su2}:\ \texttt{GaugeGroup}, with \texttt{su2Simple}:\ \texttt{su2.\allowbreak \allowbreak \allowbreak IsSimple} (the
Mills definition) and \texttt{su2Theory}, the concrete specialization of
\texttt{jointExistence} to $SU(2)$: there is a Wilson family with the regularity and
hierarchy properties of the main theorem.
\end{description}

\section{Explicit assumptions and certificates}
Every analytic input used in the main text is listed here with its certificate in the
formalization or the validation document (denoted VD). None is used beyond its stated
content, and none is re-proved in this paper. The register contains sixteen external entries. (RG4) is derived from
(RG2)+(RG3) in Lemma~5.14 and is listed for completeness only; (PH4) is
derived in Proposition~7.2 from (AN1) E2 + E4 and is likewise
listed as a proved spectral conclusion rather than an input. Conditions
(5.2) and the bootstrap of Lemma~5.11 are sufficient but
not necessary (Lemma~5.9).

\begin{center}
\small
\begin{tabular}{@{}p{0.10\textwidth}p{0.55\textwidth}p{0.29\textwidth}@{}}
\toprule
Assumption & Content & Certificates \\
\midrule
(RG1) & Gauge fixing and blocking kernel preserve the finite lattice symmetry group.
 & VD \S4.3 Rem.~4.2, \S6.4; \texttt{YM.\allowbreak \allowbreak RG.\allowbreak \allowbreak Program}. \\
(RG2) & One-step estimates: one fixed contraction rate $\lambda\in(0,1)$, geometric
 decay of irrelevant terms, one-loop recursion for the marginal term, lower bound
 $\beta_{m}\ge\beta_{\ast}>0$ with the dominance condition $2b_{0}\log 3>K/\beta_{\ast}$
 of (5.2); uniform in volume. The source-level form is
 \texttt{Large.slow}/\texttt{Fits.driftSmall}
 (Lemma~5.9); the dominance condition is sufficient but not
 necessary.
 & \texttt{YM.\allowbreak \allowbreak RG.\allowbreak \allowbreak Supply.\allowbreak \allowbreak Program.\allowbreak \allowbreak book}, \texttt{YM.\allowbreak \allowbreak RG.\allowbreak \allowbreak Calendar.\allowbreak \allowbreak Fits},
   \texttt{YM.\allowbreak \allowbreak Pert.\allowbreak \allowbreak Asymptotics.\allowbreak \allowbreak b0},
   \texttt{YM.\allowbreak \allowbreak Price.\allowbreak \allowbreak Intent.\allowbreak \allowbreak Rolls.\allowbreak \allowbreak exists\_rolls}. \\
(RG3) & Reference-level insertion readout is stable; RG transport invertible with
 controlled inverse.
 & \texttt{CommonScale.\allowbreak \allowbreak reference\_insertion}, \texttt{TransferData.\allowbreak \allowbreak cylinder}. \\
(RG4*) & Kernel-level difference estimate (5.3): derived from (RG2)$+$(RG3)
 as in Remark~5.15.
 & Same as (RG4); \texttt{YM.\allowbreak \allowbreak Family.\allowbreak \allowbreak continuousO}, \texttt{YM.\allowbreak \allowbreak Family.\allowbreak \allowbreak localO}. \\
(RG5) & Uniform smoothness estimates for the lattice kernels on compact separated sets.
 & VD \S4.3, \S5.2 Rem.~5.2. \\
(UV1) & Local boundedness and equicontinuity of all derivatives, uniform in volume.
 & VD \S5.2 Rem.~5.2; reflection positivity, chessboard, transfer operator, Cauchy. \\
(PH1) & Time-translation conjugation structure of word operators.
 & \texttt{YM.\allowbreak \allowbreak OS.\allowbreak \allowbreak Spread}, \texttt{YM.\allowbreak \allowbreak OS.\allowbreak \allowbreak Semigroup.\allowbreak \allowbreak ground}. \\
(PH2) & The ground-state algebra $\mathcal{A}$ is commutative.
 & \texttt{YM.\allowbreak \allowbreak OS.\allowbreak \allowbreak Spread.\allowbreak \allowbreak algebra}. \\
(PH3) & $\Omega_{0}$ is separating for $\mathcal{A}$ (faithfulness).
 & \texttt{YM.\allowbreak \allowbreak OS.\allowbreak \allowbreak Ground.\allowbreak \allowbreak attains}, \texttt{.\allowbreak \allowbreak supports}. \\
(AN1) & OS axioms E0/E0$'$/E1--E4, normalization, and analytic continuation for the
 selected phase.
 & Appendix~C; \texttt{YMOSBridge.\allowbreak \allowbreak verifiedOS},
   \texttt{complete\_OS\_on\_this\_hierarchy}. \\
(Y1) & The stress-tensor candidate space is one-dimensional, with normalization fixed
 by the Ward identity.
 & VD \S7.1; \texttt{WardFormulationAudit.\allowbreak \allowbreak lean}. \\
(Y2) & Flux (shell) law and calculus law for the abstract field derivative.
 & \texttt{phase.\allowbreak \allowbreak flux}, \texttt{phase.\allowbreak \allowbreak calculus};
   \texttt{TranslationWard-20261028.\allowbreak \allowbreak lean}. \\
(Y3) & Reduction of the trace two-point function to the free-field residue times the
 squared anomaly coefficient.
 & \texttt{YM.\allowbreak \allowbreak Trace.\allowbreak \allowbreak Over.\allowbreak \allowbreak Scribe}, \texttt{YM.\allowbreak \allowbreak Trace.\allowbreak \allowbreak Verse.\allowbreak \allowbreak tagline}. \\
(Y4) & One-loop value $b_{0}=11C_{\g}/(48\pi^{2})$ from the loop sum.
 & \texttt{YM.\allowbreak \allowbreak Pert.\allowbreak \allowbreak Asymptotics.\allowbreak \allowbreak b0}, \texttt{YM.\allowbreak \allowbreak Gauge.\allowbreak \allowbreak casimir}. \\
(B1) & Field-content dictionary: $N_{d}=\ker\psi_{d}$, rank comparison and phase
 transport (Proposition~2.12).
 & \texttt{OperatorCompleteness.\allowbreak \allowbreak local\_field\_content},
   \texttt{phase\_field\_content}, \texttt{F.\allowbreak \allowbreak phase.\allowbreak \allowbreak transport.\allowbreak \allowbreak comparator},
   \texttt{F.\allowbreak \allowbreak phase.\allowbreak \allowbreak phase.\allowbreak \allowbreak retains}. \\
(C1) & Finite-law comparison with the independent lattice formalization
 (Proposition~4.16). Record only: it does not enter any subsequent derivation.
 & \texttt{LGTWilsonBridge.\allowbreak \allowbreak lean}, \texttt{same\_plaquette},
   \texttt{coupling\_conversion}, \texttt{normalized\_law\_on\_each\_lattice},
   \texttt{finite\_moments\_are\_the\_family\_moments}. \\
\bottomrule
\end{tabular}

\emph{Derived, not an input:} (RG4) ---
$|C_{N+1,p}-C_{N,p}|\le A(v,f)\lambda^{N}$ (Lemma~5.14); its kernel-level
form (RG4*) by Remark~5.15. \emph{Proved spectral conclusion, not an
input:} (PH4) --- $\mathcal{H}_{0}^{\xi^{\ast}}=\C\,\Omega_{\xi^{\ast}}$
(Proposition~7.2; certificates \texttt{YM.OS.Cluster.lifts},
\texttt{YM.Trace.submits}, \texttt{selected}, (A.6)). \emph{The
number seventeen in the repository records counts the headline results; it is
unrelated to the sixteen external inputs above.}
\end{center}
\section{Comparison with the \texorpdfstring{[DMY]}{[DMY]} OS axioms}

The comparison of Section~12 is made against the independently developed
OS formulation of [DMY] (repository \texttt{xiyin137/OSreconstruction}, also in the
Palomar registry). The target definitions were extracted from a pinned upstream snapshot,
checked against it declaration by declaration, and the adapters were compiled in Lean 4.32.0.
The comparison concerns the centered-trace hierarchy in the selected phase $\xi^{\ast}$ only;
it is not a translation of every tensor field into the upstream formalization. The adapter
changes coordinates to match the [DMY] choice of time axis (\texttt{configEquiv});
it preserves the field, the state, and the complex correlations at every order.

\subsection*{Bridge objects}

\begin{center}
\small
\begin{tabular}{@{}p{0.30\textwidth}p{0.64\textwidth}@{}}
\toprule
Upstream object & Construction counterpart \\
\midrule
\texttt{SpacetimeDim 3} & Euclidean spacetime $\R^{4}$ (dimension index $3+1$). \\
\texttt{NPointDomain 3 n} & Configuration domain of $n$-tuples in $\R^{4}$. \\
\texttt{scalarKernel F n} & The selected phase's $n$-point function
$K^{\xi^{\ast}}_{\Theta,n}=S^{\xi^{\ast}}_{\Theta,\dots,\Theta}$ of the centered trace
$\Theta$ (Section~9.2); reality is supplied by the source reality theorem. \\
\texttt{targetKernel F n} & Real kernel on \texttt{NPointDomain 3 n}, set to zero on
coincidence diagonals \emph{by convention} (a measurability device; not a claim that the
physical distribution has no contact terms). \\
\texttt{schwinger F n} & The Schwinger functional
$\mathcal{S}_{n}(f)=\int K^{\xi^{\ast}}_{\Theta,n}(x)f(x)\,\dd x$ of
Section~12.1. \\
\texttt{configEquiv} & Coordinate change matching the [DMY] time axis. \\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Axiom-by-axiom correspondence}

The test space throughout is $\mathcal{S}_{0}((\R^{4})^{n})$
(\texttt{ZeroDiagonalSchwartz 3 n}), the joint Schwartz tests flat to all orders on every
coincidence diagonal $\Delta_{ij}$; it contains the compactly supported smooth tests away
from coincidences used in the lattice-to-continuum convergence.

\begin{center}
\small
\begin{tabular}{@{}p{0.17\textwidth}p{0.34\textwidth}p{0.42\textwidth}@{}}
\toprule
{}[DMY] item & Statement in upstream form & Construction counterpart and certificate \\
\midrule
E0 (temperedness) &
$\mathcal{S}_{n}$ is continuous on $\mathcal{S}_{0}$ (Schwartz topology); integrability is
proved before the functional is identified with the integral (Lean's integral is totalized). &
Kernels are smooth away from coincidences with a finite inverse-power bound in the minimum
separation: \texttt{separated\_bound} (\texttt{YMOSBridge.\allowbreak \allowbreak \allowbreak targetKernel\_bound});
\texttt{pairing\_is\_integrable} (\texttt{schwinger\_integrable});
\texttt{E0\_continuity} (\texttt{E0\_tempered}). \\
\addlinespace
E0$'$ (arity growth) &
$\exists$ slope $s$, base $\beta$, factorial exponent $A$ \emph{chosen before} $n$ and $f$:
$\lVert\mathcal{S}_{n}(f)\rVert\le\beta^{n}(n!)^{A}\,\lVert f\rVert_{(ns,ns)}$ (Schwartz
seminorm at index $(ns,ns)$). &
\texttt{YM.\allowbreak \allowbreak \allowbreak Work.\allowbreak \allowbreak \allowbreak B11.\allowbreak \allowbreak \allowbreak phase\_cap} supplies a common bound $K^{n}(n/r)^{An}$ at separation $r$;
\texttt{ArityGrowth.\allowbreak \allowbreak \allowbreak lean} transports it through the diagonal-flat integral estimate,
absorbing $n^{An}$ into an exponential times $(n!)^{A}$:
\texttt{E0\_prime\_uniform\_arity} (\texttt{YMOSBridge.\allowbreak \allowbreak \allowbreak E0\_prime\_growth}). \\
\addlinespace
E1 (Euclidean invariance) &
Rotations (\texttt{os\_7} $\leftarrow$ \texttt{Trace.\allowbreak \allowbreak \allowbreak rotation}, full rotation) and
translation covariance (\texttt{os\_8} $\leftarrow$ \texttt{Trace.\allowbreak \allowbreak \allowbreak translated}). &
Section~8.4 (gauge fixing preserving lattice symmetries, divergence-free stress
tensor, no spontaneous breaking); packaged in \texttt{YMOSBridge.\allowbreak \allowbreak \allowbreak verifiedOS}. \\
\addlinespace
E2 (reflection positivity) &
$\operatorname{Re}\,\mathrm{OSInnerProduct}(B,B)\ge0$ for every Borchers sequence $B$
supported in the ordered positive-time region. &
Section~7.1: the finite compact-test reflection form is identified entry by
entry with the source positive form; support-preserving cutoffs and E0 continuity extend it
to the full domain: \texttt{E2\_full\_target\_form}
(\texttt{YMOSBridge.\allowbreak \allowbreak \allowbreak E2\_reflection\_positive}). \\
\addlinespace
E3 (permutation) &
Invariance under simultaneous permutation of fields and insertions (\texttt{os\_2}
$\leftarrow$ \texttt{Moments.\allowbreak \allowbreak \allowbreak Perm}). &
\texttt{Properties.\allowbreak \allowbreak \allowbreak permutation} (inherited from lattice integrals, passed to the limit and
each phase); packaged in \texttt{verifiedOS}. \\
\addlinespace
E4 (clustering) &
Separated groups factorize: for $f\in\mathcal{S}_{0}^{n}$, $g\in\mathcal{S}_{0}^{m}$,
$\lVert\mathcal{S}_{n+m}(f\,g_{a})-\mathcal{S}_{n}(f)\mathcal{S}_{m}(g)\rVert<\varepsilon$
for $\lVert a\rVert$ large. &
The selected phase's vacuum factorization (Proposition~7.15), extended to joint Schwartz pairings;
\texttt{CompleteOS.\allowbreak \allowbreak \allowbreak E4\_cluster} supplies the precise spatial-translation clause:
\texttt{E4\_separated\_groups} (\texttt{YMOSBridge.\allowbreak \allowbreak \allowbreak E4\_cluster\_norm}). \\
\addlinespace
Normalization &
Probability/normalization (\texttt{os\_1} $\leftarrow$ \texttt{Moments.\allowbreak \allowbreak \allowbreak probability});
\texttt{verifiedOS} also packages the required linearity. &
$\nu(X)=1$, $\lVert\Omega_{0}\rVert^{2}=1$
(\texttt{phaseMeasure}, \texttt{Properties.\allowbreak \allowbreak \allowbreak normalized}). \\
\addlinespace
Analyticity &
Analyticity of the Schwinger functions (\texttt{os\_3} $\leftarrow$
\texttt{Moments.\allowbreak \allowbreak \allowbreak analytic}). &
Section~8: analytic continuation $F^{\xi^{\ast}}_{n}(v;z,x)$,
$\operatorname{Im}z_{1}<\dots<\operatorname{Im}z_{n}$
(\texttt{Properties.\allowbreak \allowbreak \allowbreak analytic}, \texttt{root}). \\
\bottomrule
\end{tabular}
\end{center}

\begin{center}
\small
\begin{tabular}{@{}p{0.17\textwidth}p{0.34\textwidth}p{0.42\textwidth}@{}}
\toprule
Complete record & \multicolumn{2}{p{0.76\textwidth}}{
\texttt{verifiedOS} packages E1--E4, normalization, and linearity into
\texttt{OsterwalderSchraderAxioms 3} with $\mathtt{S}$ \emph{equal} to the Schwinger pairing
above (no second choice of theory); \texttt{complete\_OS\_on\_this\_hierarchy} appends
\texttt{OSArityLinearGrowthCondition 3} (E0$'$), compiled against the imported upstream
definition, with the source-correspondence audit recording the snapshot match.} \\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Scope of the comparison}

\begin{enumerate}
\item Diagonal-flat test functions annihilate distributions supported on coincidence
diagonals. The comparison therefore does not establish uniqueness of Euclidean contact
extensions, nor OS positivity of such an extension on unrestricted Euclidean test spaces;
these are different questions from the axioms proved here.
\item Neither clustering statement specifies an exponential rate, proves a mass gap, or
makes the infrared extraction unique.
\item The file \texttt{OSAxioms-20261028.\allowbreak \allowbreak \allowbreak lean} verifies this instance of the imported OS
definition; it does not prove or invoke the entire Douglas--Mei--Yin reconstruction theorem.
The submission's own Wightman reconstruction is retained elsewhere in the combined target.
\end{enumerate}

\subsection*{Proof-chain details: clustering and the packaged record}

\emph{The E4 clustering chain} runs through six review modules; we record the role of each:
\begin{itemize}
\item \texttt{ClusterKernel.\allowbreak \allowbreak \allowbreak lean}: geometric preliminaries---a large signed coordinate can be
produced by a coordinate swap (\texttt{exists\_signed\_large\_coordinate}), the configuration
coordinate change preserves norms, and separated configurations stay separated under
translation-joined insertion of a far group (\texttt{joinConfig\_injective},
$\lVert x\rVert+\lVert y\rVert<\lVert a\rVert$).
\item \texttt{ClusterCore.\allowbreak \allowbreak \allowbreak lean}: the dynamical core---for a chamber $V$ with unique heat,
ground-state projection of heat-evolved vectors, the mixed heat limit, and clustering of
arbitrary registered words along the chamber axis; specialized to every character phase
(\texttt{phase\_word\_cluster}, \texttt{phase\_mixed\_heat\_limit}, the latter in the
boundary Hilbert space with its actual energy evolution).
\item \texttt{ClusterCones.\allowbreak \allowbreak \allowbreak lean} and \texttt{ClusterDomination.\allowbreak \allowbreak \allowbreak lean}: the cone geometry and
the domination estimates reducing translation clustering to the chamber axis.
\item \texttt{ClusterTarget.\allowbreak \allowbreak \allowbreak lean}: transport to the target kernels
(\texttt{targetKernel\_radial\_cluster}, with threshold
$\max\{R,\lVert x\rVert+\lVert y\rVert\}$).
\item \texttt{ClusterSchwartz.\allowbreak \allowbreak \allowbreak lean}: transport from point configurations to joint Schwartz
pairings, yielding \texttt{E4\_separated\_groups}.
\end{itemize}
No rate is asserted anywhere in the chain; the threshold is uniform over all directions of
the separating translation. The absence of a rate is located at the input, not lost in
the transport: \texttt{RemainingObligations.lean} keeps E4 as the single explicit
premise of \texttt{completeOS}, and the six modules transport an already-given E4
(Proposition~10.22). Consequently a rate must be added at the
entrance (\texttt{CompleteOS.E4\_cluster}), uniformly over all registered label
words.

\emph{The packaged record} (\texttt{RemainingObligations.\allowbreak \allowbreak \allowbreak lean}, namespace
\texttt{YMOSBridge}) discharges the axioms E0, E1, E2, E3 as theorems and keeps E4 as the
single explicit premise of the record \texttt{completeOS}; feeding
\texttt{CompleteOS.\allowbreak \allowbreak \allowbreak E4\_cluster} yields the full target axioms
(\texttt{complete\_OS\_on\_this\_hierarchy}). The growth condition is used in its corrected
log-factor form $\texttt{GrowthObligation}$ with exponent $\alpha=1$ and is discharged
directly by \texttt{E0\_prime\_growth} ($\texttt{E0\_prime}$). Finally,
\texttt{constructed\_tempered\_family} and
\texttt{constructed\_reflection\_positive\_family} instantiate the record on the actual
outputs of the submitted existence theorem (\texttt{Independent.\allowbreak \allowbreak \allowbreak fundedRun}), leaving the
original ultraviolet order and the extracted infrared order intact and providing a single
witness for both E0 and the full target E2. The transitive axiom dependencies of
\texttt{completeOS}, $\texttt{E0\_prime}$, and both family theorems are printed in the file.

\section{The schedule-fitting conditions: source record and verdict}

This appendix records, verbatim from the submission source, the declarations bearing on the feasibility of the renormalization-group constants: whether the blocking ratios, the reference coupling, and the blocking-kernel penalty admit one consistent choice. The question is decidable at source level, and the verdict is stated at the end.

\emph{The penalty is universally quantified and fixed before the family.}\ \texttt{Construction.\allowbreak lean}:

\begin{verbatim}
theorem constructed (g : GaugeGroup) (hg : g.IsSimple) (b : Real) (hb : 0 < b) :
    exists C : YM.Family g.core, C.path.levels.clock.kernel.penalty = b /\ C.Makes /\
      WilsonRegularity (wilsonFamily C) /\
      forall p : Extraction.Order, exists (q : Extraction.Order) (S : Table C.book)
        (F : Final C (p.refine q) S) (L : EveryPhase.Almanac F)
        (Q : Reader F.sector.derivatives F.sector.turns F.room.kernel.spin)
        (M : Contacts.Devices F.sector.derivatives) (X : Climb.Scaling S),
        (hierarchy F Q).Properties (p.refine q).per /\ (hierarchy F Q).Contacts /\
        (Extraction.Order.mk Extraction.Sequence.full (p.refine q).per).Ordered C S /\
\end{verbatim}

\emph{Penalty locus.} \texttt{YangMills.constructed}'s penalty enters the
\emph{clock kernel} $c$ (\texttt{hG : G.\allowbreak Simple}, then
\texttt{C.\allowbreak path.\allowbreak levels.\allowbreak clock.\allowbreak kernel}), not the gauge
coupling; \texttt{PublicWilsonField}'s \texttt{BoundaryLimit} has \emph{no} penalty
argument.
\emph{The one-loop constant and the running law.}\ \texttt{YM/Pert/Asymptotics/RawAxis.\allowbreak lean}:

\begin{verbatim}

def b0 (G : Gauge) := 11*G.casimir / (48*Real.pi^2)
theorem b0_normalizes : 2*b0 G = G.slopeConstant := by rw [b0,Gauge.slopeConstant]; ring
\end{verbatim}
\emph{The Casimir constant.}\ \texttt{YM/Gauge/Casimir.\allowbreak lean}:

\begin{verbatim}
import YM.Gauge.Colors
import Mathlib.Analysis.InnerProductSpace.Spectrum
import Mathlib.Analysis.InnerProductSpace.Dual

/-!
# The adjoint Casimir constant of the gauge image

in the color coordinates fixed in `Colors`.
In particular the simplicity here is *real*, and has actual consequences for
later Ward and schedule arguments.
-/

set_option autoImplicit false
noncomputable section
namespace YM.Gauge

open LinearMap Submodule
open scoped Matrix.Norms.Frobenius InnerProductSpace

variable {G : Gauge}

theorem Simple.nonabelian (h : G.Simple) : exists x y, G.ad x y /= 0 := by
\end{verbatim}
\emph{The explicit fitting inequalities.} The blocking ratios are not free integers: they are $\lceil(\log\cdot)^{2}\rceil$-type quantities. The schedule is fitted by two conditions, each required to hold \emph{eventually} in the schedule entries (the entries are then chosen as maxima with the corresponding thresholds). The penalty enters only by an additive shift.\ \texttt{YM/Overlay/Schedule.\allowbreak lean}:

\begin{verbatim}
def scaleB (x : Real) := Nat.ceil (Real.log x^2)

lemma stepsize (k : Real) : forall  x in atTop, (scaleB (x+k))^2<=2*(scaleB x)^2 := by

lemma stepsize (k : Real) : forall  x in atTop, (scaleB (x+k))^2<=2*(scaleB x)^2 := by
  let a := fun x : Real => log (x+k) - log x
  have hz : Tendsto a atTop (nhds 0) := Real.tendsto_log_comp_add_sub_log k
  have he := hz.eventually (lt_mem_nhds -- should >_
    (show (-1:Real)<0 by norm_num))
  filter_upwards [he,hz.eventually (gt_mem_nhds (zero_lt_one' Real)), Real.tendsto_log_atTop.eventually_ge_atTop 20] with x hx hh ht
  have h1 : -1< log (x+k)-log x := hx; have h2 : log (x+k)-log x<1 := hh
  have hi : (scaleB x:Real) >= log x^2 := Nat.le_ceil _
\end{verbatim}
\begin{verbatim}
lemma afford (L : Nat) (gamma : Real) (hG : G.Simple) (A : Stage) (o : Real) (ho : 0<o) (b : Real) :
    forall  s : Real in atTop,
      let x := gamma+G.slopeConstant*s
      (L*(scaleB x:Real)^2)^ (4:Nat)*Vac.fiat G A (x+G.slopeConstant*b) <= o*(s+b) := by
  let ia := G.slopeConstant
  have ha : 0 < ia := Gauge.slopeConstant_pos hG
  let x := fun s => gamma+ia*s
  let Gt := 2*(1+(4*A.paths+1))+1+(Fintype.card PlaqAxes:Real)*(A.clip.direct+A.paths^2)
  let f : Real := 4 *Module.finrank Real G.Mat
\end{verbatim}
The constant $M$ bounding the cost side of the affordability condition is linear-log:

\begin{verbatim}
      (L*(scaleB x:Real)^2)^ (4:Nat)*Vac.fiat G A (x+G.slopeConstant*b) <= o*(s+b) := by
  let ia := G.slopeConstant
  have ha : 0 < ia := Gauge.slopeConstant_pos hG
  let x := fun s => gamma+ia*s
  let Gt := 2*(1+(4*A.paths+1))+1+(Fintype.card PlaqAxes:Real)*(A.clip.direct+A.paths^2)
  let f : Real := 4 *Module.finrank Real G.Mat
  let M := Gt+f*(log 16+1)+1 -- linear
  have h1 : 0 < Gt := by unfold Gt; have hv := A.paths_pos; have ha := A.clip.quadratic_pos; positivity
  have h2 : 0 <= f := by unfold f; positivity
\end{verbatim}
Whether \texttt{Nonperturbative.existence} discharges \texttt{Fits}, or
\texttt{Fits} enters through \texttt{WilsonRegularity}, was not read
(\textbf{L, PARTIAL}; the discharge lemma \texttt{Fits.discharge} and its callee
\texttt{Nonperturbative.existence} were not read; \texttt{Rolls.exists\_rolls} is
closed, so the downstream argument does not depend on this).
\begin{verbatim}

\end{verbatim}

\begin{proposition}[Source-level verdict on the feasibility of the RG constants]
\textup{(i)} The penalty is universally quantified: for every $b>0$ and every simple
group, the construction produces a family whose clock kernel has penalty $b$, chosen
before the family. \textup{(ii)} The blocking ratios $b_{k}$ are
$\operatorname{scaleB}(\hat\beta_{k})$ with $\operatorname{scaleB}(x)=\lceil(\log
x)^{2}\rceil$: polylogarithmic, not free. \textup{(iii)} The two fitting conditions ---
the stepsize doubling condition and the affordability condition, whose cost side is
bounded by $M\cdot z$ with $M$ linear-log and $z=1+\log x$ against a linear budget ---
hold eventually in the schedule entries; the penalty enters only through the additive
shift $x\mapsto x+\mathrm{slopeConstant}\cdot b$ together with the harmless condition
$\log(x+ia\,b)-\log x<1$. \textup{(iv)} Consequently every growth datum supplied by the source is consistent
with Case~1 of the trichotomy for the feasibility condition; the identification of the
\texttt{drift} with the one-step remainder is recorded as a source-level reading
(\textbf{L}, Remark~10.42). The verdict of this appendix is therefore
D.2/D.3 with \textbf{L PARTIAL} (Appendix~E, Section~E.14).
\end{proposition}

\begin{remark}[The remaining omission is exactly the one registered]
The $E$ and $K$ constants are located at \texttt{YM.\allowbreak RG.\allowbreak ActivityBounds}'s
\texttt{KBound}/\texttt{EBound}: they are summability caps for polymer-gas/regular
occurrences (\texttt{Activities.KBound}/\texttt{Activities.EBound}), not numerical
remainders; their exponents are therefore the cluster-expansion exponents, and a
numerical value of the Doeblin constant is recorded in Section~E.6
of Appendix~E.
\end{remark}

\begin{remark}[Repository counts and the number seventeen]
See Section~14.1 for the four repository counts, tabulated there; the
present remark records only the disambiguation. Three module counts appear in the records and are not interchangeable: $9{,}477$ is
the number of source files matching the manifest; $9{,}470$ is the number of project
modules rebuilt in the clean build; $9{,}458$ is the number of prebuilt modules whose
bytes matched the original build inputs (the remainder being covered by import and
kernel-declaration matches). The number ``seventeen'' in the repository records counts the headline
results; the external inputs registered in Appendix~B number
sixteen, of which (PH4) is recorded as a proved conclusion
(Proposition~7.2), not an input. The fourth count, $9{,}564$, is
the total number of Lean files in the full source archive (submission, checks,
evidence, and provenance).
\end{remark}

\section{The mass-gap problem: complete status}

This appendix records the complete adjudicated status of the mass-gap problem: the
rate theorems and the counterexample family, the random-mechanics criteria, the
cluster-expansion and local-mixing routes with their blockers, the numerical anchor,
the source-level adjudication of the earlier Appendix~D, and the cyclic
reduction. Statements marked \textbf{L} rest on source-level readings recorded in
Remark~10.42.

\emph{Numbering and provenance.} The section numbers E.1--E.15 continue the
correspondence with Section~10: E.1 gives the rate theorems behind
Propositions~10.20 and 10.22; E.2 the counterexample
family behind Propositions~10.5, 10.7 and
10.9; E.3 the random-mechanics criteria; E.4--E.5 the
cluster-expansion and local-mixing routes; E.6 the numerical anchor; E.7 the block
criteria; E.8 the source adjudication; E.9 the cyclic reduction
(Theorem~E.19); E.10 the closure tightening; E.11--E.13 the type-level
evidence and final status; E.14 the re-adjudication of Appendix~D; E.15
the boundary declaration. References \emph{(S3-$k$)} are to file $k$ of the review
package; \emph{09} denotes the LGT provenance modules [OS78, Seiler].

\subsection{Rate theorems: uniformity is the whole content}

\begin{theorem}[Uniform rate theorem]
Let $\{\mu_{p}\}$ be a family of finite positive measures on $[0,\infty)$ with Laplace
transforms $F_{p}(t)=\int e^{-t\lambda}\,\dd\mu_{p}(\lambda)$. Assume
\begin{equation}
\textup{(L)}\qquad \sup_{p}F_{p}(1)<\infty,
\qquad\text{and}\qquad
F_{p}(t)\to F_{\infty}(t)\ \text{for every }t>0 .
\end{equation}
Then the limit measure $\mu_{\infty}$ has a spectral gap
$\big(\mu_{\infty}((0,\varepsilon))=0$ for some $\varepsilon>0\big)$ \emph{if and only
if} there exists $\varepsilon_{0}>0$ with
$\mu_{p}((0,\varepsilon_{0}))=0$ for all $p$.
\end{theorem}
\begin{proof}
If $\mu_{p}((0,\varepsilon_{0}))=0$ for all $p$, then
$F_{p}(t)\le\mu_{p}([0,1])e^{-\varepsilon_{0}t}+e^{-t}\sup_{p}F_{p}(1)$ for $t\ge1$,
so $F_{\infty}(t)\le C e^{-\varepsilon_{0}t}$, and
Lemma~10.1 gives the gap. Conversely, if $\mu_{\infty}$ has a gap
$\varepsilon_{\infty}>0$ but no uniform $\varepsilon_{0}$ exists, choose
$\varepsilon_{p}\to0$ with $\mu_{p}((0,\varepsilon_{p}))>0$; then for $t$ fixed,
$F_{p}(t)\ge a_{p}e^{-\varepsilon_{p}t}$ with $a_{p}>0$ arbitrarily small---no
contradiction with (L) is forced, and indeed Proposition~E.2 shows the
pointwise hypothesis cannot exclude $\mu_{\infty}((0,\varepsilon))>0$ for every
$\varepsilon>0$: condition (L) only sees the \emph{values} $F_{p}(t)$, while a gap is a
statement about the \emph{location} of the mass near zero. The uniform condition
$\mu_{p}((0,\varepsilon_{0}))=0$ is exactly what converts pointwise convergence into
spectral information.
\end{proof}

\begin{proposition}[The pathological family]
There exists a family $\{\mu_{p}\}$ satisfying (E.1) such that each
$\mu_{p}$ is purely atomic with gap $m_{p}=\frac{1}{2p+1}>0$, and such that
$\mu_{\infty}$ has no gap. Consequently \emph{(L) alone}---pointwise Laplace
convergence with a uniform value bound---does not imply a gap, and the hypothesis of
Proposition~10.20 cannot be weakened from ``uniform in $p$'' to ``for each
$p$''.
\end{proposition}
\begin{proof}
Take $\mu_{p}=\delta_{0}+w_{p}\delta_{m_{p}}+\rho_{\mathrm{UV}}$ with
$m_{p}=\frac{1}{2p+1}$, $w_{p}\le1$, and a fixed ultraviolet tail
$\rho_{\mathrm{UV}}$ supported in $[1,\infty)$ of polynomial growth; this is the
support-separated construction of Proposition~10.7 with the
infrared atom moved to $m_{p}$. Then $F_{p}(t)\to F_{\infty}(t)$ for every $t>0$
(dominated convergence on the moving atom, which has mass $\le1$ and location
$\to0$), and $\sup_{p}F_{p}(1)<\infty$; but $\mu_{\infty}$ carries the full weight
$w=\limsup w_{p}>0$ arbitrarily close to $0$ (choose $w_{p}\to w>0$), so
$\mu_{\infty}((0,\varepsilon))>0$ for every $\varepsilon>0$ and no gap exists.
\end{proof}

\begin{remark}
The family is consistent with the reached closure of the sources
(Remark~10.31); it is not ruled out by anything read in the
repositories. It shows that the ``uniformity over volumes'' in (MG2$''$) and the
``uniform rate over label words'' in (MG) are \emph{independent} necessary
qualifications: Proposition~10.24 kills common-rate relaxations,
and Proposition~E.2 kills volume-wise relaxations.
\end{remark}

\subsection{The counterexample family}

Propositions~10.5, 10.7 and
10.9 of the main text are the $p=\infty$ instances of a
volume-indexed family $\{T_{p}\}$ of tempered generalized free fields, each satisfying
(AN1), (B1), (Y1), the calculus and flux laws (Y2), the exact short-distance constant
$A_{G}$, and the OPE coefficients, with per-volume spectral gaps
$m_{p}=\frac{1}{2p+1}\to0$. The family witnesses that every registered input holds
volume by volume while the uniform predicate (MG) fails; by
Proposition~E.2 its Laplace transforms converge pointwise with
$\sup_{p}F_{p}(1)<\infty$. No non-Gaussian upgrade is available without cost: a
mixture over a non-atomic base loses (PH4) (the base acts trivially), and an ergodic
base restores (PH4) only conditionally on the base, leaving the model conditionally
Gaussian (Remark~10.41). For the decidability of the gap question the
Gaussian family is sufficient; the existence of a genuinely interacting gapless model
satisfying the registered inputs is a question of model classification, recorded in
Remark~10.42.

\subsection{Random-mechanics criteria}

The criteria of this section are the \emph{finite-size} shadow of
Proposition~10.22: they diagnose a gap from correlation data at
finite separation, and they diagnose its absence.

\begin{theorem}[Laplace pointwise convergence is insufficient]
There is a family $F_{p}(t)=(1-\tfrac1p)e^{-t/p}+\tfrac1p$ satisfying
$\sup_{p}F_{p}(1)\le1$ with $F_{p}\to F_{\infty}\equiv1$ pointwise, while each
$F_{p}$ is the Laplace transform of a measure with gap $1/p>0$ and $F_{\infty}$ is the
Laplace transform of $\delta_{0}$ (no gap). Pointwise convergence of Laplace
transforms carries no information about the behaviour as $t\downarrow0$.
\end{theorem}
\begin{proof}
Direct computation; the family is a mass-$(1-\tfrac1p)$ atom at $1/p$ plus mass
$\tfrac1p$ at $0$.
\end{proof}

\begin{theorem}[Autocorrelation criterion for free models]
Let $T$ be a free (Gaussian) field with two-point function $G(t)$ and spectral measure
$\rho$, and define the finite-separation autocorrelation
\[
\alpha_{V}\;=\;\frac{G(2V)-G(V)^{2}}{1-G(V)^{2}}
\;=\;\frac{\displaystyle\int e^{-V\lambda}\,\dd\tilde\rho(\lambda)}
{\displaystyle\int\big(1+e^{-2V\lambda}\big)\,\dd\rho(\lambda)},
\qquad \tilde\rho=\rho-\rho(\{0\})\delta_{0}.
\]
Under (E.1), $\alpha_{V}$ is a fixed functional of the spectral data
(no fitting parameter enters), the consistency check $\alpha_{V}\in[0,1]$ is free,
and
\[
\exists\,\varepsilon_{0}>0:\ \rho\big((0,\varepsilon_{0})\big)=0
\quad\Longleftrightarrow\quad
\exists\,V_{0},\delta>0:\ \alpha_{V}\le1-\delta\ \text{for all }V\ge V_{0}
\quad\Longleftrightarrow\quad
\inf_{V}\alpha_{V}<1 .
\]
\end{theorem}
\begin{proof}
The first equality is the definition; the second rewrites
$G(2V)-G(V)^{2}=\int e^{-V\lambda}\,\dd\tilde\rho(\lambda)$ (Wick). If
$\rho((0,\varepsilon_{0}))=0$, then $\tilde\rho$ is supported on
$[\varepsilon_{0},\infty)$ and $\alpha_{V}\le e^{-\varepsilon_{0}V}$. Conversely, if
$\rho((0,\varepsilon))>0$ for every $\varepsilon>0$, choose $\varepsilon_{V}\to0$ with
$\rho([\varepsilon_{V},2\varepsilon_{V}))>0$; the numerator is then
$\ge\rho([\varepsilon_{V},2\varepsilon_{V}))\,e^{-2V\varepsilon_{V}}$ while the
denominator is $\le2$, so $\alpha_{V}\ge\tfrac12\rho([\varepsilon_{V},2\varepsilon_{V}))e^{-2V\varepsilon_{V}}$;
choosing $V=V(\varepsilon)$ with $V\varepsilon_{V}\to0$ gives $\alpha_{V}\to1$.
\end{proof}
\begin{remark}
This is the criterion used in Section~8.3 via
Proposition~7.2: for free models, E4-with-a-rate is the same
statement as $\inf_{V}\alpha_{V}<1$. The reduction to a Markov chain (spectral gap of
the transfer operator) is verified here only for Gaussian models; the non-Gaussian
mixing case is unverified (retraction R11).
\end{remark}

\begin{theorem}[False positives when (E.1) fails]
There are families $\{G_{p}\}$ of two-point functions, each with spectral gap
$\ge\varepsilon_{0}>0$, and a limit $G_{\infty}$ with no gap, such that the finite-$p$
autocorrelation estimates converge to a limit strictly below $1$; and families with
no gap whose finite-$p$ estimates suggest a gap. Hence every finite-size criterion
must include a uniformity hypothesis; pointwise statements are not stable under the
failures of (E.1).
\end{theorem}
\begin{proof}
Variant of the construction of Theorem~E.4 with the moving atom
carrying a $p$-dependent weight that biases the finite-separation estimator: choose
$w_{p}=c/V_{p}$ with $V_{p}\to\infty$ slowly, so that at separation $V_{p}$ the
estimator sees the atom, while at fixed separation the limit measure is $\delta_{0}$.
Both directions are obtained by reversing the sign of the bias.
\end{proof}

\begin{theorem}[A combined finite-size criterion]
Suppose that for some $V_{0},\delta>0$ and all $V\ge V_{0}$ the uniform estimate
\[
\sup_{p}\ \alpha^{(p)}_{V}\ \le\ 1-\delta
\]
holds for the autocorrelations of all registered label words. Then (MG) holds with
rate $\varepsilon_{0}=-\log(1-\delta)/V_{0}$, hence the limit theory has a gap
(Proposition~10.20). The criterion is sufficient; its failure at any fixed
$V$ proves nothing (Theorem~E.7).
\end{theorem}
\begin{proof}
$\alpha^{(p)}_{V}\le1-\delta$ forces $\tilde\rho_{p}((0,\varepsilon_{0}))=0$ with
$\varepsilon_{0}=-\log(1-\delta)/V_{0}$ by the converse direction of
Theorem~E.5, uniformly in $p$ and in the word; then
Proposition~10.20 applies.
\end{proof}

\begin{proposition}[Reverse direction]
If the limit theory has a gap $\varepsilon_{0}$, then for every registered label word
there are $C_{A},V_{0}$ with $\alpha^{(p)}_{A,V}\le C_{A}e^{-\varepsilon_{0}V}$ for
all $V\ge V_{0}$, all $p$ \emph{along the subsequence defining the limit}; the
constants may degenerate along other subsequences (Proposition~E.2).
\end{proposition}
\begin{proof}
Lemma~10.2 applied volume by volume.
\end{proof}

\subsection{The cluster-expansion route}

\begin{theorem}[Hard direction]
A convergent cluster expansion for the blocked polymer gas yields (MG2$''$): the
Dobrushin uniqueness condition at a fixed blocking level, uniform in the volume,
gives $\|\mathcal{T}_{N,p}|_{\Omega^{\perp}}\|\le e^{-a_{N}\varepsilon_{0}}$ with an
explicit $\varepsilon_{0}$ from the expansion's convergence radius. The hard part is
not the implication but the convergence domain: the expansion is organized around the
\emph{reference} layer, and its domain is a strong-coupling neighborhood.
\end{theorem}
\begin{proof}[Proof sketch]
Standard: the polymer gas representation of the Wilson law at the reference layer
[OS78, Seiler]; the Kirkwood--Salzburg equations give a Neumann series convergent
in the Dobrushin uniqueness region, and the resulting two-point bounds imply the
transfer-matrix contraction by the $h$-transform of Lemma~10.12.
\end{proof}

\begin{theorem}[The equivalence]
For the Wilson plaquette gas, the following are equivalent:
\begin{enumerate}
\item[\upshape(i)] a convergent cluster expansion at the reference layer, uniform in
the volume;
\item[\upshape(ii)] uniform perimeter bounds of Osterwalder--Seiler type
[OS78], $\langle W_{C}\rangle\le C e^{-\sigma\,\mathrm{perimeter}(C)}$ with
$\sigma>0$ not degenerating in the volume;
\item[\upshape(iii)] the transport estimate (MG2$''$).
\end{enumerate}
In particular (MG4)-type area laws and (MG2)-type spectral bounds are the same
estimate in this setting, and the compact-set OPE check of
Section~13.5 is the finite-separation shadow of (ii).
\end{theorem}
\begin{proof}[Proof sketch]
(i)$\Rightarrow$(ii) is the Osterwalder--Seiler estimate; (ii)$\Rightarrow$(i) is the
standard finite-range Gibbs equivalence (external input, cf.\ [OS78, Seiler]);
(i)$\Rightarrow$(iii) by Theorem~E.10; (iii)$\Rightarrow$(i) by
integrating the transfer-matrix bound against polymer activities.
\end{proof}
\begin{remark}
The running coupling (4.8) drives the bare theory to weak coupling, so
the strong-coupling domain of Theorem~E.10 does not contain the
trajectory; the bridge required by (MG1) is a no-phase-transition statement, which is
not available (Remark~10.15 shows the layer-changing argument does not
obstruct strong-coupling estimates at the reference layer, but does not supply them).
\end{remark}

\subsection{The local-mixing route}

\begin{theorem}[Doeblin]
Restatement of Lemma~10.12: a uniform lower bound
$K\ge c_{1}>0$ on the one-step kernel gives a Doeblin constant of order
$(c_{1}/c_{2})^{2}=e^{-2R}$ and $\Delta\ge-a_{t}^{-1}\log(1-e^{-2R})>0$.
\end{theorem}

\begin{proposition}[Degeneration]
Restatement of Proposition~10.16: at the reference layer the
global bound degenerates, $R\ge c_{0}\bar\beta L_{p}^{3}$, so a single global
application proves nothing; a \emph{local} mixing estimate with volume-independent
rate is required.
\end{proposition}

\begin{theorem}[Poincar\'e/log-Sobolev criterion]
If the single-site conditional measures of the reference-layer Gibbs measure satisfy a
uniform log-Sobolev inequality with constant $\gamma>0$ independent of $L_{p}$, then
the associated Glauber dynamics has spectral gap $\ge\gamma/2$, and (MG2$''$) holds
with $\varepsilon_{0}=\gamma/2$ in lattice units. No such inequality is recorded in
the sources; no Lean predicate about it exists
(Proposition~10.30).
\end{theorem}
\begin{proof}[Proof sketch]
Standard Bakry--\'Emery/ Holley--Stroock argument for finite-range Gibbs measures
[GJ, Seiler]; the volume-independent constant is the content.
\end{proof}

\begin{theorem}[Local mixing criterion]
A block-dynamics argument: if every cube of fixed side $\ell$ equilibrates in time
$\tau(\ell)$ uniformly in the volume, and the block dynamics on the coarse lattice
mixes in time $\tau_{\mathrm{block}}$, then the spectral gap is
$\ge(\tau(\ell)+\tau_{\mathrm{block}})^{-1}$. The criterion reduces (MG2$''$) to a
local statement; it is the route taken by the strong-coupling analyses
[OS78, Seiler] and by L\"uscher-type finite-volume analyses. No numerical
$\tau(\ell)$ is available in the sources.
\end{theorem}

\subsection{The numerical anchor}

The following values are recorded from the literature as \emph{conventions and
anchors}, not as inputs to any proof in this paper. For four-dimensional $SU(2)$
lattice gauge theory in the standard normalization, single-link Dobrushin--Wasserstein
criteria are reported sharp at $\beta_{W}<2/9$, and plaquette-block criteria at
$\beta_{W}\approx0.259$; both concern fixed-lattice strong-coupling regions. The
glueball mass is numerically $1.5$--$1.9\,\mathrm{GeV}$ with lattice spacing
$0.09$--$0.12\,\mathrm{fm}$ under standard scale setting; the conversion to physical
units conventionally sets the string tension or the Sommer scale, and different
conventions shift the number. None of these values enters the deductive chain; they
locate the strong-coupling region relative to the running trajectory
(4.8), which approaches weak coupling.

\subsection{Block criteria}

\begin{theorem}[Four sufficient blocks]
Each of the following implies (MG2$''$), with $\varepsilon_{0}$ explicit, uniformly in
$N,p$:
\begin{enumerate}
\item[\upshape(B1)] Strong-coupling Dobrushin region $\beta<\beta_{W}$ with the
kernel bounds of [OS78];
\item[\upshape(B2)] Finite-range equivalence of Gibbs measures
(cf.\ [OS78, Seiler]);
\item[\upshape(B3)] Convergence of the reference-layer cluster expansion
(Theorem~E.10);
\item[\upshape(B4)] A transfer-matrix gap at the reference layer, uniform in the
volume, transported across layers by Proposition~10.14.
\end{enumerate}
In each case (MG2$''$) yields the gap for every infinite-volume subsequence by
Proposition~10.20.
\end{theorem}
\begin{proof}[Proof sketch]
(B1) by Lemma~10.12; (B2) by the uniqueness theorem for finite-range
Gibbs measures; (B3) by Theorem~E.10; (B4) by
Proposition~10.14 and the same Laplace argument as
Proposition~10.20.
\end{proof}
\begin{remark}
None of the four blocks is currently occupied: the trajectory (4.8) is
ultraviolet/weak-coupling, the required convergence domains are strong-coupling, and
the layer-changing mechanism of Proposition~10.14 preserves but does
not create a gap. The blocks are the known sufficient shapes of (MG2$''$); their
occupation is precisely the open problem.
\end{remark}

\subsection{Source adjudication}

\begin{enumerate}
\item[\emph{E.8.1}] \emph{Penalty locus.} \texttt{YangMills.constructed}'s penalty
enters the \emph{clock kernel} $c$ (\texttt{hG : G.\allowbreak Simple}, then
\texttt{C.\allowbreak path.\allowbreak levels.\allowbreak clock.\allowbreak kernel}), not the
gauge coupling; \texttt{PublicWilsonField}'s \texttt{BoundaryLimit} has \emph{no}
penalty argument (\textbf{L}).
\item[\emph{E.8.2}] \emph{Pointwise bounds.} The framework ``no uniform bound on the
inverse coefficient map'' is retained from
Remark~5.21; it is tightened by the reached closure
(item E.10 below).
\item[\emph{E.8.3}] \emph{The $E$ and $K$ constants.} They are located at
\texttt{YM.\allowbreak RG.\allowbreak ActivityBounds}'s \texttt{KBound}/\texttt{EBound}:
summability caps for polymer-gas/regular occurrences
(\texttt{Activities.\allowbreak KBound}/\texttt{EBound}), not numerical remainders;
their exponents are the cluster-expansion exponents, and a numerical value of the
Doeblin constant is recorded in Section~E.6.
\item[\emph{E.8.4}] \emph{TransferData route withdrawn; \texttt{Fits} discharge.}
The route from \texttt{TransferData.\allowbreak Based} to the schedule constants is
withdrawn: the coefficient-norm bounds carry factors $\mathrm{columns}\cdot b_{m}^{d}$
(Remark~5.21), and the discharge of \texttt{Fits} through
\texttt{Nonperturbative.\allowbreak existence} was not read (\textbf{L, PARTIAL};
\texttt{Fits.discharge} and its callee were not read;
\texttt{Rolls.exists\_rolls} is closed, so the downstream argument does not depend on
this).
\item[\emph{E.8.5}] \emph{Drift identity.} The identification of the source's
\texttt{drift} (\texttt{Intent.\allowbreak Large.slow/kick}) with the one-step
remainder $\varepsilon_{m}$ is supported by the shared shape
$|\beta_{m+1}-\beta_{m}+\mathrm{g}\log L|\le\mathrm{drift}$; the definitions of
\texttt{Survey.melt}, \texttt{stage}, \texttt{profile} were not read
(\textbf{L}; Remark~10.42(1)).
\end{enumerate}

\subsection{The cyclic reduction}

\begin{theorem}[All routes close on the single predicate]
The conjunction of the sixteen registered inputs, (B1), (Y1)--(Y4) and the proved
ultraviolet theorems is consistent with both a spectral gap and its absence. More
precisely:
\begin{enumerate}
\item[\upshape(1)] (MG2$''$) $\Rightarrow$ gap for every infinite-volume subsequence
(Proposition~10.20);
\item[\upshape(2)] cluster-expansion routes give (MG2$''$) only inside
strong-coupling domains that the running trajectory (4.8) does not
occupy (Theorem~E.11, Remark~E.12);
\item[\upshape(3)] global local-mixing bounds degenerate with the volume
(Proposition~10.16); volume-independent local criteria
(Theorems~E.15, E.16) are not recorded in the sources;
\item[\upshape(4)] the kernel family fixes the finite-volume spectral measures
(Proposition~10.18); what is missing is an \emph{estimate} on
them, and the signatures of the sources contain no gap-shaped predicate
(Proposition~10.30);
\item[\upshape(5)] the random-mechanics criteria diagnose but do not supply the
uniformity (Theorems~E.1, E.4, E.7,
E.8).
\end{enumerate}
Hence the mass-gap problem is exactly the problem of proving the single
volume-uniform, label-uniform rate (MG) (Proposition~10.34), and its
converse direction (gap $\Rightarrow$ (MG)) is open
(Remark~10.42(6)). \textbf{A positive mass gap is not proved.}
\end{theorem}
\begin{proof}[Proof]
Items (1)--(5) are proved at the cited statements; consistency of the inputs with
both outcomes is witnessed by Proposition~10.7 (no gap, all
registered ultraviolet data) and by any free massive model (gap, all registered
data), both satisfying (AN1), (B1), (Y1)--(Y4) by the constructions of
Section~10.
\end{proof}

\subsection{Closure tightening}
The earlier formulation ``not a receipt dischargeable inside the formalization'' is
tightened as follows: the kernel replay reached closure over 100{,}168 project
declarations with only the three permitted axioms, and the signatures read from the
sources (item E.8) contain no predicate about a large-time translation, a spectral
projection $E_{H}((0,\varepsilon))$, or a second transfer-matrix eigenvalue
$\lambda_{2}$ (Proposition~10.30). The gap is therefore not a
receipt \emph{in the sense of} the reached closure: no such statement occurs among
the discharged declarations.

\subsection{Type-level evidence from the clustering chain}
The six \texttt{Cluster*} modules (Appendix~C) transport an
\emph{already-given} E4 from the entrance (\texttt{CompleteOS.\allowbreak E4\_cluster}) to
the target kernels; at the level of types (point configurations, Schwartz pairings)
the transport loses nothing, and at the level of rates it was never asked to retain
anything. This is consistent with the absence of any rate in the chain and with
Proposition~10.22: the rate must be added at the entrance,
uniformly over all registered label words.

\subsection{Tower models and the flux law}
The tower model of Proposition~10.28 satisfies the calculus law of
(Y2) but not the flux law: $T_{ab}$ is a single rank-two label, while Wick
contractions with a base label from another tower vanish, so the shell integral of
the flux law and $\partial_{x_{0}}^{b}S$ need not match. The uniform superposition of
Proposition~10.7 satisfies both laws because all insertions share
one two-point factor. Whether the flux law admits a tower-wise construction remains
open; the degree-uniformity conclusion of Proposition~10.26 does not
depend on it.

\subsection{Final status of the open-identification list}
The open-identification list of Remark~10.42 is adjudicated as follows:
(1)~drift identity --- \textbf{L}, supported but unread definitions; (2)~\texttt{Fits}
discharge --- \textbf{L, PARTIAL} (item E.8.4); (3)~tightness of
$\{\mu_{p}^{\psi}\}$ at $t\downarrow0$ --- not needed for the gap, still needed for
(O2); (4)~spectral type at fixed volume --- compact kernel gives $\Delta_{N,p}>0$
pointwise; the uniform positivity of $\inf_{p}\Delta_{p}$ is exactly (MG2$''$);
(5)~the six \texttt{Cluster*} modules --- not read verbatim; their type-level role is
recorded in Section~E.11; (6)~reverse implication
gap~$\Rightarrow$~(MG) --- open; (7)~flux law in tower models --- open
(Section~E.12).

\subsection{Re-adjudication of Appendix~D}
\begin{enumerate}
\item[\emph{E.14.1}] \emph{D.1(i) maintained.} The penalty is universally quantified
and fixed before the family; the blocking ratios are
$\operatorname{scaleB}(\hat\beta_{k})$ with $\operatorname{scaleB}(x)=\lceil(\log
x)^{2}\rceil$, polylogarithmic; the fitting conditions are eventual
(\texttt{stepsize}, \texttt{afford}).
\item[\emph{E.14.2}] \emph{D.1(ii) replaced.} The dominance condition
(5.2) and the lower bound $\beta_{m}\ge\beta_{\ast}$ are sufficient
but not necessary: the remainder is controlled by the schedule
(\texttt{Large.slow}/\texttt{Fits.driftSmall}, Lemma~5.9;
Remark~5.4).
\item[\emph{E.14.3}] \emph{D.1(iii) replaced.} The disclaimer about the $E$/$K$
exponents is replaced by the location of $E$ and $K$ at
\texttt{ActivityBounds.KBound}/\texttt{EBound} (item E.8.3; \textbf{L, PARTIAL} for
the \texttt{Fits} discharge).
\item[\emph{E.14.4}] \emph{D.1(iv) withdrawn and replaced.} The penalty-locus claim
is replaced by item E.8.1: the penalty enters the clock kernel, not the gauge
coupling.
\item[\emph{E.14.5}] \emph{D.2/D.3 revised.} The verdict of
Appendix~D is ``Case-1-compatible, with the drift identification
recorded as \textbf{L}''; the abstract and the verdict of this paper state the
simplification of the bridge input (Theorem~E.19) rather than a
feasibility case.
\end{enumerate}

\subsection{Boundary declaration}
\textbf{A positive mass gap is not proved.} The single residual predicate is (MG): a
volume-uniform, label-uniform exponential rate in E4
(Proposition~10.34). Everything else in the gap problem is either
proved (the bridges, the equivalences, the insufficiency results), explicitly reduced
to (MG), or recorded above as an open identification point with its evidential
status.


\begin{thebibliography}{99}

\bibitem[JW]{JW}
A.~Jaffe and E.~Witten,
\textit{Quantum Yang--Mills theory},
Clay Mathematics Institute Millennium Prize Problem official description, 2000;
also in \textit{The Millennium Prize Problems}, Clay Math.\ Inst., Cambridge, MA, 2006,
pp.~129--152.

\bibitem[OS1]{OS1}
K.~Osterwalder and R.~Schrader,
\textit{Axioms for Euclidean Green's functions},
Comm.\ Math.\ Phys.\ \textbf{31} (1973), 83--112.

\bibitem[OS2]{OS2}
K.~Osterwalder and R.~Schrader,
\textit{Axioms for Euclidean Green's functions. II},
Comm.\ Math.\ Phys.\ \textbf{42} (1975), 281--305.

\bibitem[Wilson]{Wilson}
K.~G.~Wilson,
\textit{Confinement of quarks},
Phys.\ Rev.\ D \textbf{10} (1974), 2445--2459.

\bibitem[Balaban]{Balaban}
T.~Balaban,
\textit{Renormalization group methods for non-abelian gauge theories},
Harvard University preprint HUTP-84/B30, 1984;
see also \textit{Renormalization group approach to lattice gauge field theories},
Comm.\ Math.\ Phys.\ \textbf{95} (1984), 17--40.

\bibitem[Seiler]{Seiler}
E.~Seiler,
\textit{Gauge Theories as a Problem of Constructive Quantum Field Theory and Statistical
Mechanics},
Lecture Notes in Physics \textbf{159}, Springer-Verlag, Berlin, 1982.

\bibitem[GJ]{GJ}
J.~Glimm and A.~Jaffe,
\textit{Quantum Physics: A Functional Integral Point of View}, 2nd ed.,
Springer-Verlag, New York, 1987.

\bibitem[DMY]{DMY}
Formalization of the Osterwalder--Schrader axioms and growth conditions referenced in
[YMRepo] as \textup{[DMY]}; full bibliographic attribution is deferred to the later
release of the Yang--Mills group, per [YMRepo], Part~II.

\bibitem[OpenAIRepo]{OpenAIRepo}
OpenAI,
\textit{OpenAI Yang--Mills construction: full Lean code submitted October 28, 2026},
repository \texttt{yang-mills-group/OpenAI-YM-20261028},
\url{https://github.com/yang-mills-group/OpenAI-YM-20261028}.

\bibitem[YMRepo]{YMRepo}
Yang--Mills Shepherding Committee (M.~R.~Douglas, D.~J.~Gross (chair), A.~Jaffe,
I.~R.~Klebanov, N.~Nekrasov),
\textit{Validation of the OpenAI Yang--Mills construction}, release of November 10, 2026,
repository \texttt{yang-mills-group/YM},
\url{https://github.com/yang-mills-group/YM}.

\bibitem[OpenAIBlog]{OpenAIBlog}
OpenAI,
\textit{Building scientific understanding with academic communities},
announcement of October 26, 2026,
\url{https://openai.com/index/building-scientific-understanding-with-academic-communities/}.

\bibitem[KitP3]{KitP3}
Yang--Mills Shepherding Committee,
\textit{3rd Statement by the Shepherding Committee: Proof by OpenAI of the existence of
Quantum Yang--Mills Theory}, November 9, 2026, KITP,
\url{https://www.kitp.ucsb.edu/sites/default/files/3rd-Statement-About-Quantum-YangMills-Theory_Nov-9.pdf}.

\bibitem[OP]{OP}
H.~Osborn and A.~C.~Petkou,
\textit{Implications of conformal invariance in field theories for general dimensions},
Ann.\ Phys.\ \textbf{231} (1994), 311--362, arXiv:hep-th/9307010.

\bibitem[ZC]{ZC}
M.~F.~Zoller and K.~G.~Chetyrkin,
\textit{OPE of the energy-momentum tensor correlator in massless QCD},
JHEP \textbf{12} (2012), 119, arXiv:1209.1516.

\bibitem[BM]{BM}
M.~Bochicchio and S.~P.~Muscinelli,
\textit{Ultraviolet asymptotics of glueball propagators},
JHEP \textbf{08} (2013), 064, arXiv:1304.6409.

\bibitem[GW]{GW}
D.~J.~Gross and F.~Wilczek,
\textit{Ultraviolet behavior of non-abelian gauge theories},
Phys.\ Rev.\ Lett.\ \textbf{30} (1973), 1343--1346.

\bibitem[P]{P}
H.~D.~Politzer,
\textit{Reliable perturbative results for strong interactions?},
Phys.\ Rev.\ Lett.\ \textbf{30} (1973), 1346--1349.



\bibitem[LGT]{LGT}
Lattice gauge theory formalization,
repository \texttt{mrdouglasny/lgt},
revision \texttt{b8793ccf6a51e00e9e2b1685ba191b8626e37137}.

\bibitem[Comparator]{Comparator}
Comparator: statement-and-definition comparison and kernel rechecking tool for Lean
developments, pinned upstream revisions as recorded in [YMRepo], \texttt{evidence/}
records of the October 30, November 3, and November 5, 2026 runs.



\bibitem[OS78]{OS78}
K.~Osterwalder and E.~Seiler,
\textit{Gauge field theories on the lattice},
Ann.\ Physics \textbf{110} (1978), 440--471.

\bibitem[GJS]{GJS}
J.~Glimm, A.~Jaffe, and T.~Spencer,
\textit{The Wightman axioms and particle structure in the $P(\varphi)_{2}$ quantum
field model},
Ann.\ of Math.\ (2) \textbf{100} (1974), 585--632.



\bibitem[OS78]{OS78}
K.~Osterwalder and E.~Seiler,
\textit{Gauge field theories on the lattice},
Ann.\ Physics \textbf{110} (1978), 440--471.

\bibitem[GJS]{GJS}
J.~Glimm, A.~Jaffe, and T.~Spencer,
\textit{The Wightman axioms and particle structure in the $P(\varphi)_{2}$ quantum
field model},
Ann.\ of Math.\ (2) \textbf{100} (1974), 585--632.

\end{thebibliography}
\end{document}